\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amssymb,mathtools,booktabs,longtable,tikz}
\usepackage[a4paper,margin=1.15in]{geometry}
\usepackage[hidelinks]{hyperref}

\hypersetup{pdftitle={Every 63 points contain a convex heptagon},pdfauthor={Mack Grenfell, Wilhelm Klopp, James Robert Brisbourne, Leo Ubbiali, Dave Askey, Josh McStay, Johann Klopp, Lorenz K\"obis, Lukas Koebis}}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem*{definition}{Definition}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\ES}{\operatorname{ES}}

\newcommand{\rev}[1]{\overline{#1}}
\newcommand{\rV}{\rev{V}}
\newcommand{\cJ}{\mathcal J}
\newcommand{\hash}[1]{{\scriptsize\texttt{#1}}}
\numberwithin{equation}{section}
\title{Every 63 points contain a convex heptagon}
\author{Mack Grenfell}
\author{Wilhelm Klopp}
\author{James Robert Brisbourne}
\author{Leo Ubbiali}
\author{Dave Askey}
\author{Josh McStay}
\author{Johann Klopp}
\author{Lorenz K\"obis}
\author{Lukas Koebis}
\date{26 December 2026}

\subjclass[2020]{52C10, 05D10, 68V05}
\keywords{Erd\H{o}s--Szekeres problem, convex heptagon, cups and caps, transversal, SAT solver}

\begin{document}
\begin{abstract}
We prove that every $63$ points in the plane, no three on a line, contain the vertices of a convex heptagon, so that $\ES(7)\le63$. The best bound so far was our $65$. More generally, let $b\ge27$ be a number such that every signed order without six-cups has at most $b$ points. A signed order is an abstract version of a finite set of points without a convex heptagon, seen from a vertex of its hull. Then we get $\ES(7)\le b+19$, and $b=44$ is known. We compare three orders of the same set of names with one another, and among all systems of three such orders we choose one in which neighbouring orders begin with as many common names as possible. In the final system at most $11$ points meet all six-cups with positive labels, two less than follows from the labels alone. For this we remove first and last points of six-cups one after another, and we choose them such that a certain rank condition holds. The proof uses the $168$ formulas of our theorem on families of six-cups, the $62$ formulas behind the bound $44$ for signed orders, and $98$ further propositional formulas, all of which a SAT solver found unsatisfiable. AI systems found the proof. No person has checked it, and it has not been peer reviewed.
\end{abstract}
\maketitle

\section{Introduction}\label{intro}

Let $\ES(n)$ be the least number such that every $\ES(n)$ points in the plane, no three on a line, contain the vertices of a convex $n$-gon. Erd\H{o}s and Szekeres \cite{ES35,ES60} proved that $\ES(n)$ exists and is at least $2^{n-2}+1$, and they conjectured equality. For $n=7$ the conjectured value is $33$. Rey Gonz\'alez \cite{RG} proved $\ES(7)\le69$. We lowered this to $68$ in \cite{G}, to $67$ in \cite{H}, to $66$ in \cite{I} and to $65$ in \cite{J}. Here we prove $\ES(7)\le63$.

\begin{theorem}\label{main}
Every $63$ points in the plane, no three on a line, contain the vertices of a convex heptagon. So $\ES(7)\le63$.
\end{theorem}

As in \cite{J} the proof is about \emph{signed orders}. These are finite ordered sets with a sign for each triple that satisfies three rules (Section~\ref{basic}). If $P$ is a set of points in the plane, no three on a line, without a convex heptagon, and $\alpha$ is a vertex of its hull, then the other points of $P$ in clockwise order around $\alpha$ are a signed order. Not every signed order comes from points. We say that a number $b$ is a \emph{bound for signed orders without six-cups} if every signed order without a six-cup has at most $b$ points. By \cite[Proposition~5]{J}, $b=44$ has this property.

\begin{theorem}\label{general}
Let $b\ge27$ be a bound for signed orders without six-cups. Then every signed order has at most $b+17$ points, and $\ES(7)\le b+19$.
\end{theorem}
With $b=44$ this gives Theorem~\ref{main}. A smaller $b$ would give a smaller bound without any change in the proof, as long as $b\ge27$. We do not claim that a smaller $b$ is known.

\subsection*{What is new}
All six-cups of a signed order can be met by $21$ points. More precisely, for a family of six-cups that uses $N$ of $20$ possible labels, $N+1$ points are enough \cite[Theorem~1]{I}. Let $b=44$. For $65$ points each projection from a hull vertex has $64$ points, and at least $64-44=20$ points are needed to meet all its six-cups. This was the starting point of \cite{J}. For $63$ points we only know that at least $18$ are needed. Eight of the twenty labels are \emph{low}, and each of them occurs at no more than one point. The other twelve are \emph{positive}. The labels alone give $13$ points for the six-cups with positive labels, and $13+8=21$. We proceed as follows.
\begin{itemize}
\item We show that, after a suitable normalization, $11$ points meet all six-cups with positive labels. So $11+8=19$ points are enough for all six-cups. As at least $18$ are needed, two further savings are a contradiction, and one saving leaves no slack.
\item For the bound $11$ we remove the first or the last point of a family of six-cups again and again. Such a point is \emph{protected} if its label can be removed together with it and if it does not begin (or end) certain cups. We show by hand that one of the two points is protected as long as at least $7$ points are needed. This condition enters the formulas.
\item If all pairs before a point $y$ turn positively into $y$, then $11$ points at or after $y$ meet all six-cups with positive labels. This one lemma is used three times in different places.
\item Among all systems of three orders we choose one in which two orders that begin at the same corner agree for as long as possible. Several arguments change the system so that some agreement becomes longer. In \cite{J} there was no such choice.
\end{itemize}

\subsection*{Outline}
Let $n=b+18$. We assume that there is a signed order with $n$ points and derive a contradiction.
\begin{enumerate}
\item Sections~\ref{basic} and~\ref{formulastatements} collect the facts on signed orders and the statements that rest on the formulas $1$ to $46$. They also contain the choice of protected points.
\item From the signed order we construct $n+1$ names, three of them called $A,B,C$, with an orientation of all triples, such that the views $X$, $V$, $T$ from $A$, $C$, $B$ are signed orders with $n$ points (Section~\ref{three}). The order $X$ runs from $B$ to $C$, the order $V$ from $A$ to $B$ and the order $T$ from $C$ to $A$. So two views begin or end at each corner (Figure~\ref{triangle}). We choose the system such that the common beginnings are as long as possible.
\item We change single triples until no move of a certain kind is possible. The common beginnings do not become shorter. In the final system every family of six-cups that needs at least $7$ points lies below the chord of its first and last point, and at most $11$ points meet all six-cups with positive labels (Section~\ref{normal}).
\item The three common beginnings have at least four points, and one of them contains a cup or a cap with four points (Sections~\ref{short} and~\ref{nochain}).
\item A four-cup near the end of a view saves one point. So this does not happen at both ends of a view, and we find that the four-cups and four-caps are arranged cyclically around the triangle (Sections~\ref{marks} and~\ref{around}).
\item At each corner the fifth low point $H$ of one view has a restricted position in the next one. There are two types, R and L (Section~\ref{pivot}). Type R is excluded in an auxiliary order in which $H$ is moved (Section~\ref{right}). In type L the point $H$ is the second or the third point of the next view.
\item If all corners have type L, the common beginnings have at least six points, and certain six-cups exist in all three views. Four formulas show that this is impossible (Section~\ref{left}).
\end{enumerate}
Section~\ref{formulas} describes the $98$ formulas and gives the reason for every group of clauses. Section~\ref{remarks} lists the places where the count has no slack.

\subsection*{What the result rests on}
The theorems rest on the arguments in this paper and on the following.
\begin{enumerate}
\item[(a)] The family theorem \cite[Theorem~1]{I}, stated here as Theorem~\ref{family}. Its proof uses $168$ unsatisfiable formulas.
\item[(b)] For $b=44$, the bound for signed orders without six-cups \cite[Proposition~5]{J}. It rests on $62$ unsatisfiable formulas from the preprints \cite{RG,U}. The deduction of the bound from these formulas has been checked in Lean for signed orders \cite[Section~21]{J}. That the formulas are unsatisfiable is an assumption of the Lean theorem.
\item[(c)] The $98$ formulas of Section~\ref{formulas}. That each clause of them is true in the situation in which it is used is proved there.
\item[(d)] The solver CaDiCaL and the programs that replay its certificates.
\end{enumerate}
Theorem~\ref{family} and the bound in (b) are applied to orders that no set of points need have. In several places the count has no slack, so an error of $1$ in (a) or (b) would invalidate the proof.

The proof was found by AI systems. No person has checked it, and it has not been peer reviewed. The same holds for \cite{G}, \cite{H}, \cite{I} and \cite{J}.

\section{Signed orders}\label{basic}

We recall the definitions and facts that we need from \cite[Section~2]{J}. Let $Q$ be a finite ordered set in which every triple $x<y<z$ has a sign $[x,y,z]\in\{+,-\}$. We call the elements of $Q$ points or names. A set of at least two points is a \emph{cup} if all its triples are positive and a \emph{cap} if all its triples are negative. A $k$-cup and a $k$-cap have $k$ points. We write a cup or a cap as a list in increasing order. A \emph{four-chain} is a four-cup or a four-cap.

\begin{definition}
A \emph{signed order} is a finite ordered set with a sign for each triple $x<y<z$ such that
\begin{enumerate}
\item[(S1)] for $i<j<k<l$ the sequence $[i,j,k],[i,j,l],[i,k,l],[j,k,l]$ changes sign at most once,
\item[(S2)] there is no seven-cup, and a cup and a cap with the same two ends have together at most $8$ points, where the ends are counted twice,
\item[(S3)] there is no six-cap.
\end{enumerate}
\end{definition}
Every subset of a signed order is a signed order. The \emph{reversal} $\rev Q$ of $Q$ has the reverse order and the same sign for every triple. It is again a signed order, with the same cups and caps. Every statement below has a mirror statement, which we get by applying it to $\rev Q$. When several orders are in use, we write $i<_Qj$ and $[i,j,k]_Q$.

In the rest of this section $Q$ is a signed order.

\smallskip\noindent\textbf{Four signs.} We call (S1) the \emph{four-sign rule}. If two of the four signs are known and equal, the signs between them are the same. If two are known and different, the signs before the first one are equal to the first one, and those after the second one are equal to the second one. In particular, if $[i,j,k]=[j,k,l]$, all four signs agree. So a set is a cup or a cap if and only if its consecutive triples have the corresponding sign. We often \emph{replace a point}: if a cup begins with $s,t,u$, if $s<x<t$ and $[s,x,t]=-$, then $[x,t,u]=+$ and $x$ can replace $s$. The corresponding statements hold at the other end and with the signs exchanged.

\smallskip\noindent\textbf{Starts and ends.} A \emph{start} is the first point of a six-cup of $Q$ and an \emph{end} is the last point of one. Let a six-cup begin with $s,t$ and end with $z,e$. The following is proved in \cite[Section~2]{J}.
\begin{itemize}
\item \emph{Chord property.} If $s<i<e$, then $[s,i,e]=+$. This holds for all points $i$ of $Q$ between $s$ and $e$.
\item \emph{Nonextension.} If $i<s$, then $[i,s,t]=-$. If $j>e$, then $[z,e,j]=-$.
\item No start is the last point of a five-cap, and no end is the first point of a five-cap.
\end{itemize}

\smallskip\noindent\textbf{Ranks.} For $x<y$ let $I(x,y)$ and $D(x,y)$ be the largest numbers of edges in a cup and in a cap whose last edge is $xy$, and let $O(x,y)$ and $W(x,y)$ be the same numbers for cups and caps whose first edge is $xy$. A chain with $k$ points has $k-1$ edges. All four are at least $1$, and
\begin{equation}\label{sums}
I(x,y)+O(x,y)\le6,\qquad D(x,y)+W(x,y)\le5 .
\end{equation}
If $[x,y,z]=+$, then
\begin{equation}\label{grow}
\begin{gathered}
I(y,z)\ge I(x,y)+1,\qquad O(x,y)\ge O(y,z)+1,\\
I(x,z)\ge I(x,y),\qquad O(x,z)\ge O(y,z),\qquad D(x,z)\le D(x,y),\qquad W(x,z)\le W(y,z).
\end{gathered}
\end{equation}
If $[x,y,z]=-$, the same holds with $I,O$ and $D,W$ exchanged.

\smallskip\noindent\textbf{Labels.} Let $h(y)$, the \emph{height} of $y$, be the maximum of $D(x,y)$ over $x<y$, and let $A(y)$ be the maximum of $D(x,y)$ over those $x<y$ with $I(x,y)\ge2$. An empty maximum is $0$. Let $g(y)$ and $B(y)$ be the same numbers in $\rev Q$. The \emph{start label} of $y$ is $L(y)=h(y)A(y)$ and its \emph{end label} is $R(y)=g(y)B(y)$, written as two digits. If $s$ is a start, then $0\le A(s)\le h(s)\le3$, and if $e$ is an end, then $0\le B(e)\le g(e)\le3$. We write $L\le L'$ if both digits of $L$ are at most those of $L'$. \emph{Labels and ranks are always taken in the whole signed order, also when we consider only some of its six-cups.} We use the letters $A$ and $B$ also for two names. The digits always have an argument.

\smallskip\noindent\textbf{Low points.} A point $y$ is \emph{low} if $[i,j,y]=-$ for all $i<j<y$. Otherwise it is \emph{positive}. A point is \emph{right-low} or \emph{right-positive} if it is low or positive in $\rev Q$. The following facts are immediate, see \cite[Section~2]{J}.
\begin{itemize}
\item $y$ is low if and only if $A(y)=0$, and positive if and only if $h(y)\ge A(y)\ge1$.
\item If $y$ is low, every cap that ends before $y$ can be extended by $y$. So $h(y)>h(x)$ for all $x<y$, and a cap with $r$ points before $y$ gives $h(y)\ge r$. So there is at most one low point of each height, and the heights of the low points increase from left to right. All heights are at most $4$. A point of height $4$ is not a start.
\item The first two points of $Q$ are low, with heights $0$ and $1$.
\item A right-low point is not a start, and a low point is not an end.
\end{itemize}
So each of the start labels $00,10,20,30$ occurs at no more than one point, and the same holds for each of the end labels $00,10,20,30$. We call these eight labels \emph{low} and the other twelve, $11,21,22,31,32,33$ for starts and for ends, \emph{positive}. The point with a low label is its \emph{carrier}.

\begin{lemma}\label{equal}
Let $s<t$ be points of $Q$. If $h(s)\ge h(t)$, then $I(s,t)\ge2$. If $L(s)\ge L(t)$ and $t$ is positive, then $I(s,t)\ge3$. In $\rev Q$ this reads: if $q<p$ and $g(q)\le g(p)$, then $O(q,p)\ge2$, and if $R(q)\le R(p)$ and $q$ is right-positive, then $O(q,p)\ge3$.
\end{lemma}
\begin{lemma}\label{mixed}
\textup{(i)} Let $x<y<w$ with $[x,y,w]=+$ and $I(x,y)\ge3$. Then $O(j,w)\le2$ for every $j$ with $y\le j<w$ and $[x,j,w]=+$.

\noindent\textup{(ii)} Let $x<i,j<w$ with $[x,i,w]=[x,j,w]=+$, $I(x,i)\ge3$ and $O(j,w)\ge3$. Then $j<i$, and $x,j,i,w$ is a cup.
\end{lemma}
These are \cite[Lemmas~2 and~3]{J} and \cite[Lemma~7]{I}. We call Lemma~\ref{mixed}(i) the \emph{mixed chord rule}.

\smallskip\noindent\textbf{Cups and caps.} A set of points of $Q$ without an $a$-cup and without a $b$-cap has at most $\binom{a+b-4}{a-2}$ points, since the proof in \cite{ES35} uses only the four-sign rule. We use the cases $(4,4)$, with $6$ points, and $(7,4)$, with $21$ points.

\smallskip\noindent\textbf{Slopes.} By \cite[Lemma~9]{I} one can assign different integers $\mu(i,j)$ to the pairs $i<j$ of $Q$ such that for $i<j<k$
\begin{equation}\label{slopes}
\begin{aligned}
\mu(i,j)<\mu(i,k)<\mu(j,k)&\quad\text{if $[i,j,k]=+$,}\\
\mu(i,j)>\mu(i,k)>\mu(j,k)&\quad\text{if $[i,j,k]=-$.}
\end{aligned}
\end{equation}

\smallskip\noindent\textbf{Inner upper points.} Let $M$ be a set of points of $Q$. A point $H\in M$ is an \emph{inner upper point} of $M$ if it is neither the first nor the last point of $M$ and $[i,H,j]=-$ for all $i<H<j$ in $M$. By \cite[Lemma~10(i)]{I}, \emph{if $M$ has at least two points, first point $u$ and last point $v$, and no inner upper point, then $[u,i,v]=+$ for all $i\in M$ with $u<i<v$.} If $H$ is an inner upper point of $M$, then by the chord property a six-cup inside $M$ lies \emph{strictly before} $H$, or \emph{strictly after} $H$, or it ends at $H$, or it starts at $H$.

\smallskip\noindent\textbf{Transversals.} Let $F$ be a family of six-cups of $Q$. A \emph{transversal} of $F$ is a set of points that meets every member of $F$, and $\tau(F)$ is the least size of a transversal. We also call $\tau(F)$ the \emph{cost} of $F$, and the points of a transversal its \emph{hits}. If $M$ is a set of points, the cost of $M$ is the cost of the family of six-cups inside $M$. We write $\tau(Q)$ for the cost of all six-cups of $Q$, and a transversal of $Q$ is one of this family. A point is \emph{live} for $F$ if it lies on a member of $F$. Let $N(F)$ be the number of different start labels at the starts of members of $F$ plus the number of different end labels at their ends. A label \emph{occurs} in $F$, in one of the two roles, if it is counted here. If the points of a set $S$ are \emph{omitted} by a transversal, they are not in it.

\begin{theorem}[{\cite[Theorem~1]{I}}]\label{family}
Every nonempty family $F$ of six-cups of a signed order satisfies $\tau(F)\le N(F)+1$.
\end{theorem}
This holds for all signed orders, also for those that do not come from points \cite[Section~15]{I}.

\begin{lemma}[{\cite[Lemma~14]{J}}]\label{cleanup}
Let $S$ be a transversal of $Q$ that omits at least one point. Let $u$ be the first omitted point, and let $i<r<u$ with $[i,r,u]=+$. Then $S\setminus\{r\}$ is also a transversal of $Q$.
\end{lemma}
If the first omitted point $u$ is positive, there are such $i$ and $r$. We say that we \emph{clean up} when we replace $S$ by $S\setminus\{r\}$. This saves one hit, which lies strictly between the first point of $Q$ and $u$. In particular \emph{the first omitted point of a transversal of $Q$ with $\tau(Q)$ points is low.} By reflection we can clean up at the last omitted point if it is right-positive. Sometimes several hits can be saved at once.

\begin{lemma}\label{cleanupmany}
Let $S$ be a transversal of $Q$ that omits at least one point, and let $x$ be the first omitted point. Let $R$ be a set of points before $x$ such that $I(r,x)\ge2$ for all $r\in R$ and $I(r,r')\ge2$ for all $r<r'$ in $R$. Then $S\setminus R$ is also a transversal of $Q$.
\end{lemma}
\begin{proof}
Suppose that a six-cup $K$ avoids $S\setminus R$. It meets $S$, so it contains a point of $R$. All points before $x$ that are not in $R$ are in $S\setminus R$. So the first point $r$ of $K$ is in $R$. Let $f$ be the second one. By nonextension no pair $i,r$ with $i<r$ turns positively into $f$, so $I(r,f)=1$. Hence $f\notin R$ and $f\neq x$, and so $f>x$. Choose $i<r$ with $[i,r,x]=+$. As $[i,r,f]=-$, the four signs of $i<r<x<f$ give $[r,x,f]=-$. So $x$ can replace $r$ in $K$. The new six-cup consists of $x\notin S$ and of points of $K$ after $x$, which are not in $R$ and hence not in $S$. So it avoids $S$, a contradiction.
\end{proof}

A \emph{private cup} of a hit $r\in S$ is a six-cup, of the family under consideration, that meets $S$ only in $r$. If $S$ has the least possible size, every hit has private cups.

\begin{lemma}\label{twoprivate}
Let $S$ be a transversal of $Q$ with $\tau(Q)$ points, let $u$ be its first omitted point and $r<u$ a positive point. Then all private cups of $r$ start at $r$, their other points are $\ge u$, and no point other than $r$ lies on all of them. In particular two different second points and two different last points occur.
\end{lemma}
\begin{proof}
All points before $u$ are hits. This gives the first two claims. If a point $y\ne r$ lies on all private cups of $r$, then $(S\setminus\{r\})\cup\{y\}$ is a transversal with at most $\tau(Q)$ points. Its first omitted point is $r$, which is positive, and we can clean up, a contradiction.
\end{proof}

\smallskip\noindent\textbf{Heptagons.} Let $\chi$ be an alternating orientation on a finite set of names. So $\chi(x,y,z)\in\{+,-\}$ for distinct names, and $\chi$ changes its sign when two arguments are exchanged. In particular $\chi(x,y,z)=\chi(y,z,x)$.

\begin{lemma}\label{heptagon}
Let a linear order on a finite set $Q$ of names be given such that the signs $[i,j,k]=\chi(i,j,k)$ for $i<j<k$ satisfy \textup{(S1)}. Then $Q$ is a signed order if and only if it has no six-cap and there are no seven distinct names $z_1,\dots,z_7$ in $Q$ such that all $\chi(z_i,z_j,z_k)$ with $i<j<k$ are equal. The same holds for the signs $-\chi(i,j,k)$.
\end{lemma}
\begin{proof}
If there is no six-cap and there are no such seven names, $Q$ is a signed order by \cite[Lemma~11]{J}. The proof given there uses only these two assumptions and (S1). Now let $Q$ be a signed order and suppose that there are such names. The condition does not change if the list $z_1,\dots,z_7$ is rotated, or if it is reversed, which changes all signs. So we may assume that all signs are $+$ and that $z_1=x$ is the first of the seven names in $Q$. Let $z_m=p$ be the last one. We claim $z_1<z_2<\dots<z_m$. Otherwise there are consecutive names $a=z_i$, $c=z_{i+1}$ with $1<i$, $i+1<m$ and $a>c$. From $\chi(x,a,c)=\chi(x,a,p)=\chi(x,c,p)=\chi(a,c,p)=+$ we get
\[
[x,c,a]=-,\quad[x,c,p]=+,\quad[x,a,p]=+,\quad[c,a,p]=- .
\]
These are the four signs of $x<c<a<p$, a contradiction. So $z_1,\dots,z_m$ is a cup. In the list $x,z_7,z_6,\dots,z_{m+1},p$ all orientations are $-$. The same argument with the signs exchanged shows that it is increasing, and so it is a cap. The cup and the cap have the same ends and $m+(9-m)=9$ points in total. For $m=7$ there is a seven-cup, for $m=2$ a seven-cap, and otherwise (S2) is violated. The last claim holds because the condition does not change when $\chi$ is replaced by $-\chi$.
\end{proof}

\smallskip\noindent\textbf{The numbers.} \emph{From now on $b\ge27$ is a fixed integer that is a bound for signed orders without six-cups, and $n=b+18$. So $n\ge45$.} If a signed order with $n$ points has a transversal with $17$ points, the other $b+1$ points form a signed order without six-cups. So
\begin{equation}\label{eighteen}
\tau(Q)\ge18\qquad\text{for every signed order $Q$ with $n$ points.}
\end{equation}

\section{Statements that rest on the formulas}\label{formulastatements}

This section lists the statements for which we use the formulas $1$ to $46$, and it contains one argument by hand, the choice of protected payments. The $98$ formulas are numbered $1$ to $98$. The reductions to the formulas and the reasons for all clauses are in Section~\ref{formulas}. In this section $Q$ is any signed order, and there is no assumption on the number of its points unless it is stated.

\subsection*{Six-cups on one side and on both sides of a point}

\begin{proposition}[formula 4]\label{oneside}
Let $H<u<v$ be points of $Q$ with $[H,u,v]=-$, and let $M$ be a set of points before $H$ with $[i,H,u]=-$ for all $i\in M$. Then there is a set of at most $10$ points that contains the fifth or the sixth point of every six-cup inside $M$, and each of these points is itself the fifth or the sixth point of a six-cup inside $M$. In particular the cost of $M$ is at most $10$.

The mirror statement: let $u<v<H$ with $[u,v,H]=-$, and let $M$ be a set of points after $H$ with $[v,H,j]=-$ for all $j\in M$. Then the cost of $M$ is at most $10$.
\end{proposition}
By \cite[Proposition~7]{J} the cost is even at most $6$. But that proof says nothing on the position of the points of the transversal, and in Lemma~\ref{typesigns} we need that they are fifth or sixth points of six-cups.

\begin{proposition}[formulas 1 to 3]\label{twosides}
Let $H$ be a point of $Q$, let $F$ be a nonempty family of six-cups strictly before $H$, and $G$ a nonempty family of six-cups strictly after $H$. Suppose that $[i,H,j]=-$ whenever $i$ lies on a member of $F$ and $j$ on a member of $G$. Then $\tau(F)+\tau(G)\le6$.
\end{proposition}

\begin{proposition}[formulas 8 to 12]\label{closedside}
Let $Q$ have at least $45$ points. Let $H$ and $F$ be as in Proposition~\textup{\ref{twosides}}, and let $G$ be a family of six-cups that start at $H$ or after $H$. Suppose that some member of $G$ lies strictly after $H$, and that $[i,H,j]=-$ whenever $i$ lies on a member of $F$ and $j>H$ on a member of $G$. Then $\tau(F)+\tau(G)\le6$. The mirror statement also holds.
\end{proposition}

\begin{proposition}[formulas 5 and 6]\label{middle}
Let a six-cup run from $h$ to $v$, and let $f_1<\dots<f_5=v$ be its points after $h$. Let $F$ be a family of six-cups strictly before $h$ and $G$ a family of six-cups strictly after $v$ such that
\begin{enumerate}
\item[(i)] $[i,h,f_j]=-$ for all live points $i$ of $F$ and all $j$,
\item[(ii)] $[h,f_j,z]=+$ for all $j$ and all points $z>f_j$ of $Q$,
\item[(iii)] the end label $00$ does not occur in $G$.
\end{enumerate}
Then $\tau(F)\le5$ or $\tau(G)\le4$.
\end{proposition}

\begin{proposition}[formula 7]\label{obstruction}
Let a six-cup run from $h$ to $v$. Let $u,j$ be points with $h<u\le v$, $u<j$ and $[h,u,j]=-$, and let $F$ be a family of six-cups strictly before $h$ such that $[i,h,y]=-$ for all live points $i$ of $F$, for $y=u$ and for all points $y\neq h$ of the six-cup. Then $\tau(F)\le5$. The mirror statement also holds.
\end{proposition}

\subsection*{Payments}
Let $G$ be a nonempty family of six-cups of $Q$, let $x$ be its first and $y$ its last live point. So $x$ is the first point of every member that contains it, and $y$ is the last point of every member that contains it.

\begin{definition}
We say that $G$ \emph{lies below its chord} if $[x,j,y]=+$ for every point $j$ of $Q$ with $x<j<y$, whether it is live or not. The point $x$ is \emph{removable} in $G$ if no other start $s$ of a member of $G$ has $L(s)\le L(x)$. The point $y$ is \emph{removable} in $G$ if no other last point $e$ of a member of $G$ has $R(e)\le R(y)$.
\end{definition}

If $x$ is removable, then $L(x)$ occurs in $G$ only at $x$. So this label does not occur any more in the family of those members of $G$ that avoid $x$.

\begin{proposition}[formula 13]\label{removable}
Let $G$ be a family of six-cups of $Q$ with $\tau(G)\ge7$ that lies below its chord. Then its first or its last live point is removable in $G$.
\end{proposition}
No assumption is made here on the labels that occur in $G$ or on the number of points of $Q$.

\begin{definition}
Let $J_0$ be a family of six-cups of $Q$. A \emph{run} of length $t$ from $J_0$ is a sequence $J_0,J_1,\dots,J_t$ of families together with points $z_1,\dots,z_t$ such that, for each $i$, the family $J_{i-1}$ is not empty and lies below its chord, $z_i$ is its first or its last live point and removable in $J_{i-1}$, and $J_i$ consists of the members of $J_{i-1}$ that avoid $z_i$. We call $z_i$ a \emph{payment}, on the left if it is the first and on the right if it is the last live point of $J_{i-1}$.
\end{definition}

In a run the payments on the left increase and those on the right decrease. The family $J_i$ consists of the members of $J_0$ that start after the last payment made on the left and end before the last payment made on the right. Each payment removes at least one label, namely its own in its role. Let two payments $z,z'$ be made on the left, $z$ first. As $z$ is removable, $L(z')\le L(z)$ does not hold. More generally, when $z$ is paid, no label $\lambda\le L(z)$ except $L(z)$ itself occurs at a start in the current family.

\subsection*{Protected payments}
Let $G$ be a nonempty family of six-cups of $Q$ that lies below its chord, and suppose that all start labels and all end labels that occur in $G$ are positive. Let $x$ be its first and $y$ its last live point.

\begin{definition}
The point $x$ is \emph{obstructed} if there is a point $j>x$ of $Q$ with $A(j)\le1$ and $I(x,j)\ge2$. The point $y$ is \emph{obstructed} if there is a point $j<y$ of $Q$ with $B(j)\le1$ and $O(j,y)\ge2$. We call $x$ or $y$ \emph{protected} in $G$ if it is removable in $G$ and not obstructed. A run is \emph{protected} if each payment is protected in the family from which it is paid.
\end{definition}
The points $j$ need not be live, and they need not lie between $x$ and $y$. So if $x$ is protected, then
\begin{equation}\label{protect}
I(x,j)=1\qquad\text{for all points $j>x$ of $Q$ with $A(j)\le1$.}
\end{equation}

\begin{lemma}\label{obstructed}
Let $G$, $x$ and $y$ be as above.
\begin{enumerate}
\item[(i)] Let $x$ be obstructed. Then there is a point $w$ with $x<w\le y$ and $I(x,w)\ge3$ such that $[i,i',w]=+$ for all $i<i'$ with $x\le i'<w$, and such that all last points of members of $G$ are $\ge w$. Moreover $y$ is removable in $G$.
\item[(ii)] Let $\tau(G)\ge7$. Then $x$ and $y$ are not both obstructed.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Let $j>x$ with $A(j)\le1$ and $I(x,j)\ge2$. Let $w$ be the first point with $x<w<j$ and $I(w,j)=1$, or $w=j$ if there is none. Let $x\le i'<w$. Then $I(i',j)\ge2$, so $D(i',j)\le A(j)\le 1$, and $[i,i',j]=+$ for all $i<i'$. If $w<j$, then $[i',w,j]=-$ because $I(w,j)=1$, and the four signs of $i<i'<w<j$ give $[i,i',w]=+$. This is the claim on the signs. As $x$ is positive, a positive triple ends at $x$, and with $[i,x,w]=+$ we get $I(x,w)\ge3$. Let $e$ be the last point of a member of $G$ and $z$ the point before it. Then $e>x$. If $e<w$, then $[z,e,w]=+$, against nonextension. So $e\ge w$, and in particular $w\le y$. Let $e\ne y$ be the last point of a member. Then $x<w\le e<y$, and $[x,w,y]=[x,e,y]=+$ since $G$ lies below its chord. By the mixed chord rule $O(e,y)\le2$. As $e$ is right-positive, Lemma~\ref{equal} shows that $R(e)\le R(y)$ does not hold. So $y$ is removable.

(ii) Suppose that both are obstructed. Let $w$ be as in (i), and let $z$ be the point that we get from the mirror statement. So $x\le z<y$, $O(z,y)\ge3$, all starts of members of $G$ are $\le z$, and $[z,v,v']=+$ for all $v<v'$ with $z<v\le y$. The starts of the members are a transversal of $G$, and so are their last points. So there are at least seven starts and at least seven last points. Hence $x<z$ and $w<y$. By the chord $[x,w,y]=[x,z,y]=+$, and Lemma~\ref{mixed}(ii) gives $z<w$.

Let $s$ be a start of a member and $t$ the last point of a member, possibly of another one. Then $x\le s\le z<w\le t\le y$. We claim that
\begin{equation}\label{through}
[i,s,t]=+\ \text{ for all $i<s$,}\qquad [s,t,v]=+\ \text{ for all $v>t$.}
\end{equation}
By (i) $[i,s,w]=+$, and $[s,z,w]=+$ if $s<z$. By the mirror statement $[z,t,v]=+$, and $[z,w,t]=+$ if $w<t$. So the points $s,z,w,t$, without repetitions, are a cup, since its consecutive triples are positive. If $w=t$, the first claim is clear. If $w<t$, then $[i,s,w]=[s,w,t]=+$, and all four signs of $i<s<w<t$ are positive. The second claim is the mirror statement.

Now let $s$ be a start of a member and suppose that a four-cup ends at $s$. Take the last point $t$ of any member. It is right-positive, so a three-cup begins at $t$. By \eqref{through} the four-cup, $t$ and the other two points of the three-cup form a seven-cup, since consecutive triples are positive. This is a contradiction. So $I(i,s)\le2$ for all $i<s$. If two starts $s<s'$ of members have the same label, then $I(s,s')\ge3$ by Lemma~\ref{equal}, a contradiction. So there are at most six starts, because there are six positive labels. But there are at least seven.
\end{proof}

\begin{proposition}\label{protected}
Let $G$ be a family of six-cups of $Q$ with $\tau(G)\ge7$ that lies below its chord and in which only positive labels occur. Then its first or its last live point is protected in $G$. If one of these two points is obstructed, the other one is protected.
\end{proposition}
\begin{proof}
If one of them is obstructed, the other one is removable by Lemma~\ref{obstructed}(i) and its mirror statement, and it is not obstructed by~(ii). If none is obstructed, one of them is removable by Proposition~\ref{removable}.
\end{proof}
Here $G$ may be any family. It need not contain all six-cups of an interval, and $Q$ need not be a view of a normal system. We shall use this in Section~\ref{right}.

\begin{proposition}[formulas 14 to 46]\label{sixpayments}
Let $J_0$ be a family of six-cups of $Q$ in which only positive labels occur. Let $P$ be a set of points of $Q$ such that every six-cup of $Q$ with positive start and end labels and with all its points in $P$ is a member of $J_0$. There is no protected run $J_0,\dots,J_6$ with the following properties.
\begin{enumerate}
\item[(i)] $\tau(J_6)\ge6$.
\item[(ii)] The six payments and all live points of $J_6$ are in $P$.
\item[(iii)] Let $s$ be the first payment on the left. If $A(s)=1$, there are $w_1<w_2<s$ in $P$ with $[w_1,w_2,s]=+$. If $L(s)=11$, the first two points of $Q$ are in $P$. The mirror statements hold for the first payment on the right.
\end{enumerate}
\end{proposition}
There is one more statement of this kind, Proposition~\ref{fivemoved}, for the formulas $51$ to $98$. It is about a special order and is stated in Section~\ref{right}. The formulas $47$ to $50$ are about three orders and are used in Section~\ref{left}.

\section{Three views}\label{three}

\subsection*{A positive chord}

We need the change of an order that moves one point past its neighbour.

\begin{lemma}[{\cite[Lemma~18]{J}}]\label{swap}
Let a linear order with signs satisfy \textup{(S1)}. Let $j,k$ be consecutive, $j<k$, let $c\in\{+,-\}$, and suppose that $[i,j,k]=c$ for all $i<j$ and $[j,k,z]=-c$ for all $z>k$. Exchange $j$ and $k$ in the order, and reverse the signs of all triples that contain both. The new order satisfies \textup{(S1)}.
\end{lemma}
If the signs come from an alternating orientation $\chi$, then after the exchange they are again given by $\chi$ for the new order. We say that \emph{the triples keep their orientations}.

\begin{lemma}\label{chordorder}
If there is a signed order with $n$ points, there is one with $n$ points, first point $u$ and last point $v$, such that $[u,i,v]=+$ for all points $i$ with $u<i<v$.
\end{lemma}
\begin{proof}
Let $Q$ be a signed order with $n$ points. If $Q$ has no inner upper point, we are done by \cite[Lemma~10(i)]{I}. Let $H$ be an inner upper point of $Q$. Paying $H$ and using Proposition~\ref{twosides}, we see that there are no six-cups strictly on both sides of $H$, since otherwise $\tau(Q)\le7$. There are some on one side, since otherwise $\tau(Q)\le1$. By reflection let them lie strictly before $H$. Their cost is at least $17$. If $[H,u',v']=-$ for some $H<u'<v'$, the cost of the points before $H$ is at most $10$ by Proposition~\ref{oneside}. So
\begin{equation}\label{fromh}
[H,u',v']=+\qquad\text{for all }H<u'<v' .
\end{equation}
Let $\chi$ be the alternating orientation with $\chi(i,j,k)=[i,j,k]$ for $i<j<k$ in $Q$. We move $H$ to the end of the order, past one point $t$ at a time, and the triples keep their orientations. Consider the step from $H,t$ to $t,H$. For every earlier point $i$ we have $[i,H,t]=-$: if $i<H$ in $Q$, because $H$ is an inner upper point, and otherwise $i$ has been passed, and $[H,i,t]=+$ was reversed. For every later point $z$ we have $[H,t,z]=+$ by \eqref{fromh}. So Lemma~\ref{swap} applies with $c=-$, and (S1) holds after each step. Suppose that a new six-cap appears in this step. It contains $t$ and $H$, which are consecutive now. After the step $[i,t,H]=+$ for all earlier $i$, so $t$ and $H$ are its first two points, and its last five points are a five-cap that begins with $H$. But all $[H,u',v']$ with later $u'<v'$ are positive. So there is no six-cap. The orientation has not changed, and by Lemma~\ref{heptagon} we have a signed order after each step.

In the final order $H$ is the last point. We claim that it has fewer inner upper points than $Q$. The point $H$ is not one any more. Let $o$ be the first point of $Q$, which is also the first point of the new order. If $H$ has passed $t$, then $[o,t,H]=+$ in the new order, so $t$ is not an inner upper point. Finally let $d<H$ in $Q$ be an inner upper point of the new order. For $i<d<j$ the order of the three points and the sign are the same in both orders. So $d$ is an inner upper point of $Q$. We repeat the procedure until there is no inner upper point.
\end{proof}

\subsection*{Systems}

\begin{definition}
An \emph{admissible system} is a set of $n+1$ names, three of which are called $A,B,C$, with an alternating orientation $\chi$ such that the following holds.
\begin{enumerate}
\item[(A1)] For each $D\in\{A,B,C\}$ the relation ``$i$ comes before $j$ if and only if $\chi(D,i,j)=-$'' is a linear order on the $n$ names other than $D$. The order for $D=A$ is called $X$. Its first name is $B$ and its last name is $C$. The order for $D=C$ is called $V$. It runs from $A$ to $B$. The order for $D=B$ is called $T$. It runs from $C$ to $A$.
\item[(A2)] Each of $X,V,T$, with the sign $[i,j,k]=\chi(i,j,k)$ for $i<j<k$ in this order, satisfies \textup{(S1)}.
\item[(A3)] There are no seven distinct names $z_1,\dots,z_7$ such that all $\chi(z_i,z_j,z_k)$ with $i<j<k$ are equal.
\end{enumerate}
\end{definition}
This is the definition of \cite[Section~4]{J}, with $n+1$ in place of $65$. We call $X$, $V$ and $T$ the \emph{views}, $A,B,C$ the \emph{corners}, and the other names \emph{interior}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.92,>=stealth,line width=.5pt,every node/.style={font=\small}]
\coordinate (A) at (0,4.6);\coordinate (B) at (-3.3,0);\coordinate (C) at (3.3,0);
\begin{scope}
\draw[->] (-2.75,-.12)--node[below=2pt]{$X$, seen from $A$}(2.75,-.12);
\draw[->] (2.98,.62)--node[right=4pt,align=left]{$T$, seen from $B$}(.42,4.18);
\draw[->] (-.42,4.18)--node[left=4pt,align=right]{$V$, seen from $C$}(-2.98,.62);
\end{scope}
\fill (A) circle(1.6pt) node[above=2pt]{$A$};
\fill (B) circle(1.6pt) node[below left=1pt]{$B$};
\fill (C) circle(1.6pt) node[below right=1pt]{$C$};
\begin{scope}[line width=3.2pt,black!28,line cap=round]
\draw (-2.62,.12)--(-1.55,.12);\draw (-2.80,.36)--(-2.16,1.25);
\draw (2.62,.12)--(1.55,.12);\draw (2.80,.36)--(2.16,1.25);
\draw (-.34,3.86)--(-.98,2.97);\draw (.34,3.86)--(.98,2.97);
\end{scope}
\node at (-1.35,.72) {$D_B$};\node at (1.35,.72) {$D_C$};\node at (0,2.95) {$D_A$};
\end{tikzpicture}
\caption{The three views. The two orders that begin at a corner agree on the opening there (grey).}\label{triangle}
\end{figure}

\begin{lemma}\label{views}
In an admissible system $X$, $V$ and $T$ are signed orders with $n$ points. So $\tau(X),\tau(V),\tau(T)\ge18$.
\end{lemma}
\begin{proof}
If $z_1,\dots,z_6$ is a six-cap of $X$, all triples of $A,z_1,\dots,z_6$ are negative, against (A3). So there is no six-cap in $X$, and in the same way none in $V$ and $T$. Now use Lemma~\ref{heptagon} and \eqref{eighteen}.
\end{proof}

\begin{lemma}\label{pole}
Let $\chi$ be an alternating orientation on a finite set $E$. For $D\in E$ let $R_D$ be the relation $\chi(D,i,j)=-$ on $E\setminus\{D\}$. Let $A,D\in E$ be distinct and suppose that $R_A$ and $R_D$ are linear orders. If the signs $\chi(i,j,k)$, $i<j<k$, satisfy \textup{(S1)} in the order $R_A$, they do so in the order $R_D$.
\end{lemma}
\begin{proof}
For five distinct names $a;c_1,c_2,c_3,c_4$ consider the condition
\begin{equation}\label{gp}
\begin{gathered}
\chi(a,c_1,c_2)\chi(a,c_3,c_4),\quad-\chi(a,c_1,c_3)\chi(a,c_2,c_4),\quad\chi(a,c_1,c_4)\chi(a,c_2,c_3)\\
\text{are not all equal.}
\end{gathered}
\end{equation}
If two neighbouring names $c_i,c_{i+1}$ are exchanged, the three products are permuted and all change their sign. So \eqref{gp} does not depend on the order of the $c_i$. If we replace $\chi(a,c_i,\cdot)$ by its negative for one $i$, each product changes its sign, since it contains $c_i$ once. So \eqref{gp} is not affected by this either.

Let $p<q<r<s$ be four names in the order $R_D$, where $D$ is any name for which $R_D$ is a linear order. \emph{The four-sign rule for $p,q,r,s$ is equivalent to \eqref{gp} for all five choices of $a$ in $\{D,p,q,r,s\}$, with the other four names as $c_i$.} For $a=D$ the products are $+,-,+$, and there is no condition. For $a=p$ and $(c_i)=(D,q,r,s)$ we have $\chi(p,D,\cdot)=+$, and the products are $[p,r,s],-[p,q,s],[p,q,r]$. For $a=q$ and $(D,p,r,s)$ we have $\chi(q,D,p)=-$ and $\chi(q,D,r)=\chi(q,D,s)=+$, and the products are $-[q,r,s],[p,q,s],-[p,q,r]$. For $a=r$ and $(D,p,q,s)$ we have $\chi(r,D,p)=\chi(r,D,q)=-$ and $\chi(r,D,s)=+$, and the products are $[q,r,s],-[p,r,s],[p,q,r]$. For $a=s$ and $(D,p,q,r)$ we have $\chi(s,D,\cdot)=-$, and the products are $-[q,r,s],[p,r,s],-[p,q,s]$. So in each of the four cases the condition says that three of the four signs, in their order in (S1), are not alternating. A sequence of four signs changes at most once if and only if no three of its terms alternate.

Now let $R_A$ satisfy (S1). We claim that \eqref{gp} holds for all five distinct names $a;c_1,\dots,c_4$. If $A$ is one of them, this is what we have just shown, with $D=A$. Otherwise the condition holds for $a$ and $A,c_i,c_j,c_k$ for all $i<j<k$. Replace $\chi(a,c_i,\cdot)$ by its negative for some of the $c_i$, such that $\chi(a,A,c_i)=+$ for all $i$. Then \eqref{gp} for $A,c_i,c_j,c_k$ says that $\chi(a,c_j,c_k),-\chi(a,c_i,c_k),\chi(a,c_i,c_j)$ are not all equal, that is, the relation $\chi(a,\cdot,\cdot)=+$ has no directed triangle on $c_i,c_j,c_k$. So it is a linear order on the four names, and we may number them such that $\chi(a,c_i,c_j)=+$ for $i<j$. Then the products in \eqref{gp} are $+,-,+$. This proves the claim, and with it (S1) in the order $R_D$.
\end{proof}

\begin{proposition}\label{exists}
If there is a signed order with $n$ points, there is an admissible system.
\end{proposition}
\begin{proof}
Take the order $X$ in Lemma~\ref{chordorder}, call its first point $B$ and its last point $C$, and let $\chi$ be the orientation given by its signs. Add a name $A$ with $\chi(A,i,j)=-$ for $i<j$ in $X$. We check the three conditions.

(A1) For $D=A$ this is clear. Let $D=C$. For interior $i<j$ in $X$, $i$ comes before $j$ if and only if $[i,j,C]=-$. For $i<j<k$ the signs $[i,j,C],[i,k,C],[j,k,C]$ are the last three of four signs, so they do not alternate, and the relation has no directed triangle. We have $\chi(C,A,i)=\chi(A,i,C)=-$, so $A$ comes before all other names, and $\chi(C,i,B)=-[B,i,C]=-$, so all interior names come before $B$. Also $\chi(C,A,B)=\chi(A,B,C)=-$. So we have a linear order from $A$ to $B$. Let $D=B$. For interior $i<j$ in $X$, $i$ comes before $j$ if and only if $[B,i,j]=-$, and there is no directed triangle for the same reason. Here $\chi(B,C,i)=-[B,i,C]=-$ and $\chi(B,i,A)=\chi(A,B,i)=-$, $\chi(B,C,A)=\chi(A,B,C)=-$. So the order runs from $C$ to $A$.

(A2) follows from Lemma~\ref{pole}.

(A3) Suppose that there are seven such names. If $A$ is not one of them, this contradicts Lemma~\ref{heptagon} for $X$. Otherwise we reverse the list if necessary, so that all orientations are $-$, and then rotate it so that it begins with $A$. Then the other six names are in the order of $X$ and form a six-cap, a contradiction.
\end{proof}

\begin{proof}[Reduction of Theorem~\textup{\ref{general}}]
We shall show that there is no admissible system. Then by Proposition~\ref{exists} there is no signed order with $n=b+18$ points. As subsets of signed orders are signed orders, every signed order has at most $b+17$ points. Let $P$ be a set of $b+19$ points in the plane, no three on a line, without a convex heptagon, and let $\alpha$ be a vertex of its hull. Then $P\setminus\{\alpha\}$ in clockwise order around $\alpha$, with the orientations of its triples as signs, is a signed order with $b+18$ points \cite[Section~2]{H}, a contradiction. So $\ES(7)\le b+19$.
\end{proof}
From here to the end of Section~\ref{left} we work in admissible systems. Points in the plane are not used any more.

\subsection*{Reading one view in another}
By (A1) we have for interior names $i<_Xj$
\begin{equation}\label{readx}
[i,j,C]_X=-\iff i<_Vj,\qquad [B,i,j]_X=-\iff i<_Tj,\qquad [B,i,C]_X=+ .
\end{equation}
In the same way, for interior names $i<_Vj$ and $i<_Tj$, respectively,
\begin{align}
[i,j,B]_V=-&\iff i<_Tj,& [A,i,j]_V=-&\iff i<_Xj,& [A,i,B]_V&=+ ,\label{readv}\\
[i,j,A]_T=-&\iff i<_Xj,& [C,i,j]_T=-&\iff i<_Vj,& [C,i,A]_T&=+ .\label{readt}
\end{align}
If three names occur in the same order in two views, their signs agree. If they occur in the opposite order, the signs are opposite. At the corner $B$ the view $X$ begins and the view $V$ ends. So $X$ and $\rV$ both begin with $B$, and
\begin{equation}\label{opposite}
[x,y,z]_{\rV}=-[x,y,z]_X\qquad\text{if $x<y<z$ in $X$ and in $\rV$.}
\end{equation}
In the same way $V$ and $\rev T$ begin with $A$, and $T$ and $\rev X$ begin with $C$. In $\rV$ we have for interior $i<_{\rV}j$
\begin{equation}\label{readrv}
[i,j,A]_{\rV}=+\iff i<_Xj,\qquad [B,i,j]_{\rV}=+\iff i<_Tj,\qquad [B,i,A]_{\rV}=+ .
\end{equation}
Indeed $[i,j,A]_{\rV}=[A,j,i]_V$ and $[B,i,j]_{\rV}=[j,i,B]_V$, and we use \eqref{readv}.

\subsection*{Symmetries}
The renaming $A\to C\to B\to A$ takes $X\to V\to T\to X$. We call it \emph{rotation}. Every statement on $X$ and the corner $B$ also holds for $V$ and $A$, and for $T$ and $C$. Next, replace $\chi$ by $-\chi$ and exchange the names of two corners. Then all three orders are reversed, and we get an admissible system again. If we exchange $B$ and $C$, its views are $\rev X,\rev T,\rV$ in the places of $X,V,T$. If we exchange $A$ and $C$, they are $\rV,\rev X,\rev T$ in the places of $X,V,T$. The signs of sorted triples do not change. We call this \emph{reflection}. So a \emph{direction}, that is, one of the six orders $X,\rev X,V,\rV,T,\rev T$, can be taken to any other direction by these symmetries, and the order that begins at the same corner goes to the order that begins at the same corner.

\subsection*{Openings}
\begin{definition}
The \emph{opening} $D_B$ at $B$ is the longest common beginning of $X$ and $\rV$. That is, it is the largest set that consists of the first $|D_B|$ points of $X$ and of the first $|D_B|$ points of $\rV$, in the same order. The openings $D_A$, for $V$ and $\rev T$, and $D_C$, for $T$ and $\rev X$, are defined by rotation. We write $m_A,m_B,m_C$ for their sizes.
\end{definition}
The opening $D_B$ contains $B$. By \eqref{opposite} a cup of $X$ in $D_B$ is a cap of $\rV$ and conversely. So
\begin{equation}\label{nosix}
\text{no six-cup of $X$ or of $\rV$ lies inside $D_B$.}
\end{equation}
If $i\in D_B$ and $j\notin D_B$, then $i$ comes before $j$ in $X$ and in $\rV$. So for interior $i\in D_B$ and $j\notin D_B$ we have $j<_Vi$ and
\begin{equation}\label{inside}
[i,j,C]_X=+ .
\end{equation}

\subsection*{Mutations}
\begin{lemma}[{\cite[Lemma~46]{J}}]\label{mutation}
Let $h<_Xr$ be interior names that are consecutive in $X$, with
\[
[i,h,r]_X=-\ \text{ for all }i<h,\qquad [h,r,j]_X=+\ \text{ for all }j>r .
\]
Suppose that $h$ is not the first point of a five-cap in $X$. Reverse the sign of $\chi$ on the triple $\{A,h,r\}$ and change nothing else. The result is an admissible system. In $X$ the names $h$ and $r$ are exchanged. The orders $V$ and $T$ do not change.

The mirror statement: if $[i,h,r]_X=+$ for all $i<h$, $[h,r,j]_X=-$ for all $j>r$, and $r$ is not the last point of a five-cap in $X$, the same holds. The rotated statements hold for $V$ with the triple $\{C,h,r\}$ and for $T$ with $\{B,h,r\}$.
\end{lemma}
The proof in \cite{J} is for systems with $65$ names, but the number of names is not used. We call such a change a \emph{mutation}. Orientations of triples of interior names never change under mutations. After a mutation all three views are signed orders with $n$ points, so \eqref{eighteen} and Theorem~\ref{family} hold in them, with ranks and labels taken in the new orders. That the cost of the new view is again at least $18$ does not follow from the old system. It follows from \eqref{eighteen} for the new one. This is the reason why we need the bound $b$ for signed orders.

\subsection*{The choice of a system}
Suppose that there is an admissible system. There are finitely many on $n+1$ given names. A \emph{best} system is one for which the pair
\begin{equation}\label{best}
\bigl(\min(m_A,7)+\min(m_B,7)+\min(m_C,7),\ m_A+m_B+m_C\bigr)
\end{equation}
is as large as possible in the lexicographic order. Rotations and reflections of best systems are best.

\section{Normal systems}\label{normal}

\subsection*{Moves}
In an admissible system we allow the following \emph{moves} in each of the views $X,V,T$. We describe them for $X$.

\begin{definition}
\emph{Forward move.} Let $h<r$ be consecutive interior names of $X$, let a six-cup of $X$ run from $h$ to $v$, and let $F$ be a family of six-cups of $X$ strictly before $h$ with $\tau(F)\ge6$ such that
\begin{enumerate}
\item[(F1)] $[i,h,j]=-$ for all live points $i$ of $F$ and all $j$ with $h<j\le v$,
\item[(F2)] $[h,u,j]=+$ for all $u,j$ with $h<u\le v$ and $j>u$.
\end{enumerate}
Exchange $h$ and $r$ as in Lemma~\ref{mutation}. A \emph{backward move} is the mirror image. There a six-cup runs from $v$ to $r$, the family $F$ lies strictly after $r$, and $[j,r,i]=-$ for $v\le j<r$ and live points $i$ of $F$, and $[j,u,r]=+$ for $v\le u<r$ and $j<u$.
\end{definition}

\begin{lemma}\label{legal}
A move is a mutation. The openings do not become smaller.
\end{lemma}
\begin{proof}
By reflection we consider a forward move in $X$. As five points of the six-cup follow $h$, we have $r\le v$, and (F2) gives $[h,r,j]=+$ for $j>r$. Let $i<h$ and let $t$ be the second point of the six-cup. By nonextension $[i,h,t]=-$. If $t\ne r$, then $[h,r,t]=+$, and the four signs of $i<h<r<t$ give $[i,h,r]=-$. Suppose that a five-cap begins with $h,t_1,t_2$. By (F2) $t_1>v$ and $[h,v,t_1]=[h,v,t_2]=+$. As $[h,t_1,t_2]=-$, the four signs of $h<v<t_1<t_2$ give $[v,t_1,t_2]=-$. So $v$ is the first point of a five-cap, but it is an end, a contradiction. So the assumptions of Lemma~\ref{mutation} hold.

The orders $V$ and $T$ do not change, so $D_A$ does not change. If $h\in D_B$, then all members of $F$ lie inside $D_B$, against \eqref{nosix}. So $h,r\notin D_B$, and the first $m_B$ points of $X$ stay the same. Suppose that $r\in D_C$ or $h\in D_C$. As $D_C$ consists of the last points of $X$, $r\in D_C$ in both cases. In $\rev X$ the point $h$ comes after $r$. As $D_C$ is a common beginning of $\rev X$ and $T$ and contains $r$, $h$ comes after $r$ in $T$ too, whether or not $h\in D_C$. But $[B,h,r]=-$ gives $h<_Tr$, a contradiction. So $D_B$ and $D_C$ are still common beginnings.
\end{proof}

\begin{proposition}\label{terminates}
There is no infinite sequence of moves.
\end{proposition}
\begin{proof}
Otherwise there is a sequence of moves that begins and ends with the same system. We consider it as a cycle. By rotation let $X$ change in it. Let $k$ be the largest number such that the points at the places $k$ and $k+1$ of $X$ are exchanged at some time. The points at the places after $k+1$ never change. At a forward move at the places $k,k+1$ at least four points follow $r$, and at a backward move a family of six-cups lies strictly after $r$. So there is an interior name $z$ among the points at the places after $k+1$.

For interior names $i,j$ that are before $z$ in $X$ write $i\prec j$ if $\chi(i,j,z)=+$. By the four signs this relation has no directed triangle, so it is a linear order, and it is the same at all times. When a forward move exchanges $h$ and $r$ at the places $k,k+1$, then $[h,r,z]=+$ and $h\prec r$, so the point at the place $k+1$ is replaced by a smaller one. At a backward move $[h,r,z]=-$, and it is replaced by a larger one. No other move changes the point at this place. So both kinds of moves occur at the places $k$ and $k+1$.

Take a backward move there, let $G$ be its family, and let $G'$ be the family of those members of $G$ that do not contain $C$. As $\tau(G)\ge6$, $\tau(G')\ge5$. The members of $G'$ consist of interior names at places after $k+1$. So they are six-cups of $X$ at all times.

Now take a forward move at the places $k,k+1$, with $h,r,v,F$ as in the definition. We consider the system before this move. Let $f_1<\dots<f_5=v$ be the points of the six-cup after $h$. Let $s,t$ be the first two points of a member of $G'$. Then $s>r>h$. If $s\le v$, then $[h,s,t]=+$ by (F2), and $h$ can be put in front of this member, which gives a seven-cup. So $G'$ lies strictly after $v$. The end label $00$ does not occur in $G'$, because its carrier is $C$. By (F1) and (F2) the assumptions (i) to (iii) of Proposition~\ref{middle} hold for $F$ and $G'$. But $\tau(F)\ge6$ and $\tau(G')\ge5$, a contradiction.
\end{proof}

\begin{definition}
A \emph{normal} system is a best admissible system in which no move is possible.
\end{definition}
If there is an admissible system, there is a best one. By Lemma~\ref{legal} it stays best under moves, and by Proposition~\ref{terminates} we arrive at a normal one. Rotations and reflections of normal systems are normal.

\begin{proposition}\label{chordseven}
Let $Q$ be a view of a normal system or the reversal of a view, and let $G$ be a family of six-cups of $Q$ with $\tau(G)\ge7$. Then $G$ lies below its chord, and its first or its last live point is removable in $G$.
\end{proposition}
\begin{proof}
The second claim follows from the first one by Proposition~\ref{removable}. Let $x$ be the first and $y$ the last live point of $G$, and let $M=\{j:x\le j\le y\}$. If $G$ does not lie below its chord, $M$ has an inner upper point $h$. No member of $G$ has points strictly on both sides of $h$. So every member that contains $h$ begins or ends there. As $\{h\}$ meets all members that contain $h$ and $\tau(G)\ge7$, some members lie strictly before $h$ or strictly after $h$.

\emph{There are members strictly on both sides.} Let $G_1$ be the family of members strictly before $h$ or ending at $h$, and $G_2$ the family of members strictly after $h$ or starting at $h$. Let $l$ and $r$ be the costs of the members strictly before and strictly after $h$. Then $l+r+1\ge7$. By Proposition~\ref{twosides} $l+r=6$. As $\tau(G_1)+\tau(G_2)\ge7$, one of the two families costs more than its strict part. By reflection let $\tau(G_2)>r$. Then the members strictly before $h$ and the family $G_2$ contradict Proposition~\ref{closedside}, because $n\ge45$.

\emph{There are members strictly before $h$ and none strictly after $h$.} The members strictly before $h$ form a family $F$ with $\tau(F)\ge6$. Since $y>h$ is live, some member runs from $h$ to $v=y$. For all live points $i$ of $F$ and $h<j\le v$ we have $[i,h,j]=-$. Suppose that $[h,u,j]=-$ for some $h<u\le v$ and $j>u$. This contradicts Proposition~\ref{obstruction}. So (F1) and (F2) hold. The point $h$ is interior, since $x<h$ and since it starts a six-cup, and so is the next point. So a forward move in $Q$ is possible. If $Q$ is the reversal of a view, this is a backward move in the view. In both cases we have a contradiction. The remaining case is the reflection of this one.
\end{proof}

\subsection*{Eleven points for the positive labels}
\begin{definition}
Let $\cJ_Q$ be the family of all six-cups of $Q$ whose start label and whose end label are positive.
\end{definition}
The six-cups in $\cJ_Q$ may contain low points in their interior. We have $\cJ_{\rev Q}=\cJ_Q$.

\begin{proposition}\label{eleven}
Let $Q$ be a view of a normal system or the reversal of a view, and let $J_0=\cJ_Q,J_1,\dots,J_t$ be a protected run with $0\le t\le6$. Then $\tau(J_t)\le11-t$. In particular $\tau(\cJ_Q)\le11$.
\end{proposition}
\begin{proof}
Suppose $\tau(J_t)\ge12-t$. If $t<6$, the cost is at least $7$. Then by Propositions~\ref{chordseven} and~\ref{protected} there is another protected payment, and the cost decreases by at most $1$. So we can continue the run up to $J_6$, because the cost before the payment number $i$ with $t<i\le6$ is at least $12-(i-1)\ge7$. We get $\tau(J_6)\ge6$. With $P=Q$ all assumptions of Proposition~\ref{sixpayments} are satisfied: the label of the first payment $s$ on the left is positive, so there are $w_1<w_2<s$ with $[w_1,w_2,s]=+$, and the same holds on the right. This is a contradiction.
\end{proof}
There is no slack here: before the sixth payment the cost may be exactly $7$. Theorem~\ref{family} alone gives $13-t$. The proposition holds for every protected run. It is not necessary that the payments are chosen in a special way.

\subsection*{Low points and the count}
Let $Z_Q$ be the set of all points of $Q$ that are low with height at most $3$ or right-low with $g\le3$. So $|Z_Q|\le8$ and $Z_{\rev Q}=Z_Q$. \emph{These points belong to $Z_Q$ whether or not a six-cup starts or ends there.} If $S'$ is a transversal of $\cJ_Q$, then $S'\cup Z_Q$ is a transversal of $Q$, because every six-cup that is not in $\cJ_Q$ starts or ends at a point of $Z_Q$. It is enough to take those points of $Z_Q$ whose low label occurs at a start or at an end of $Q$.

We say that $Q$ is \emph{full} if it has low points of heights $0,1,2$ and $3$. If $|Z_Q|=8$, then $Q$ and $\rev Q$ are full. If $|Z_Q|\ge7$, then $Q$ or $\rev Q$ is full.

\begin{lemma}\label{sevenlow}
Let $Q$ be a view of a normal system or the reversal of a view.
\begin{enumerate}
\item[(i)] At least seven of the eight low labels occur in $Q$, at seven different points. In particular $|Z_Q|\ge7$, and at least three low start labels and three low end labels occur.
\item[(ii)] None of the first seven points of $Q$ is right-low with $g\le3$.
\item[(iii)] $\tau(\cJ_Q)\ge10$. If $|Z_Q|=7$ or if only seven low labels occur, then $\tau(\cJ_Q)=11$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) and (iii) follow from $18\le\tau(Q)\le z+\tau(\cJ_Q)\le z+11$, where $z$ is $|Z_Q|$ or the number of different carriers of low labels that occur.

(ii) Let $y$ be one of the first seven points. At least $n-7\ge38>21$ points come after the first seven. As there is no seven-cup, there is a four-cap among them. If $y$ is right-low, $y$ can be put in front of it, and $g(y)\ge4$.
\end{proof}

The next lemma is used three times.
\begin{lemma}\label{release}
Let $Q$ be a view of a normal system or the reversal of a view. Let $y$ be a point of $Q$ such that $[i,j,y]=+$ for all $i<j<y$. Then all ends of $Q$ are $\ge y$, and $\cJ_Q$ has a transversal with at most $11$ points that contains no point before $y$.
\end{lemma}
\begin{proof}
If an end $e$ comes before $y$ and $z,e$ are the last two points of a six-cup, then $[z,e,y]=-$ by nonextension, a contradiction. This is the first claim. Moreover $D(i,y)\le1$ for all $i<y$, so $A(y)\le1$. If $a<y$ is positive, then $[i,j,a]=[j,a,y]=+$ for some $i<j<a$, and so
\begin{equation}\label{threeedges}
I(a,y)\ge3 .
\end{equation}

We construct a protected run $J_0=\cJ_Q,J_1,\dots$ in which all payments are made on the right. Suppose that $\tau(J_i)\ge7$ and that some member of $J_i$ starts before $y$. Then the first live point $a$ of $J_i$ comes before $y$. It is the start of a member of $\cJ_Q$, so it is positive, and by \eqref{threeedges} and $A(y)\le1$ it is obstructed. By Propositions~\ref{chordseven} and~\ref{protected} the last live point is protected, and we pay it. By Proposition~\ref{eleven} $\tau(J_i)\le11-i$, so we stop at some $J_t$ with $t\le5$. All payments are $\ge y$.

\emph{No member of $J_t$ starts before $y$.} Then all live points of $J_t$ are $\ge y$. We take a transversal of $J_t$ with at most $11-t$ live points, or the empty set if $J_t$ is empty, and add the $t$ payments.

\emph{Some member of $J_t$ starts before $y$.} Then $k=\tau(J_t)\le6$. Let $S_0$ be a transversal of $J_t$ with $k$ points. If no point of $S_0$ comes before $y$, we add the payments and get at most $k+t\le11$ points. Otherwise let $S_1$ be the set of all points of $S_0$ that are $\ge y$. Then $|S_1|\le k-1$. Let $E$ be the set of the last points of those members of $J_t$ that do not meet $S_1$. Each of these members contains a point before $y$, so it starts at a point $a<y$. Let $e<f$ be in $E$, and let such a member run from $a$ to $f$. Then $a<y\le e<f$. By \eqref{threeedges}, the chord property and the mixed chord rule $O(e,f)\le2$. As $e$ is right-positive, $R(e)\ne R(f)$ by Lemma~\ref{equal}. So the points of $E$ have different end labels. As $t$ different end labels have been removed, $|E|\le6-t$. The payments, $S_1$ and $E$ meet all members of $\cJ_Q$, and they are at most
\[
t+(k-1)+(6-t)=k+5\le11
\]
points, all of them $\ge y$.
\end{proof}
The set in this lemma meets every member of $\cJ_Q$ without the help of low points. There is no slack in the last count.

\section{Openings with at most six points}\label{short}

From now on we work in a normal system. In this section we consider the corner $B$ and the two orders $X$ and $\rV$ that begin there. By symmetry the results hold in every direction. We write $D=D_B$ and $m=|D|$, and we suppose $m\le6$. As $n\ge45$, there are interior names outside $D$. Let $U$ be the first point of $X$ outside $D$ and $J$ the first point of $\rV$ outside $D$.

\begin{lemma}\label{front}
$U$ and $J$ are interior and $U<_XJ$. In $X$ we have $[i,J,j]=-$ for all $i<J<j$ outside $D$, and $[d,j,J]=+$ for $d\in D$ and $U\le j<J$. In particular $[i,J,C]_X=-$ for $U\le_Xi<_XJ$.
\end{lemma}
\begin{proof}
This is \cite[Lemma~32]{J}. For completeness we repeat the proof. $C$ is the last point of $X$ and $A$ the last point of $\rV$, so $U$ and $J$ are interior, and they are different because $D$ is longest. Every interior name outside $D\cup\{J\}$ comes before $J$ in $V$. Let $i<J<j$ be outside $D$ in $X$. By \eqref{readx} $[i,J,C]=-$. If $j\neq C$, then $[J,j,C]=+$, and the four signs of $i<J<j<C$ give $[i,J,j]=-$. Let $d\in D$ and $U\le j<J$. Then $[j,J,C]=-$ and $[d,j,C]=+$, by \eqref{inside} or, for $d=B$, by \eqref{readx}. The four signs of $d<j<J<C$ give $[d,j,J]=+$.
\end{proof}

Let $F$ be the family of six-cups of $X$ that avoid $D$. By \eqref{eighteen} $\tau(F)\ge18-m\ge12$. By Proposition~\ref{chordseven} $F$ lies below its chord. So by Lemma~\ref{front} the first and the last live point of $F$ are not on different sides of $J$. So one of the following holds.
\begin{itemize}
\item \emph{$X$ is on the left at $B$}: all members of $F$ end at or before $J$.
\item \emph{$X$ is on the right at $B$}: all members of $F$ start at or after $J$.
\end{itemize}
The members of $F$ that avoid $J$ have cost at least $17-m\ge11$. For $\rV$ we use the same words, with $U$ in the place of $J$.

\begin{lemma}\label{leftside}
Let $X$ be on the left at $B$. Then $g_X(J)=1$, and $g_X(e)\ge2$ for the last point $e\neq J$ of every member of $F$.
\end{lemma}
\begin{proof}
If $[J,u,v]=-$ for some $J<u<v$, the points outside $D$ before $J$ have cost at most $10$ by Lemma~\ref{front} and Proposition~\ref{oneside}, a contradiction. As $J\ne C$, $g(J)=1$. For $e$ use $[e,J,C]=-$.
\end{proof}

\begin{lemma}\label{rightside}
Let $X$ be on the right at $B$. Then $D$ contains a four-cap of $X$, so $m\ge4$. Moreover $\tau(F)\le14$, and every start of a member of $F$ has a label among $22,32,33$. All points $w$ with $U\le_Xw\le_XJ$ are last points of five-caps.
\end{lemma}
\begin{proof}
\emph{$[i,j,J]=+$ for all $i<j<J$ with $j\ge U$.} For $i\in D$ this is Lemma~\ref{front}. For $i\ge U$ suppose $[i,j,J]=-$. By Lemma~\ref{front} $[j,J,z]=-$ for all $z>J$, and by the mirror statement in Proposition~\ref{oneside} the points after $J$ have cost at most $10$, a contradiction.

\emph{$J$ is the last point of a five-cap.} Suppose not. We move $J$ to the left in $X$, past the points $j$ with $U\le j<J$, one at a time. Consider the step from $j,J$ to $J,j$. For every earlier $i$ we have $[i,j,J]=+$. For every later $z$ we have $[j,J,z]=-$, by Lemma~\ref{front} if $z>J$ in the original order, and otherwise because $J$ has passed $z$ and $[j,z,J]=+$ was reversed. No five-cap ends at $J$, since the triples before $J$ have not changed. So each step is a mutation. In the end the first $m+1$ points of $X$ are $D$ and $J$, in the order of $\rV$. So $m_B$ has become larger, and as $m\le6$, so has $\min(m_B,7)$. The orders $V$ and $T$ and hence $D_A$ have not changed. The opening $D_C$ consists of the last $m_C$ points of $X$. If it contained $J$, it would contain the members of $F$ that avoid $J$, against \eqref{nosix}. So it lies strictly after $J$ and has not changed either. This contradicts the choice of a best system.

Let $c_1,c_2,c_3,c_4,J$ be a five-cap. As $[c_3,c_4,J]=-$, we have $c_4\in D$ by the first claim. So $c_1,\dots,c_4$ is a four-cap in $D$. Let $U\le w<J$. In the four signs of $c_3<c_4<w<J$ the second is $-$ and the third is $+$, so $[c_3,c_4,w]=-$. So $c_1,c_2,c_3,c_4,w$ is a five-cap for all $w$ with $U\le w\le J$, and no such $w$ is a start.

So all starts $s$ of members of $F$ are after $J$. As there is no six-cap, $[c_4,J,s]=+$, and $[U,J,s]=-$ by Lemma~\ref{front}. So $I(J,s)\ge2$ and $D(J,s)\ge2$, and $A(s)\ge2$. At most three start labels are left, and $\tau(F)\le3+10+1=14$.
\end{proof}
In both lemmas Proposition~\ref{oneside} is used with no slack: for $m=6$ the cost of the members that avoid $J$ may be exactly $11$.

\begin{proposition}\label{fourlong}
$m\ge4$.
\end{proposition}
\begin{proof}
Suppose that $m\le3$. Then $D$ is a cup or a cap of $X$, or it has at most two points. By \eqref{opposite} and by the reflection that exchanges $X$ and $\rV$ we may assume that $D$ is a cap of $X$ and a cup of $\rV$ if $m=3$. By Lemma~\ref{rightside} $X$ is on the left at $B$. All points of $D$ are low in $X$, with heights $0,\dots,m-1$.

\emph{The end label of $J$ in $X$ is $11$.} By Lemma~\ref{leftside} $g_X(J)=1$. We have to find an interior point after $J$ in $X$. As $D$ is a cup of $\rV$ or has at most two points, at most two points of $D$ are low in $\rV$. By Lemma~\ref{sevenlow}(i) at least three low start labels occur in $\rV$. So there is a low point $r\notin D$ of $\rV$ that is a start, and $J\le_{\rV}r$. If $J<_{\rV}r$, then $[B,J,r]_{\rV}=-$. If $r=J$, let $f$ be the second point of a six-cup that starts at $J$. Then $[B,J,f]_{\rV}=-$ by nonextension. So in both cases $[B,J,j]_{\rV}=-$ for some point $j$ after $J$ in $\rV$. As $[B,J,A]_{\rV}=+$, $j$ is interior, and the four signs of $B<J<j<A$ give $[J,j,A]_{\rV}=+$, that is, $J<_Xj$ by \eqref{readrv}. As $g_X(J)=1$, $[J,j,C]_X=+$, and $J$ is right-positive.

Now pay the $m$ points of $D$, the carriers of the other low start labels, the carriers of the end labels $20$ and $30$, and a transversal of $\cJ_X$ with at most $11$ points. There are at most $4-m$ other low start labels. We claim that this is a transversal of $X$. A six-cup that avoids $D$ is in $F$. If its start label is low, its start is paid. Its last point is $J$, with label $11$, or it has $g\ge2$ by Lemma~\ref{leftside}. So if its end label is low, it is $20$ or $30$. The transversal has at most $m+(4-m)+2+11=17$ points, a contradiction.
\end{proof}

\subsection*{A low point that belongs to the next opening}
\begin{lemma}\label{slide}
Suppose that $D$ contains no four-chain. Then $X$ and $\rV$ are both on the left at $B$. If $U$ is low in $X$, then $U\in D_A$. If $J$ is low in $\rV$, then $J\in D_C$.
\end{lemma}
\begin{proof}
The first claim follows from Lemma~\ref{rightside} for $X$ and for $\rV$. The last two claims are reflections of each other. Let $U$ be low in $X$. By Lemma~\ref{leftside} for $\rV$ we have $g_{\rV}(U)=1$, and by Lemma~\ref{front} for $\rV$ we have $[i,U,j]_{\rV}=-$ for all $i<U<j$ in $\rV$ with $i\notin D$.

\emph{All interior points before $U$ in $\rV$ are before $U$ in $T$.} For $d\in D\setminus\{B\}$ this holds because $[B,d,U]_X=-$. Let $i\notin D$ and $i<_{\rV}U$. Then $U<_Xi$, and $[U,i,C]_X=-$ since $U<_Vi$. The four signs of $B<U<i<C$ in $X$ are $[B,U,i],+,+,-$. So $[B,U,i]_X=+$ and $i<_TU$.

\emph{Interior points after $U$ in $\rV$.} Let $y$ be such a point. Then $U<_Ty$ if and only if $[B,U,y]_{\rV}=+$, by \eqref{readrv}. Let $U<y<z$ in $\rV$, with $z$ interior. Then $[U,y,z]_{\rV}=+$. If $U<_Ty$, then all four signs of $B<U<y<z$ in $\rV$ are positive. So $U<_Tz$, and $[B,y,z]_{\rV}=+$ gives $y<_Tz$. Let $\Sigma$ be the set of all interior points after $U$ in $T$. We have shown that $\Sigma\cup\{A\}$ consists of the last points of $\rV$ and of the last points of $T$, in the same order.

If $\Sigma\cup\{A\}$ consists of all points after $U$ in $\rV$, then $\{U\}\cup\Sigma\cup\{A\}$ is a common end of $\rV$ and $T$, so $U\in D_A$. Suppose that this is not the case. Then the points $y$ after $U$ in $\rV$ that are not in $\Sigma\cup\{A\}$ follow immediately after $U$, and $[B,U,y]_{\rV}=-$. In particular $U\notin D_A$. As $D_A$ consists of last points of $T$, no such $y$ is in $D_A$ either, because $y<_TU$. We move $U$ to the right in $\rV$, past these points $y$, one at a time. Consider the step from $U,y$ to $y,U$. For every later point $z$ we have $[U,y,z]_{\rV}=+$. For every earlier $i$ we have $[i,U,y]=-$. This is clear for $i=B$. For $i=d\in D\setminus\{B\}$ we have $[B,d,U]_{\rV}=+$, because $U$ is low in $X$, and $[B,U,y]_{\rV}=-$. So the four signs of $B<d<U<y$ give $[d,U,y]_{\rV}=-$. For $i\notin D$ with $i<_{\rV}U$ in the original order it is one of the signs above, and if $U$ has passed $i$, it is the reversal of $[U,i,y]=+$. No five-cap begins with $U$, since all triples that begin with $U$ are positive. So each step is a mutation in $V$. In the end $U$ comes immediately before $\Sigma\cup\{A\}$ in $\rV$. So $D_A$ now contains $\{U\}\cup\Sigma\cup\{A\}$ and has become larger. The opening $D_C$ has not changed, because $X$ and $T$ have not changed, and $D_B$ has not become smaller, because the first $m$ points of $\rV$ are the same. So the first number in \eqref{best} has not become smaller, and the second one has become larger, a contradiction.
\end{proof}

\section{Some opening contains a four-chain}\label{nochain}

\begin{theorem}\label{fourchain}
In a normal system at least one of the three openings contains a four-chain.
\end{theorem}
A four-cup of $X$ in $D_B$ is a four-cap of $\rV$, so it does not matter in which of the two orders we read the opening. The proof fills this section. \emph{Suppose that no opening contains a four-chain.} Then each has at most $6$ points, by the bound for $(4,4)$, and at least $4$ points, by Proposition~\ref{fourlong}. By Lemma~\ref{slide} all six directions are on the left at the corner where they begin. We note two consequences. As an opening contains neither a four-cup nor a four-cap, it contains three-cups and three-caps, in each of its two orders. And its low points, in each of the two orders, have height at most $2$, since a four-cap ends at a low point of height $3$.

\subsection*{All directions are present}
We describe the direction from $B$ to $C$, that is, the order $X$. Let $D=D_B$, $m$, $U$, $J$ and $F$ be as in Section~\ref{short}. We say that the direction is \emph{present} if $J\in D_C$. For the other five directions the notion is defined by symmetry.

\begin{lemma}\label{present}
All six directions are present.
\end{lemma}
\begin{proof}
By symmetry suppose that $J\notin D_C$. As $D_C$ consists of the last points of $X$, all points $\le_XJ$ come before $D_C$. The members of $F$ avoid $D$ and end at or before $J$. So all their points are in the interval from $U$ to $J$ in $X$.

\emph{Transversals of $\cJ_X$.} A low start of a member of $F$ comes after a three-cap in $D$, so it has height $3$. In the same way a right-low last point of a member of $F$ has $g=3$, because a three-cap in $D_C$ comes after it. So two points meet all members of $F$ with a low label, and the family $F'$ of the other members satisfies
\[
\tau(F')\ge\tau(F)-2\ge(18-m)-2=16-m .
\]
Let $S'$ be a transversal of $\cJ_X$ with at most $11$ points. As $F'\subseteq\cJ_X$, at least $16-m$ points of $S'$ are between $U$ and $J$. So at most $m-5$ points of $S'$ are in $D\cup D_C$. In particular $m\ge5$. At most three points of $D$ are low, so $D$ has at least $m-3$ positive points, and one of them is not in $S'$. By Lemma~\ref{sevenlow}(ii) positive points of $D$ are not in $Z_X$, and the low points of $D$ are in $Z_X$ because their heights are at most $2$. So the first omitted point of the transversal $S'\cup Z_X$ is a positive point of $D$. This set has at most $11+8=19$ points, and we can clean up. As $\tau(X)\ge18$, we have $|S'|=11$, and $S'\cup Z_X$ has exactly $19$ points. By reflection the right-low points of $D_C$ are in $Z_X$ and the right-positive ones are not. If a right-positive point of $D_C$ is not in $S'$, then the last omitted point is right-positive and lies in $D_C$, and we can also clean up there. This gives $17$ points, a contradiction. So $S'$ contains all right-positive points of $D_C$. There is at least one, since $D_C$ has at least four points and at most three right-low ones. Hence $m-5\ge1$. So $m=6$, and exactly one point of $S'$ is in $D\cup D_C$. We have shown: \emph{every transversal of $\cJ_X$ with at most $11$ points has $11$ points, meets $D_C$ and does not meet $D$.} In particular $\tau(\cJ_X)=11$.

\emph{The contradiction.} There is a transversal of $\cJ_X$ with $11$ points that are all live for $\cJ_X$. So some member of $\cJ_X$ meets $D_C$. It ends in $D_C$, so it is not in $F$ and starts in $D$. Hence the first live point $x$ of the whole family $\cJ_X$ is in $D$, and its last live point $y$ is in $D_C$. By Proposition~\ref{chordseven} $\cJ_X$ lies below its chord, which goes from $x$ to $y$. We have $J<_Xy$. As $y$ is right-positive, there are $v<v'$ after $y$ with $[y,v,v']=+$. By Lemma~\ref{leftside} $g_X(J)=1$, so $[J,y,v]=+$. This gives $O(J,y)\ge3$. As $B(J)\le g(J)=1$, the point $y$ is obstructed. By Proposition~\ref{protected} $x$ is protected in $\cJ_X$. We pay $x$. By Proposition~\ref{eleven} the remaining family has a transversal with at most $10$ points. With $x$ we get a transversal of $\cJ_X$ with at most $11$ points that meets $D$, a contradiction.
\end{proof}

\subsection*{Seven low labels}
\begin{lemma}\label{thirty}
In every view at least one of the two low labels $30$, for starts and for ends, does not occur.
\end{lemma}
\begin{proof}
By rotation we consider $X$. Let $U$ be the first point of $X$ outside $D_B$ and $Z$ the last point of $X$ outside $D_C$. In the direction from $B$ to $A$, the order $\rV$, the point $U$ is the first point of the other order $X$ outside $D_B$. As this direction is present, $U\in D_A$. In the same way $Z\in D_A$, because the direction from $C$ to $A$ is present. These points are different as $n\ge45$.

\emph{$U$ and $Z$ are among the first three interior points of $D_A$.} By Lemma~\ref{leftside} for $\rV$ we have $g_{\rV}(U)=1$. So all pairs before $U$ in $V$ turn positively into $U$. If four points come before $U$ in $V$, they are in $D_A$ and contain a three-cup, because $D_A$ has no four-cap, and with $U$ we get a four-cup in $D_A$, a contradiction. So at most three points come before $U$ in $V$, and one of them is $A$. For $Z$ we argue in $\rev T$.

Suppose now that both labels $30$ occur in $X$. Let $r$ be the low point of height $3$, and let $r,f,x_3,\dots,x_6$ be a six-cup of $X$. As $D_B$ has no four-cap, $r\notin D_B$ and $U\le_Xr$. If $U\neq r$, then $[B,U,r]_X=-$ and $[B,r,C]_X=+$, so the four signs of $B<U<r<C$ give $[U,r,C]_X=+$. By nonextension $[B,r,f]_X=-$, and in the same way $[r,f,C]_X=+$. So $f<_Vr\le_VU$. Hence $r$ and $f$ are among the first three interior points of $V$, which are those of $D_A$. If $f\ge_XZ$, then $x_3,\dots,x_6$ are in $D_C$, which has no four-cup. So $r<_Xf<_XZ$. So neither $r$ nor $f$ is $Z$, and one of them is $U$. As $U\le_Xr<_Xf$, $r=U$, and $f$ is the third one of the three points. In particular $f<_VU$.

By reflection the carrier of the end label $30$ is $Z$, a six-cup of $X$ ends with $f,Z$, where $f$ is again the one of the three points that is not $U$ or $Z$, and $f$ comes before $Z$ in $\rev T$. As $f$ comes before $U$ and before $Z$ in $D_A$, it is the second point of $V$.

So every interior point other than $f$ comes after $f$ in $V$. For $i<f<j$ in $X$ we get $[i,f,C]_X=+$, for $i=B$ by \eqref{readx}, and $[f,j,C]_X=-$ if $j\neq C$. The four signs of $i<f<j<C$ give $[i,f,j]_X=+$. So all triples with middle point $f$ are positive. Now $f,x_3,\dots,x_6$ is a five-cup that begins with $f$, and there is a five-cup that ends at $f$. Together they form a nine-cup, a contradiction.
\end{proof}

\begin{lemma}\label{fullypaid}
In every view exactly seven low labels occur, among them $00$, $10$ and $20$ for starts and for ends. Let $S'$ be a transversal of $\cJ_X$ with at most $11$ points, and let $Z'$ be the set of the carriers of the seven low labels that occur in $X$. Then $S'\cup Z'$ is a transversal of $X$ with exactly $18$ points, and it contains $D_B$ and $D_C$.
\end{lemma}
\begin{proof}
The first claim follows from Lemmas~\ref{sevenlow}(i) and~\ref{thirty}. The set $S'\cup Z'$ is a transversal of $X$ with at most $18$ points, so it has exactly $18=\tau(X)$ points. The low points of $D_B$ have heights at most $2$, so they are in $Z'$. If a positive point of $D_B$ is not in $S'\cup Z'$, then the first omitted point is positive, and we can clean up, a contradiction. For $D_C$ we use the reflection.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{fourchain}}]
Let $B,b,p,d$ be the first four points of $D_B$. By the reflection that exchanges $X$ and $\rV$ we may assume that $B,b,p$ is a cap of $X$ and a cup of $\rV$.

\emph{$d<_Tb$.} As $D_B$ has no four-cup of $\rV$, a three-cap of $\rV$ lies in $\{B,b,p,d\}$. So all low points of $\rV$ after $d$ have height at least $3$. By Lemma~\ref{fullypaid} for the view $V$ the start label $20$ occurs in $\rV$. Its carrier is not $B$ or $b$, and it is not $p$, since $[B,b,p]_{\rV}=+$. So it is $d$. Hence $[B,b,d]_{\rV}=-$ and $[B,b,d]_X=+$, that is, $d<_Tb$.

\emph{A private cup at $p$.} The point $p$ is low in $X$ with height $2$. Let $S'\cup Z'$ be as in Lemma~\ref{fullypaid}. It has $\tau(X)$ points, so there is a six-cup $K$ of $X$ that meets it only in $p$. As $D_B$ and $D_C$ are contained in $S'\cup Z'$, the first point of $K$ is $p$, and $K$ avoids $D_C$. Let $W$ be the first point of $T$ outside $D_C$. The order $\rev X$ is on the left at $C$. So all six-cups of $X$ that avoid $D_C$ start at or after $W$ in $X$, and $W\le_Xp$. By Lemma~\ref{leftside}, for the direction $\rev X$ at $C$, $h_X(W)=1$. But $h_X(B)=0$ and $h_X(p)=2$. So $W=b$. On the other hand $d\in D_B$ is not in $D_C$, since $n\ge45$, and $d<_Tb=W$. This contradicts the choice of $W$.
\end{proof}

\section{Four-cups near the end of a view}\label{marks}

\begin{definition}
Let $Q$ be one of the six orders $X,\rev X,V,\rV,T,\rev T$, and let $D$ be the opening at the corner where $Q$ begins. The \emph{piece} at this corner consists of the first $\min(|D|,7)$ points of $D$. We say that $Q$ is \emph{marked} if the piece contains a four-cup of $Q$ and the first five points of $Q$ are not a five-cap contained in the piece.
\end{definition}
So a view can be marked at its beginning, and its reversal can be marked, which concerns the other end. As $n\ge45$, the pieces at the two ends of a view are disjoint. By \eqref{nosix} no six-cup of $Q$ lies inside the opening, so all ends of $Q$ come after the opening at its beginning.

\begin{lemma}\label{hasmark}
\textup{(i)} If the piece at a corner contains a four-chain, one of the two orders that begin there is marked.

\noindent\textup{(ii)} If the piece at a corner contains no four-chain, the opening there has at most six points, and both orders that begin there are on the left there.
\end{lemma}
\begin{proof}
(i) The four-chain is a four-cup in one of the two orders. Let this order be $Q$ and the other one $Q'$. If $Q$ is not marked, the first five points of the piece are a five-cap of $Q$. By \eqref{opposite} they are a five-cup of $Q'$, and $Q'$ is marked.

(ii) If the opening has at least seven points, its first seven points contain a four-chain by the bound for $(4,4)$. So the piece is the whole opening, and we use Lemma~\ref{slide}.
\end{proof}

\begin{lemma}\label{xz}
Let $Q$ be marked and full. Among the four-cups in the piece choose one whose third point $x$ comes as early as possible, and among these one whose last point $z$ comes as early as possible.
\begin{enumerate}
\item[(i)] $x$ and $z$ are positive and $I(x,z)\ge3$.
\item[(ii)] All low points before $x$ have height at most $3$. If a positive point comes before $x$, all low points before $z$ have height at most $3$.
\item[(iii)] At most two positive points come before $x$. If there are two, $x$ is the sixth and $z$ the seventh point of $Q$. The low point $d$ of height $2$ and the second positive point $v$ satisfy $d<v<x$, neither of them is one of the first two points of $Q$, and $I(d,v),I(d,x),I(v,x)\ge2$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) is clear. As $z$ is one of the first seven points, $x$ is at most the sixth.

(ii) If a low point of height $4$ comes before $x$, a five-cap ends there. So it is the fifth point, and the first five points are a five-cap in the piece, a contradiction. If a low point of height $4$ comes before $z$, five low points come before $z$, because $Q$ is full and the heights of low points increase. If also a positive point comes before $x$, then this point and $x$ are two positive points before $z$, and at least seven points come before $z$, a contradiction.

(iii) If $x$ is the third or the fourth point, at most one positive point comes before it, since the first two points are low. Let $x$ be the fifth or the sixth point. By the choice of $x$ the first four points are not a cup. So there is a three-cap among them, and all later low points have height at least $3$. As $Q$ is full, there is a low point $d$ of height $2$, and it is one of the first four points. So three of these four points are low. If $x$ is the fifth point, at most one positive point comes before it. Let $x$ be the sixth point, so that $z$ is the seventh, and let two positive points $u<v$ come before $x$. Then $v$ is the fifth point, and $d<v$. The low point $r$ of height $3$ exists. It is not one of the first seven points, which are the first two points, $d,u,v,x$ and $z$. So all points before $z$ have height at most $2$, since otherwise $h(r)\ge4$. By the choice of $x$ we have $I(u,v),I(u,x),I(v,x)\le2$. By Lemma~\ref{equal} none of $L(u)\ge L(v)$, $L(u)\ge L(x)$ and $L(v)\ge L(x)$ holds. As these labels are among $11<21<22$, they are $11,21,22$ in this order. So $d$, $v$ and $x$ have height $2$, and the first statement of Lemma~\ref{equal} gives $I\ge2$ for all three pairs.
\end{proof}

\subsection*{Omitting a point near a four-cup}
Let $Q$ be a view or the reversal of a view, and let $Q$ be marked and full. If $\rev Q$ is also marked and full, we may also consider the other side. We call a side that we consider \emph{requested}. For the left side let $x,z$ be as in Lemma~\ref{xz}. For the right side let $x',z'$ be the corresponding points of $\rev Q$. So $z'<x'$ and $O(z',x')\ge3$, and $z<z'$, since the pieces are disjoint. By Lemma~\ref{sevenlow}(ii) positive points $\le z$ are not in $Z_Q$, and right-positive points $\ge z'$ are not in $Z_Q$.

\smallskip\noindent\textbf{The payments.}
We construct a protected run $J_0=\cJ_Q,J_1,J_2,\dots$. The left side is \emph{settled} at $J_i$ if some positive point $\le x$ is not live for $J_i$ and has not been paid. Otherwise it is \emph{pending}. A settled side stays settled, because all payments are live points and live points only disappear. The same definitions are used on the right. We stop when all requested sides are settled, or when the cost is at most $6$.

Let the left side be requested and pending at $J_i$, and suppose that $x$ has not been paid. Then all positive points $\le x$ that have not been paid are live. The first live point is positive, so it is the first positive point that has not been paid, and it is $\le x$. We say that the side is \emph{blocked} if it is $x$. As all ends come after the opening, points $\le z$ are paid on the left only.

\begin{lemma}\label{blocked}
Let $\tau(J_i)\ge7$.
\begin{enumerate}
\item[(i)] If the left side is blocked at $J_i$, the last live point of $J_i$ is protected.
\item[(ii)] The two sides are not both blocked at $J_i$.
\end{enumerate}
\end{lemma}
\begin{proof}
The family $J_i$ lies below its chord. (i) The chord goes from $x$ to the last live point $y$. Let $x<z\le j<y$. As $I(x,z)\ge3$, the mixed chord rule gives $O(j,y)\le2$. All last points of members come after $z$. So Lemma~\ref{equal} shows that $y$ is removable. Suppose that $y$ is obstructed. By the mirror statement of Lemma~\ref{obstructed}(i) there is a point $w<y$ with $O(w,y)\ge3$ such that all starts of members of $J_i$ are $\le w$. There are at least seven starts, and all are $\ge x$. But only five of the first seven points are $\ge x$, because $x$ is at least the third one. So $w>z$, and $O(w,y)\ge3$ contradicts what we have just shown.

(ii) Otherwise the chord goes from $x$ to $x'$. We have $z<z'<x'$ and $O(z',x')\ge3$, again a contradiction.
\end{proof}
As long as we do not stop, the cost is at least $7$, and we pay as follows. If the left side is blocked, we pay the last live point, and if the right side is blocked, we pay the first one. Otherwise we pay any protected one of the two points. It exists by Propositions~\ref{chordseven} and~\ref{protected}. So $x$ is not paid while the left side is pending, and by Lemma~\ref{xz}(iii) \emph{at most two payments are made on a side while it is pending.}

By Proposition~\ref{eleven} and Lemma~\ref{sevenlow}(iii) $10-i\le\tau(J_i)\le11-i$. So we stop at some $J_t$ with $t\le5$, and if a requested side is still pending then, $t\in\{4,5\}$ and $\tau(J_t)\le6$.

\begin{proposition}\label{onerequest}
Let $Q$ be a view or the reversal of a view that is marked and full. Then there are $c\in\{1,2\}$, a transversal $S$ of $Q$ with $Z_Q\subseteq S$ and $|S|\le10+|Z_Q|+c$, and a set $R\subseteq S$ with $c$ points, contained in the piece at the beginning of $Q$, such that $S\setminus R$ is also a transversal of $Q$. If $c=2$, the first two points of $Q$ are not in $R$. In particular $|Z_Q|=8$.
\end{proposition}
\begin{proposition}\label{tworequests}
Let $Q$ be a view such that $Q$ and $\rev Q$ are marked and full. Then there is a protected run $J_0=\cJ_Q,\dots,J_4$ with two payments on the left and two on the right, and exactly two positive points of $Q$ come before the point $x$ of Lemma~\textup{\ref{xz}}. The two payments on the left are these points. The mirror statement holds on the right.
\end{proposition}
\begin{proof}[Proof of Propositions~\textup{\ref{onerequest}} and~\textup{\ref{tworequests}}]
In the first proposition we request only the left side, in the second one both. We take the run from above, which stops at $J_t$.

\emph{All requested sides are settled at $J_t$.} Let $S$ consist of $Z_Q$, the $t$ payments and a transversal of $J_t$ with at most $11-t$ live points. This is a transversal of $Q$ with at most $11+|Z_Q|$ points. On the left some positive point $\le x$ is not in $S$, and by Lemma~\ref{xz}(ii) all low points before $x$ are in $Z_Q$. So the first omitted point is positive, and by Lemma~\ref{cleanup} we can remove a point $r$ that is not the first point of $Q$. With $c=1$ and $R=\{r\}$ the first proposition is proved. If both sides are requested, we also clean up on the right. The two points that we remove lie in different pieces, and we get at most $11+|Z_Q|-2\le17$ points, a contradiction.

\emph{Both sides are requested and pending at $J_t$.} At most two payments have been made on each side, so $t=4$, and there are two on each side. The first live point has always been the first positive point that has not been paid. This gives the claims of the second proposition.

\emph{Exactly one requested side is pending at $J_t$.} By reflection let it be the left one. Let $k=\tau(J_t)\le6$ and $s=11-t-k\ge0$. Let $\rho\le2$ be the number of payments on the left, and let $c=2$ if $\rho=2$ and $c=1$ otherwise. The other $t-\rho$ payments have removed different end labels. So the number of end labels that occur in $J_t$ is at most
\begin{equation}\label{endlabels}
6-(t-\rho)=1+s+\rho-(6-k)\le1+s+\rho .
\end{equation}
Let $S_0$ be a transversal of $J_t$ with $k$ live points, and let $S_1$ consist of $Z_Q$, the $t$ payments and $S_0$. So $S_1$ is a transversal of $Q$ with at most $11-s+|Z_Q|$ points.

\emph{A direct omission.} Suppose that a positive point $\le x$ is not in $S_1$, or that $\rho\ge1$ and a positive point $\le z$ is not in $S_1$. By Lemma~\ref{xz}(ii) the low points before it are in $Z_Q$. So the first omitted point is positive, and by Lemma~\ref{cleanup} we can remove a point $r$ before it. If only the left side is requested, we put $S=S_1$, $c=1$ and $R=\{r\}$, also if $\rho=2$. If both sides are requested, the right side is settled at $J_t$. So a right-positive point $\ge x'$ is not in $S_1$, because $S_0$ consists of live points. As $r$ is in the left piece, which is disjoint from the right one, we can also clean up on the right. We get at most $11+|Z_Q|-2\le17$ points, a contradiction.

\emph{Exchange at $x$.} Now suppose that there is no such point. As $x$ has not been paid, $x\in S_0$. Let $E$ be the set of the last points of those members of $J_t$ that meet $S_0$ only in $x$. These members start at $x$, because all positive points before $x$ are in $S_1$. Let $e<f$ be in $E$. As $z<e$, the chord from $x$ to $f$ and the mixed chord rule give $O(e,f)\le2$. So $R(e)\neq R(f)$ by Lemma~\ref{equal}, and by \eqref{endlabels} $|E|\le1+s+\rho$.

Let $|E|\le c+s$. Put $S=(S_1\setminus\{x\})\cup E$. Then $|S|\le11-s+|Z_Q|-1+c+s=10+|Z_Q|+c$. We claim that $S$ is a transversal of $Q$. A six-cup $K$ that avoids $S$ avoids $Z_Q$, so it is in $\cJ_Q$, and it avoids the payments, so it is in $J_t$. So it meets $S_0$ only in $x$ and ends in $E$, a contradiction.

Let $|E|>c+s$. As $|E|\le1+s+\rho$, we have $\rho\ge1$, $c=\rho$ and $|E|=c+s+1$, and there is equality in \eqref{endlabels}, so every end label that occurs in $J_t$ is the label of a point of $E$. As $\rho\ge1$ and $z$ is positive, $z\in S_1$. As $z>x$, it has not been paid, so $z\in S_0$. Put $S=(S_1\setminus\{x,z\})\cup E$. Then $|S|\le11-s+|Z_Q|-2+c+s+1=10+|Z_Q|+c$. We claim that $S$ is a transversal of $Q$. Let $K$ be a six-cup that avoids $S$. As before $K\in J_t$. So $K$ contains $x$ or $z$. All points before $z$ other than $x$ are in $S$: the positive ones are in $S_1$ because there is no direct omission, and the low ones are in $Z_Q$ by Lemma~\ref{xz}(ii). So $K$ starts at $x$ or at $z$. It does not contain both, because then $x,z$ would be its first two points, against nonextension and $I(x,z)\ge3$. If it starts at $x$, it meets $S_0$ only in $x$ and ends in $E$, a contradiction. So $K$ starts at $z$. Let $w$ be its last point. There is $e\in E$ with $R(e)=R(w)$, and $e\ne w$. If $w<e$, then $z<w$, and the chord from $x$ to $e$ and the mixed chord rule give $O(w,e)\le2$. If $e<w$, then $[x,z,e]=+$ and $[z,e,w]=+$ by the chord property, so $I(e,w)\ge5$ and $O(e,w)\le1$. Both contradict Lemma~\ref{equal}, which gives $O\ge3$ for equal labels.

In both cases $x$ is the first omitted point of $S$. If $c=1$, we clean up there. If $c=2$, two positive points come before $x$, and they have been paid. Let $d$ and $v$ be as in Lemma~\ref{xz}(iii). Both are in $S$, and by Lemma~\ref{cleanupmany} we can remove $R=\{d,v\}$. This proves the claim on $R$ in the first proposition. If the right side is also requested, it is settled at $J_t$. The points of $E$ and $S_0$ are live for $J_t$. So a right-positive point $\ge x'$ is not in $S$, and we can also clean up on the right. We get at most $10+|Z_Q|-1\le17$ points, a contradiction.

It remains to show $|Z_Q|=8$ in the first proposition. This follows from $18\le|S\setminus R|\le10+|Z_Q|$.
\end{proof}
\begin{remark}
In the last case, in which $x$ and $z$ are both released, $S$ meets all six-cups of $Q$ because it contains $Z_Q$. We do not claim that $S\setminus Z_Q$ meets all members of $\cJ_Q$. If a low point $l$ lies between $x$ and $z$, there may be a member of $\cJ_Q$ that contains $x$, $l$ and $z$ and that $S$ meets only in $l$. We never use $S\setminus Z_Q$ alone. Where we need a transversal of $\cJ_Q$ itself, we use Lemma~\ref{release}.
\end{remark}

\section{Around the triangle}\label{around}

\begin{lemma}\label{next}
Let $b$ be the second point of the piece at $B$. Suppose that $X$ is marked, or that $|Z_X|=7$ and there is a point $a\neq B,b$ in the piece at $B$ with $[B,b,a]_{\rV}=-$. Then the piece at $C$ contains a four-chain. By symmetry the same holds for the direction from any corner to any other one.
\end{lemma}
\begin{proof}
\emph{There is a point $a$ as in the second assumption also if $X$ is marked.} Then the piece at $B$ contains a four-cap of $\rV$. So all low points of $\rV$ with height at most $3$ are in this piece. By Lemma~\ref{sevenlow}(i) there is one with height $2$ or $3$. Call it $a$. Then $a\ne B,b$ and $[B,b,a]_{\rV}=-$. So in all cases $[B,b,a]_X=+$, that is, $a<_Tb$.

Suppose that the piece at $C$ contains no four-chain. By Lemma~\ref{hasmark}(ii) it is the whole opening $D_C$, and $\rev X$ is on the left at $C$. Let $W$ be the first point of $T$ outside $D_C$. So all six-cups of $X$ that avoid $D_C$ start at or after $W$. The point $a$ is not in $D_C$, and $a<_Tb$. So $W\ne b$, and $W\ne B$ since $W$ is interior. Hence $b<_XW$, and
\begin{equation}\label{meetsc}
\text{every six-cup of $X$ that starts at $B$ or at $b$ meets $D_C$.}
\end{equation}

Next we choose a transversal $S\supseteq Z_X$ of $X$ and a set $R\subseteq S$ such that $S\setminus R$ is a transversal of $X$. If $|Z_X|=7$, let $S$ consist of $Z_X$ and a transversal of $\cJ_X$ with at most $11$ points. We put $c=0$ and $R=\emptyset$. So $|S|\le18$. If $|Z_X|=8$, then $X$ is marked by assumption, and it is full. Let $S$, $c$ and $R$ be as in Proposition~\ref{onerequest}. So $|S|\le18+c$. In both cases $|R|=c$ and $|S\setminus R|\le18$.

\emph{$D_C\subseteq S$.} The opening $D_C$ has no four-chain. So right-low points of $D_C$ have $g\le2$ and are in $Z_X$. If a right-positive point of $D_C$ is not in $S$, the last omitted point of $S$ is right-positive, and the same holds for $S\setminus R$, since $R$ is contained in the piece at $B$. So we can remove another point from $S\setminus R$ and get at most $17$ points, a contradiction.

\emph{The end.} We have $B,b\in Z_X\subseteq S$. Let $S^*=S\setminus\{B,b\}$ if $c\le1$, and $S^*=S\setminus(\{B,b\}\cup R)$ if $c=2$. In the second case $B,b\notin R$. So $|S^*|\le18+c-2\le17$ or $|S^*|\le20-4=16$. We claim that $S^*$ is a transversal of $X$, which is a contradiction. We have $D_C\subseteq S^*$. Let $K$ be a six-cup that avoids $S^*$. If it contains $B$ or $b$, it starts there and meets $D_C$ by \eqref{meetsc}, a contradiction. So $K$ avoids $S$ or, if $c=2$, $S\setminus R$. But these are transversals.
\end{proof}

\begin{lemma}\label{notboth}
Let $Q$ be a view. Then $Q$ and $\rev Q$ are not both marked.
\end{lemma}
\begin{proof}
By rotation let $X$ and $\rev X$ be marked. One of them is full, and by Proposition~\ref{onerequest} $|Z_X|=8$. So both are full. We use Proposition~\ref{tworequests}. Let $x,z$ be the points of Lemma~\ref{xz} for $X$. Two positive points come before $x$, so $x$ is the sixth and $z$ the seventh point of $X$. Let $u$ be the first positive point. It has been paid in a protected run.

\emph{$\rV$ has no low point of height $3$.} Suppose that $r$ is one. The four-cup of $X$ that ends with $x,z$ is a four-cap of $\rV$, and all low points of $\rV$ after $z$ have height at least $4$. So $r\le z$, and $r\in D_B$. A four-cap of $\rV$ ends at $r$. It is a four-cup of $X$ in the piece at $B$. Its third point is not before $x$, by the choice of $x$, so $r=z$. As $z$ is low in $\rV$, all pairs before $z$ turn positively into $z$ in $X$. So $A_X(z)\le1$, and $I_X(u,z)\ge3$ since $u$ is positive. But $u$ has been a protected payment, against \eqref{protect}.

So $|Z_V|=7$ by Lemma~\ref{sevenlow}(i), and $V$ is full. By Proposition~\ref{onerequest} $V$ is not marked. The reflection that exchanges $B$ and $C$ takes $X$ to $\rev X$ and $V$ to $\rev T$. So $\rev T$ is not marked either. These are the two orders that begin at $A$, and by Lemma~\ref{hasmark}(i) the piece at $A$ contains no four-chain.

By Lemma~\ref{xz}(iii) $X$ has a low point $d$ of height $2$ in the piece at $B$. So $[B,b,d]_X=-$, where $b$ is the second point of the piece. We apply Lemma~\ref{next} to the direction from $B$ to $A$, that is, to $\rV$ in the place of $X$. The other order that begins at $B$ is $X$. As $|Z_V|=7$ and $[B,b,d]_X=-$, the second assumption holds. So the piece at $A$ contains a four-chain, a contradiction.
\end{proof}

\begin{theorem}\label{cycle}
Up to reflection, in a normal system the three orders $\rV$, $\rev X$, $\rev T$, which begin at $B$, $C$, $A$, are marked, and $X$, $T$, $V$, which begin at $B$, $C$, $A$, are not. Moreover $|Z_X|=|Z_V|=|Z_T|=8$.
\end{theorem}
\begin{proof}
\emph{Some order is marked.} By Theorem~\ref{fourchain} some opening contains a four-chain. If it has more than seven points, then its first seven points contain one too, by the bound for $(4,4)$. So some piece contains a four-chain, and we use Lemma~\ref{hasmark}(i).

By symmetry let $X$ be marked. By Lemma~\ref{next} the piece at $C$ contains a four-chain, so $T$ or $\rev X$ is marked. By Lemma~\ref{notboth} it is $T$. The rotation $A\to C\to B\to A$ takes the statement ``if $X$ is marked, so is $T$'' to ``if $V$ is marked, so is $X$'' and to ``if $T$ is marked, so is $V$''. So $X$, $T$ and $V$ are marked, and their reversals are not.

\emph{All eight low points exist.} By rotation suppose that $|Z_X|=7$. By Proposition~\ref{onerequest} $X$ is not full. The order $\rV$ is full: this is clear if $|Z_V|=8$, and if $|Z_V|=7$, then $V$ is not full by Proposition~\ref{onerequest}, so $\rV$ is. Let $y$ be the low point of $\rV$ of height $3$. As $X$ is marked, the piece at $B$ contains a four-cap of $\rV$, and so it contains $y$. All pairs before $y$ turn negatively into $y$ in $\rV$, so they turn positively in $X$. By Lemma~\ref{release} there is a transversal $S'$ of $\cJ_X$ with at most $11$ points and no point before $y$. A four-cap of $\rV$ ends at $y$. It is a four-cup of $X$, so its third point is positive in $X$ and comes before $y$. Let $u$ be the first positive point of $X$. Then $u<y$, and so $u\notin S'$. By Lemma~\ref{sevenlow}(ii) $u\notin Z_X$. All low points of $X$ before $u$ have height at most $3$, since all points before $u$ are low and so form a cap, and otherwise the first five points of $X$ would be a five-cap in the piece. So the first omitted point of the transversal $S'\cup Z_X$ is $u$, which is positive. We clean up and get at most $11+7-1=17$ points, a contradiction.

So $|Z_Q|=8$ in all views. The reflection that exchanges $B$ and $C$ puts $\rev X,\rev T,\rV$ in the places of $X,V,T$. After it $\rev X$, $\rV$ and $\rev T$ are marked and the other three orders are not.
\end{proof}

\emph{From now on we assume that $\rV,\rev X,\rev T$ are marked.} This is preserved by rotation. We write $Y=\rV$. We shall use the following consequences for $X$ at the corner $B$, and by rotation for $T$ at $C$ and for $V$ at $A$.
\begin{enumerate}
\item[(C1)] The piece at $B$ contains a four-cap of $X$, and $X$ has low points of heights $0,1,2,3$, all of them in this piece. Indeed a four-cup of $Y$ in the piece is a four-cap of $X$, and all low points after it have height at least $4$.
\item[(C2)] If the piece at $B$ contains a four-cup of $X$, the first five points of $X$ are a five-cap in this piece, since $X$ is not marked.
\end{enumerate}

\section{The fifth low point}\label{pivot}

Let $B,b,p,q$ be the low points of $X$ of heights $0,1,2,3$. By (C1) they are in the piece at $B$. Let $W$ be the set of points of $X$ before $q$. So $X$ and $Y$ both begin with $W$ and $q$, in the same order and with opposite signs.

\begin{lemma}\label{wfacts}
\begin{enumerate}
\item[(i)] $W$ contains no four-chain, and $|W|\le6$.
\item[(ii)] $p$ is the third or the fourth point of $X$. If it is the fourth, let $w$ be the third one. Then $[B,b,w]_X=+$, and $[B,b,p]_X=[B,w,p]_X=[b,w,p]_X=-$.
\item[(iii)] In $Y$ the points before $p$ are low, with heights $0,1$ and, if $w$ exists, $2$. The points $p$ and $q$ are positive in $Y$ with start label $11$, and $I_Y(p,q)\ge3$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) If $W$ contains a four-cap of $X$, then $q$ extends it and $h(q)\ge4$. If $W$ contains a four-cup of $X$, then by (C2) the first five points of $X$ are low, $q$ is the fourth, and $|W|=3$, a contradiction. The piece has at most seven points.

(ii) As $h_X(p)=2$, there is no three-cap before $p$. So the points before $p$ are a cup of $X$, and by (i) there are at most three. The last signs hold because $p$ is low.

(iii) The points before $p$ are a cap in $Y$. As $p$ and $q$ are low in $X$, all pairs before them turn positively into them in $Y$. From $[B,b,p]_Y=+$ and $[b,p,q]_Y=+$ we get $I_Y(p,q)\ge3$.
\end{proof}

\begin{proposition}\label{omitp}
There is a transversal $S'$ of $\cJ_Y$ with $11$ points that contains no point of $Y$ before $q$, such that $S'\cap Z_Y=\emptyset$ and $S^+=S'\cup Z_Y$ is a transversal of $Y$ with exactly $19$ points. The point $p$ is the first point of $Y$ that is not in $S^+$. Moreover:
\begin{enumerate}
\item[(i)] The set $S^+\setminus\{b\}$ and, if $w$ exists, the set $S^+\setminus\{w\}$ are transversals of $Y$ with $18$ points.
\item[(ii)] If $z\in S^+$ comes after $p$ in $Y$, there is a six-cup of $Y$ that meets $S^+$ only in $z$. If moreover $z$ is low in $Y$ with height at most $3$, it starts at $z$.
\item[(iii)] $V$ has a low point $K$ of height $4$. All points before $K$ in $V$ are in $S^+$, $K\notin S^+$, and $K$ is one of the first nineteen points of $V$.
\end{enumerate}
\end{proposition}
\begin{proof}
As $q$ is low in $X$, all pairs before $q$ turn positively into $q$ in $Y$. So Lemma~\ref{release} for $Y$ and $q$ gives a transversal $S'$ of $\cJ_Y$ with at most $11$ points and no point before $q$. In particular $p\notin S'$. By Lemma~\ref{sevenlow}(ii) and since $p$ is positive in $Y$, $p\notin Z_Y$, and the points before $p$ are in $Z_Y$ by Lemma~\ref{wfacts}(iii). So $p$ is the first omitted point of $S^+$. As $[B,b,p]_Y=+$, and $[B,w,p]_Y=+$ if $w$ exists, Lemma~\ref{cleanup} shows that $S^+\setminus\{b\}$ and $S^+\setminus\{w\}$ are transversals. They have at least $18$ points. So $|S^+|\ge19$. This gives (i) and $|S'|=11$, $|Z_Y|=8$, $S'\cap Z_Y=\emptyset$.

(ii) If $S^+\setminus\{z\}$ is a transversal, its first omitted point is still $p$, and we clean up and get a transversal with $17$ points, a contradiction. Let $z$ be low in $Y$ with height at most $3$. Then $z\in Z_Y$ and so $z\notin S'$. Let $K'$ be a six-cup that meets $S^+$ only in $z$. If its start label and its end label are positive, it meets $S'$, because $S'$ is a transversal of $\cJ_Y$, a contradiction. So its start or its end is in $Z_Y$, and this point is $z$. As $z$ is low, it is not an end.

(iii) The set $S^+\setminus\{b\}$ is a transversal with $\tau(Y)=18$ points. So its last omitted point $K$ is low in $V$. All low points of $V$ with height at most $3$ are in $Z_Y$, and $b$ is not one of them by Lemma~\ref{sevenlow}(ii). Also $K\ne b$, since $p$ is omitted too and comes before $b$ in $V$. So $K$ has height $4$. The points before $K$ in $V$ are among the $18$ hits.
\end{proof}

By rotation $X$ and $T$ have low points of height $4$ too. We write $H$ or $H_B$ for the one of $X$, $H_A=K$ for the one of $V$ and $H_C$ for the one of $T$. So the first five low points of $X$ are $B,b,p,q,H$, and
\begin{equation}\label{hopt}
\begin{gathered}
\text{$X$ has a transversal with $18$ points that contains $C$ and whose first omitted}\\
\text{point is $H$, and $H$ is one of the first nineteen points of $X$.}
\end{gathered}
\end{equation}
It contains $C$ because $C\in Z_X$ and the point that we removed is the point next to $C$ in $\rev X$. The points $H$ and $C$ are different. As $H\ne B$, $H$ is interior.

\begin{lemma}\label{upper}
\begin{enumerate}
\item[(i)] $[i,H,z]_X=+$ for all $q\le_Xi<_XH<_Xz$. All points before $H$ in $X$ come before $H$ in $Y$.
\item[(ii)] $[i,H,j]_Y=-$ for all $i<_YH<_Yj$ with $i\notin W$ and $j\neq A$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) As $q$ is low with height $3$ and $H$ is low, $q,H$ are the last two points of a five-cap. So $[q,H,z]_X=+$ for $z>H$. For $q<i<H$ we have $[q,i,H]_X=-$, and the four signs of $q<i<H<z$ give $[i,H,z]_X=+$. With $z=C$ we get $i<_YH$. The points of $W$ come first in both orders, and $H\notin W$.

(ii) The names $i,j$ are not $C$, because $C$ is not in $Y$, and $j\notin W\cup\{q\}$. By (i) $H<_Xj$. If $i<_XH$, then $q\le_Xi$ and $[i,H,j]_X=+$, and the three names have the same order in $Y$. So $[i,H,j]_Y=-$. Let $H<_Xi$. From $i<_YH<_Yj$ we get $[H,i,C]_X=-$ and $[H,j,C]_X=+$. If $H<_Xi<_Xj$, the four signs of $H<i<j<C$ give $[H,i,j]_X=-$. If $H<_Xj<_Xi$, they give $[H,j,i]_X=+$. In both cases $\chi(H,j,i)=+$. So $\chi(i,H,j)=+$ and $[i,H,j]_Y=-$.
\end{proof}

\subsection*{Two types}
Consider the six-cups of $Y$ that avoid $W\cup\{A,H\}$. Their cost is at least $18-6-2=10$. By Proposition~\ref{chordseven} they lie below their chord, so by Lemma~\ref{upper}(ii) they are all on one side of $H$ in $Y$.
\begin{itemize}
\item \emph{Type L}: they are all strictly before $H$ in $Y$.
\item \emph{Type R}: they are all strictly after $H$ in $Y$.
\end{itemize}

\begin{lemma}\label{typesigns}
In type \textup{L} we have $[H,u,v]_Y=+$ for all $H<_Yu<_Yv$. So $h_V(H)=1$. In type \textup{R} we have $[i,j,H]_Y=+$ for all $i<_Yj<_YH$. So $h_Y(H)=1$.
\end{lemma}
\begin{proof}
We first show: \emph{there is no transversal $S_{10}$, with at most $10$ points, of the family of six-cups of $Y$ that avoid $W\cup\{A,H\}$ such that $q\notin S_{10}$.} Otherwise $S=S_{10}\cup W\cup\{A,H\}$ is a transversal of $Y$ with at most $10+6+2=18$ points, and $q\notin S$. Let $i$ be a point of $W$ other than $B$. We claim that $S\setminus\{i\}$ is a transversal of $Y$. This is a contradiction, because it has at most $17$ points. Let $K$ be a six-cup that avoids $S\setminus\{i\}$. Then $K$ contains $i$. The points before $i$ in $Y$ are in $W$, so $K$ starts at $i$. Its second point $f$ is not in $W$, so $q\le_Yf$. As $q$ is low in $X$, $[B,i,q]_Y=+$, and by nonextension $[B,i,f]_Y=-$. So $q<_Yf$, and the four signs of $B<i<q<f$ give $[i,q,f]_Y=-$. So $q$ can replace $i$, and we get a six-cup that avoids $S$, a contradiction.

Let the type be L and $[H,u,v]_Y=-$. Then $u\neq A$. Let $M$ be the set of points before $H$ in $Y$ that are not in $W$. By Lemma~\ref{upper}(ii) $[i,H,u]_Y=-$ for all $i\in M$. By Proposition~\ref{oneside} there is a transversal $S_{10}$ of the six-cups inside $M$ with at most $10$ points, each of which is the fifth or the sixth point of a six-cup inside $M$. The point $q$ is the first point of $Y$ that is not in $W$, so it is not one of them, a contradiction.

Let the type be R and $[i,j,H]_Y=-$. If $j\in W$, the three names have the same order in $X$, and $[i,j,H]_X=+$, but $H$ is low in $X$. So $j\notin W$. Let $M$ be the set of points after $H$ in $Y$ other than $A$. By Lemma~\ref{upper}(ii) $[j,H,l]_Y=-$ for all $l\in M$. By the mirror statement in Proposition~\ref{oneside} the six-cups inside $M$ have a transversal $S_{10}\subseteq M$ with at most $10$ points. By Lemma~\ref{upper}(i) $q$ comes before $H$ in $Y$, so $q\notin S_{10}$, a contradiction.
\end{proof}

\begin{lemma}\label{across}
Let a six-cup of $Y$ begin with $s,t$ and end with $e$, where $s<_YH<_Ye<_YA$ and $s\ne B$. Then $s,t\in W$ and $s\in\{b,p\}$.
\end{lemma}
\begin{proof}
The chord property gives $[s,H,e]_Y=+$, so $s\in W$ by Lemma~\ref{upper}(ii). By nonextension $[B,s,t]_Y=-$, and $[B,s,q]_Y=+$ since $q$ is low in $X$. So $t\neq q$. If $q<_Yt$, the four signs of $B<s<q<t$ give $[s,q,t]_Y=-$. So $q$ can replace $s$, and there is a six-cup from $q$ to $e$. By Lemma~\ref{upper}(i) $q<_YH$, so $[q,H,e]_Y=+$, against Lemma~\ref{upper}(ii). So $t\in W$. By nonextension $[i,s,t]_X=+$ for all $i<s$. If $[i,j,s]_X=+$ for some $i<j<s$, then $i,j,s,t$ is a four-cup of $X$ in $W$, a contradiction. So $s$ is low in $X$.
\end{proof}

\begin{proposition}\label{rcommon}
In type \textup{R} the following holds.
\begin{enumerate}
\item[(i)] $X$ and $Y$ agree up to $H$. That is, $H\in D_B$.
\item[(ii)] No low point of $Y$ with height at most $3$ lies between $p$ and $H$ in $Y$.
\item[(iii)] If $p$ is the third point of $X$, then $X$ begins with $B,b,p,q,H$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) Let $N$ be the set of points before $H$ in $X$. By Lemma~\ref{upper}(i) they come before $H$ in $Y$. Let $i<_Xj$ be in $N$. Then $[i,j,H]_X=-$, since $H$ is low. If $j<_Yi$, then $[j,i,H]_Y=+$ gives $\chi(j,i,H)=-$ and $[i,j,H]_X=+$, a contradiction. So $N$ has the same order in $X$ and $Y$. Let $i\in N$, $j\notin N$ and $j<_Yi$. Then $i\notin W$ and $H<_Xj$, so $[i,H,j]_X=+$ by Lemma~\ref{upper}(i). But $[j,i,H]_Y=+$ gives $\chi(j,i,H)=-$, and $\chi(j,i,H)=\chi(i,H,j)$, a contradiction. So $N$ consists of the first $|N|$ points of both orders.

Suppose that $H$ is not the next point of $Y$ after $N$. Then $D_B=N$. We move $H$ to the left in $Y$, past the points $j\notin N$ that come before it, one at a time. Consider the step from $j,H$ to $H,j$. We have $[i,j,H]_Y=+$ for all earlier $i$. For a later point $z\ne A$ that came after $H$ from the beginning, $[j,H,z]_Y=-$ by Lemma~\ref{upper}(ii). For $z=A$ it holds because $H<_Xj$, by \eqref{readrv}. If $H$ has already passed $z$, it is the reversal of $[j,z,H]=+$. No five-cap ends at $H$. By the mirror statement in Lemma~\ref{mutation} each step is a mutation in $V$. In the end $D_B$ contains $N\cup\{H\}$ and has become larger. The opening $D_C$ has not changed. The opening $D_A$ consists of the last points of $Y$ and contains no six-cup of $Y$. As there are six-cups strictly after $H$ that avoid $A$, $D_A$ lies strictly after $H$ and has not changed. This contradicts the choice of a best system.

(ii) By (i) all ends of $Y$ come after $H$. Suppose that there is such a point $z$. It is in $Z_Y$, so by Proposition~\ref{omitp}(ii) there is a six-cup that starts at $z$ and meets $S^+$ only in $z$. It does not contain $A\in Z_Y$. So it ends between $H$ and $A$, and by Lemma~\ref{across} $z\in\{b,p\}$, a contradiction.

(iii) Let $p$ be the third point. In $Y$ the low point of height $2$ comes after $p$, and by (ii) it does not come before $H$. If there were a three-cap of $Y$ in $N$, all later low points of $Y$ would have height at least $3$, a contradiction. So $N$ is a cup of $Y$ and a cap of $X$, and all points of $N$ are low in $X$. As $H$ is the fifth low point, $N=\{B,b,p,q\}$.
\end{proof}

\begin{proposition}\label{lsecond}
In type \textup{L} the point $H$ is the second or the third point of $V$. So $H\in D_A$.
\end{proposition}
\begin{proof}
Suppose that $H$ comes later in $V$. Let $v_2,v_3,v_4$ be the second, third and fourth point of $V$. Let $S=S^+\setminus\{w\}$ if $w$ exists and $S=S^+\setminus\{b\}$ otherwise. By Proposition~\ref{omitp} $S$ is a transversal with $18$ points. It contains all points before $K$ in $V$, since $b$ and $w$ are among the last three points of $V$. As $h_V(H)=1$, $H\neq K$. If $H$ comes before $K$ in $V$, then $H\in S$, and we put $S_1=S\setminus\{v_2,v_3\}$. If $K$ comes before $H$, then $K$ is at least the fifth point of $V$, and we put $S_1=(S\setminus\{v_2,v_3,v_4\})\cup\{H\}$. In both cases $|S_1|\le16$, and $H,A,B\in S_1$.

Let $\Omega$ be a six-cup of $Y$ that does not meet $S_1$, with first points $s,t$ and last point $e$. It contains one of the points $v_2,v_3,v_4$ that we removed, and these come after $H$ in $Y$. So $H<_Ye<_YA$. If $\Omega$ avoids $W$, it lies strictly before $H$ in type L, a contradiction. So $\Omega$ meets $W$ and $s<_YH$. As $s\ne B$, Lemma~\ref{across} gives $s\in\{b,p\}$ and $t\in W$.

If $w$ exists, then $b\in S_1$, so $s=p$ for all these cups. Then $S_1\cup\{p\}$ is a transversal with at most $17$ points, a contradiction. Suppose that $w$ does not exist. As $\tau(Y)\ge18$, there is such a cup $\Omega$. We have $[B,b,p]_Y=+$, and by nonextension $[B,s,t]_Y=-$. So $t\neq p$ if $s=b$, and in both cases $t$ comes after $p$. The set $S_2=S_1\cup\{b,p\}$ is a transversal with at most $18$ points that does not contain $t$. Every point $\le_Yt$ that is low in $Y$ has height at most $2$, since $W$ contains no four-chain. So it is in $Z_Y\subseteq S^+$. It is in $S_2$ too, because every point of $S^+$ that is not in $S_2$ is one of the $v_i$ that we removed. These come after $H$ in $Y$, and $t<_YH$. So the first omitted point of $S_2$ is positive in $Y$. We clean up and get $17$ points, a contradiction.

The piece at $A$ has at least four points, so $H\in D_A$.
\end{proof}

\section{Type R is impossible}\label{right}

\begin{theorem}\label{noright}
In a normal system in which $\rV,\rev X,\rev T$ are marked, no corner has type \textup{R}.
\end{theorem}
This section contains the proof. By rotation we suppose that $B$ has type R. We use the notation of Section~\ref{pivot}. By rotation the results of that section up to Lemma~\ref{wfacts} and Proposition~\ref{omitp} also hold for $V$ at the corner $A$. The first five low points of $V$ are $A,a,P,Q,K$. Here $P$ is the third or the fourth point of $V$, and if it is the fourth, $u$ is the third. No four-chain of $V$ lies before $Q$.

Since $n\ge45$, no point is among the first nineteen points of $V$ and also among the first nineteen points of $Y$. By \eqref{hopt} and Proposition~\ref{rcommon}(i) $H$ is one of the first nineteen points of $X$ and of $Y$, and by Proposition~\ref{omitp}(iii) $K$ is one of the first nineteen points of $V$. So $K$ comes before $H$ in $V$.

\subsection*{One low point is free}
Let $F_0$ be the family of all six-cups of $Y$ that avoid $A$. Its cost is at least $17$. By Proposition~\ref{rcommon}(i) all points of $Y$ up to $H$ are in $D_B$, so all ends of $Y$ come after $H$.

\begin{lemma}\label{fstarts}
A member of $F_0$ starts at $B$, or at $H$, or after $H$ in $Y$, or, if $p$ is the fourth point of $X$, at $b$ or $p$.
\end{lemma}
\begin{proof}
Let a member begin with $s,t$, where $s\neq B$ and $s<_YH$. By Lemma~\ref{across} $s\in\{b,p\}$ and $t\in W$. If $p$ is the third point, $W=\{B,b,p\}$ by Proposition~\ref{rcommon}(iii). Then $s=b$ and $t=p$. But $[B,b,t]_Y=-$ by nonextension and $[B,b,p]_Y=+$, a contradiction.
\end{proof}
Let $\ell=b$ if $p$ is the third point and $\ell=w$ if it is the fourth. In both cases $\ell\in Z_Y$ is low in $Y$ and no member of $F_0$ starts at $\ell$. So a six-cup of $Y$ that starts at $\ell$ contains $A\in Z_Y$. Hence for every transversal $S'$ of $\cJ_Y$ the set $S'\cup(Z_Y\setminus\{\ell\})$ is a transversal of $Y$. As $|Z_Y|=8$, we get
\begin{equation}\label{freelow}
\tau(\cJ_Y)=11 ,\qquad\text{and $S'\cup(Z_Y\setminus\{\ell\})$ has exactly $18$ points if $|S'|=11$.}
\end{equation}

\begin{lemma}\label{nolateu}
If $P$ is the fourth point of $V$, no point $S$ after $u$ in $V$ has $h_V(S)=1$.
\end{lemma}
\begin{proof}
Suppose that there is one. All pairs before $S$ turn positively into it. By Lemma~\ref{release} for $V$ and $S$ there is a transversal $S'$ of $\cJ_V=\cJ_Y$ with at most $11$ points and no point before $S$ in $V$. In particular $u\notin S'$. By \eqref{freelow} $S'\cup(Z_Y\setminus\{\ell\})$ is a transversal with $18$ points. It contains $A$ and $a$, because $\ell$ is one of the last three points of $V$. It does not contain $u$, by Lemma~\ref{sevenlow}(ii) for $V$ and since $u$ is positive in $V$: we have $[A,a,u]_V=+$ by Lemma~\ref{wfacts}(ii), rotated. So its first omitted point in $V$ is $u$, which is positive. We clean up and get $17$ points, a contradiction.
\end{proof}

\subsection*{The moved order}
\begin{lemma}\label{moved}
Delete $A$ from $Y$ and move $H$ to the place immediately before $q$, such that all triples keep their orientations. The result is a signed order $M$. Every member of $F_0$ is also a six-cup of $M$, with the same order of its points.
\end{lemma}
\begin{proof}
We move $H$ past the points $i$ with $q\le_Yi<_YH$, one at a time. Consider the step from $i,H$ to $H,i$. For every earlier $j$ we have $[j,i,H]=+$ by Lemma~\ref{typesigns}. For a later point $z$ that comes after $H$ in $Y$ we have $[i,H,z]=-$ by Lemma~\ref{upper}(ii), since $z\ne A$. If $H$ has passed $z$, it is the reversal of $[i,z,H]=+$. By Lemma~\ref{swap} with $c=+$ the four-sign rule holds after each step. Suppose that a new six-cap appears. It contains $H$ and $i$. After the step $[H,i,z]=+$ for all later $z$, so $H$ and $i$ are its last two points, and a five-cap ends at $H$. But all pairs before $H$ turn positively into $H$. So there is no six-cap, and by Lemma~\ref{heptagon} for $-\chi$ we have a signed order.

The order and the signs change only for triples that contain $H$ and a point $i$ that $H$ has passed. Suppose that a member of $F_0$ contains both, and let $e$ be its last point. All ends come after $H$, so $[i,H,e]_Y=+$, against Lemma~\ref{upper}(ii).
\end{proof}
We call the points $i$ with $q\le_Yi<_YH$ \emph{crossed}. The signed order that we get from $Y$ by leaving out $A$ and the crossed points is the same as the one we get from $M$ by leaving out the crossed points. The family $F_0$ is a family of six-cups in $M$, its cost is at least $17$, and Theorem~\ref{family} and Propositions~\ref{removable}, \ref{protected} and~\ref{sixpayments} may be applied in $M$, because they hold in all signed orders. \emph{In the rest of this section labels and ranks are taken in $M$}, unless the order is indicated.

\begin{lemma}\label{movedchord}
Let $G\subseteq F_0$ be a family with $\tau(G)\ge7$ whose members start at positive points of $M$. Then $G$ has the same first and the same last live point in $Y$ and in $M$, and in $M$ it lies below its chord. If the start and end labels in $M$ of all members of $G$ are positive, one of these two points is protected in $G$, with respect to $M$.
\end{lemma}
\begin{proof}
By Lemma~\ref{fstarts} and since $B$ and $b$ are low in $M$, all members of $G$ start at $p$, at $H$ or after $H$ in $Y$. Their last points come after $H$ in $Y$. The orders $Y$ and $M$ agree on $p$, $H$ and the points other than $A$ that come after $H$ in $Y$. This gives the first claim. Let $x$ and $y$ be these points. By Proposition~\ref{chordseven} $[x,j,y]_Y=+$ for all $j$ between them in $Y$. Let $j$ be between $x$ and $y$ in $M$. If $j$ is also between them in $Y$, the triple does not contain both $H$ and a crossed point, and the sign is the same. Otherwise $x=H$ and $j$ is crossed. Then $[j,H,y]_Y=-$ by Lemma~\ref{upper}(ii), and so $[H,j,y]_M=+$. The last claim is Proposition~\ref{protected} for $M$.
\end{proof}
Here $G$ need not contain all six-cups of $M$ between $x$ and $y$, and $M$ need not have the properties of a normal system. Neither is used in Proposition~\ref{protected}.

\begin{lemma}\label{pointq}
In $M$ we have $A(q)\le1$ and $I(p,q)\ge3$. So $p$ is never a protected payment on the left. Let $J_0,\dots,J_t$ be a protected run in $M$, where $J_0\subseteq F_0$ and only positive labels of $M$ occur in $J_0$, and let $s$ be its first payment on the left. Then $s=H$, or $s$ comes after $H$ in $Y$. All later payments, those on the right, and all live points of the families after the payment of $s$ come after $H$ in $Y$. In particular they are not crossed.
\end{lemma}
\begin{proof}
The points before $q$ in $M$ are those of $W$ and $H$. All pairs in $W$ turn positively into $q$, because $q$ is low in $X$, and these triples are the same in $Y$ and in $M$. So $D(i,q)=1$ for $i\in W$. For $i\in W$ we have $[i,q,H]_Y=+$ by Lemma~\ref{typesigns}, so $[i,H,q]_M=-$ and $I(H,q)=1$. Hence $A(q)\le1$. The points $B,b,p,q$ form a cup in $M$ by Lemma~\ref{wfacts}(iii), and $I(p,q)\ge3$. So $p$ is obstructed.

All starts of members of $J_0$ are positive in $M$, so they are $p$, $H$ or points after $H$ in $Y$. As $p\neq s$ and $s$ is the first live point of its family, $s=H$ or $s$ comes after $H$ in $Y$. After the payment of $s$ all members start after $s$ in $M$. These starts are not $p$ or $H$, so they come after $H$ in $Y$, and so do all other points of these members. The payments on the right are last points of members of $F_0$, and these come after $H$ in $Y$.
\end{proof}

\begin{lemma}\label{movedlabels}
\begin{enumerate}
\item[(i)] $H$ and $p$ have start label $11$ in $M$. If a member of $F_0$ starts after $H$ in $Y$, its start is positive in $M$. At the starts of members of $F_0$ occur at most the six positive labels, $00$ at $B$ and, if $p$ is the fourth point of $X$, $10$ at $b$.
\item[(ii)] No member of $F_0$ ends at $K$. The last points of members of $F_0$ that are right-low in $M$ are among $a,P,Q$, and $u$ if $P$ is the fourth point of $V$.
\item[(iii)] If $P$ is the fourth point of $V$, the end label $11$ does not occur in $F_0$. More generally, no point $S\neq a,u,A$ that comes after $H$ in $Y$ has $g_M(S)=1$.
\item[(iv)] Let $i\ne A$ come after $H$ in $Y$, and let $A_M(i)\le1$. Then $B,b,p,q,i$ is a cup of $M$. In particular $I_M(p,i)\ge3$ and $I_M(q,i)\ge4$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) The points before $H$ in $M$ are those of $W$. All pairs in $W$ turn positively into $H$, and all pairs before $p$ turn positively into $p$. If $s$ comes after $H$ in $Y$ and $s\neq A$, then $[q,H,s]_Y=-$ and $[H,q,s]_M=+$. So $s$ is positive. With Lemma~\ref{fstarts} this gives the claim. If $p$ is the fourth point, the beginning $B,b,w,p$ of $Y$ has not changed, and by Lemma~\ref{fstarts} no member of $F_0$ starts at $w$.

(ii) The point $H$ and all crossed points come after $K$ in $V$. So $\rev M$ begins with the points of $V$ after $A$ up to $K$, in the same order and with the same signs. A five-cap of $V$ ends at $K$. So $K$ is not the start of a six-cup of $V$. In $\rev M$ a four-cap still ends at $K$, so the low points of $\rev M$ after $K$ have height at least $4$, and they are not starts of six-cups in $\rev M$. Let $z$ be a point with $Q<_Vz<_VK$. As $A,a,P,Q$ is a cap, $[P,Q,z]_V=-$ would give a five-cap $A,a,P,Q,z$, and $K$ would extend it to a six-cap. So $[P,Q,z]_V=+$, and $z$ is not low in $\rev M$. Let $P<_Vz<_VQ$. If $[a,P,z]_V=-$, then $A,a,P,z$ is a four-cap of $V$ before $Q$, a contradiction. So $[a,P,z]_V=+$, and $z$ is not low in $\rev M$. In particular, if $P$ is the fourth point of $V$, no right-low point of $M$ lies between $P$ and $Q$, or between $Q$ and $K$, and the points $a,u,P,Q$ remain.

(iii) In $\rev M$ the points other than $A$ that come after $H$ in $Y$ are first, then come the crossed points, $H$ and the points of $W$. Let $S$ be a point as in the claim with $g_M(S)=1$. The points before $S$ in $\rev M$ are those before $S$ in $V$ other than $A$, and all pairs of them turn positively into $S$ in $V$. As $A,a,u$ are the first three points of $V$, $S$ comes after $u$ in $V$. From $[A,a,u]_V=[a,u,S]_V=+$ we get $[A,a,S]_V=+$. For $a<_Vi<_VS$ we have $[A,a,S]_V=[a,i,S]_V=+$, and the four signs of $A<a<i<S$ give $[A,i,S]_V=+$. So $h_V(S)=1$, against Lemma~\ref{nolateu}. An end of a member of $F_0$ comes after $H$ in $Y$. If its end label is $11$, it is right-positive in $M$, so it is not $a$ or $u$.

(iv) As in (i) $[H,q,i]_M=+$, so $I_M(q,i)\ge2$. As $A_M(i)\le1$, $D_M(q,i)=1$, and all pairs $j,q$ turn positively into $i$, in particular $p,q$. As $B,b,p,q$ is a cup of $M$, so is $B,b,p,q,i$.
\end{proof}

\subsection*{Eleven points in the moved order}
Let $J_0$ be the family of those members of $F_0$ whose start label and end label in $M$ are positive. It need not contain all six-cups of $M$ with positive labels.

\begin{lemma}\label{elevenmoved}
$\tau(J_0)\le11$.
\end{lemma}
\begin{proof}
Suppose $\tau(J_0)\ge12$. By Lemma~\ref{movedchord} we can make six protected payments in $M$, at costs of at least $12,11,\dots,7$, and get a protected run $J_0,\dots,J_6$ with $\tau(J_6)\ge6$. We want to apply Proposition~\ref{sixpayments} to the order $M$, the family $J_0$ and the set $P_0$ of all points of $M$ that are not crossed.

A six-cup of $M$ with all points in $P_0$ is a six-cup of $Y$ that avoids $A$, with the same order and signs. If its labels in $M$ are positive, it is in $J_0$. So $P_0$ has the property that is required in the proposition. If all six payments were on the right, six different positive end labels would have been removed, and no label would be left for the last points of the members of $J_6$. So there is a payment on the left. Let $s$ be the first one. By Lemma~\ref{pointq} all payments and all live points of $J_6$ are in $P_0$. The first two points of $M$ are $B,b\in P_0$. If $s=H$, then $[B,b,s]_M=+$ because $L(H)=11$. If $s$ comes after $H$ in $Y$ and $A(s)=1$, then $[B,b,s]_M=+$ by Lemma~\ref{movedlabels}(iv). Let $e$ be the first payment on the right, if there is one. It is right-positive in $M$, so there are $e<w_1'<w_2'$ in $M$ with $[e,w_1',w_2']_M=+$. They come after $e$ and so after $H$ in $Y$, and they are in $P_0$. If $R(e)=11$, two points come after $e$, and the last two points of $M$ are in $P_0$ for the same reason. So all assumptions of Proposition~\ref{sixpayments} hold, a contradiction.
\end{proof}

\begin{corollary}\label{bothfourth}
$p$ is the fourth point of $X$, and $P$ is the fourth point of $V$. Moreover $\tau(F_0)=17$ and $\tau(J_0)=11$, each of $B,b$ is the start of a member of $F_0$, and each of $a,u,P,Q$ is the last point of a member of $F_0$.
\end{corollary}
\begin{proof}
By Lemma~\ref{movedlabels}(i) and (ii) the members of $F_0$ that are not in $J_0$ start at $B$, or at $b$ if $p$ is fourth, or they end at $a$, $P$, $Q$, or at $u$ if $P$ is fourth. As $\tau(F_0)\ge17$ and $\tau(J_0)\le11$, at least six of these points are needed. So $p$ and $P$ are fourth, and none of the six points can be left out.
\end{proof}

\subsection*{The last count for type R}
Now $X$ begins with $B,b,w,p$ and $V$ with $A,a,u,P$. By Lemma~\ref{movedlabels}(iii) the end label $11$ does not occur in $J_0$. So at most $11$ labels occur there. As $\tau(J_0)=11$, by Lemma~\ref{movedchord} we can make five protected payments, at costs of at least $11,10,9,8,7$, and we get a protected run $J_0,\dots,J_5$ in $M$ with $\tau(J_5)\ge6$. As $J_5$ still has an end label, at most four payments are on the right, and at least one is on the left. We collect the properties that we use for the formulas.

\begin{lemma}\label{movedfacts}
\begin{enumerate}
\item[(i)] $B,b,w$ are the first three points of $M$, and $a,u,P$ are the first three points of $\rev M$. Both triples are caps, and their points are low in $M$ and in $\rev M$, respectively, with heights $0,1,2$. $B$ and $b$ are starts and $a,u,P$ are ends of six-cups of $M$.
\item[(ii)] $p$ and $H$ have the start label $11$ in $M$, and all pairs before them turn positively into them. We have $w<p<H$ in $M$.
\item[(iii)] Let $s_1$ be the first payment on the left. Then $s_1=H$ or $s_1$ comes after $H$ in $Y$, and $s_1$ comes before $P$ in $M$. All other payments and all live points of $J_5$ come after $H$ in $Y$ and before $P$ in $M$. They are not crossed.
\item[(iv)] Let $i$ be a point that comes after $H$ in $Y$ and before $P$ in $M$. Then $g_M(i)\ge2$. If $R_M(i)=21$, then in $\rev M$ every pair before $i$ turns positively into $i$ except for the pair $a,u$, which turns negatively.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) The beginning of $M$ is that of $Y$, and the beginning of $\rev M$ is that of $V$ without $A$. The points $B,b,w$ are a cup of $X$ by Lemma~\ref{wfacts}(ii), so a cap of $Y$, and $a,u,P$ is a cap of $V$ because $P$ is low in $V$. The last claim is contained in Corollary~\ref{bothfourth}.

(ii) is Lemma~\ref{movedlabels}(i) with the construction of $M$.

(iii) This is Lemma~\ref{pointq}, and all of these points are in $M$ before the first three points $a,u,P$ of $\rev M$, for the following reason. All last points of members of $J_0$ are right-positive in $M$, so they are not $a$, $u$ or $P$. The payments and the live points lie on members of $J_0$, so none of them comes after all these last points.

(iv) As $i$ comes before $P$ in $M$, it is not $A$, $a$ or $u$, and it is not the last point of $M$. So Lemma~\ref{movedlabels}(iii) gives $g_M(i)\ge2$. Let $R_M(i)=21$. We work in $\rev M$ with heights $h$ and ranks of $\rev M$. Let $i'<j<i$ with $j$ after $u$ and suppose $[i',j,i]=-$. Then $D(j,i)\ge2$. The second digit of $i$ is $1$, so $I(j,i)=1$, and all pairs $i'',j$ with $i''<j$ turn negatively into $i$. The point $j$ comes after $i$ in $Y$ and so after $H$, and $j\neq a,u$. So $h(j)\ge2$ by Lemma~\ref{movedlabels}(iii). A three-cap that ends at $j$ can be extended by $i$, so $h(i)\ge3$, a contradiction. As $h(i)=2$, there is a negative turn into $i$, and only the pair $a,u$ is left.
\end{proof}

\begin{proposition}[formulas 51 to 98]\label{fivemoved}
There is no protected run $J_0,\dots,J_5$ as above.
\end{proposition}
The proof is in Section~\ref{formulas}. This proves Theorem~\ref{noright}. There is no slack here: the cost before the fifth payment may be exactly $7$.

\section{Type L at all corners}\label{left}

By Theorem~\ref{noright} all three corners have type L. So by Proposition~\ref{lsecond} and rotation, $H_B$ is the second or third point of $V$, $H_A$ is the second or third point of $T$, and $H_C$ is the second or third point of $X$.

\begin{lemma}\label{pieces}
$H_B\notin D_B$. The opening $D_B$ does not begin with a five-cap of $X$, and the piece at $B$ contains no four-cup of $X$. It contains exactly four low points of $X$, namely $B,b,p,q$. The rotated statements hold for $T$ at $C$ and for $V$ at $A$.
\end{lemma}
\begin{proof}
$H_B$ is one of the last three points of $Y$, and by \eqref{hopt} it is one of the first nineteen points of $X$. Points of $D_B$ have the same place in both orders, and $n\ge45$. So $H_B\notin D_B$. The points of a five-cap at the beginning of $X$ are low, and the fifth one is $H_B$. The third claim follows from (C2) and the last one from the first.
\end{proof}

\subsection*{Private cups at a low point}
Let $S^+$ be the set in Proposition~\ref{omitp}. Let $s$ be the low point of $Y$ with height $3$.

\begin{lemma}\label{privates}
There is a six-cup $R_B=(s,f,g,d,e,v)$ of $Y$ with the following properties.
\begin{enumerate}
\item[(i)] All six points come after the piece at $B$ in $X$ and in $Y$, and none of them is a corner. In $V$ they are at or after $H_A$.
\item[(ii)] In $X$ we have $s<f<g$ and $[s,f,g]_X=-$, and all pairs in the piece at $B$ turn positively into $s$.
\item[(iii)] In $T$ we have $C<g<f<s<H_C$, with $[C,g,f]_T=[C,f,s]_T=-$ and $[g,f,s]_T=+$.
\item[(iv)] $h_Y(s)=3$, and $[p,f,g]_Y=-$.
\end{enumerate}
\end{lemma}
\begin{proof}
A four-cap of $Y$ ends at $s$. By Lemma~\ref{pieces} there is none in the piece at $B$. So $s$ comes after this piece. By Proposition~\ref{omitp}(ii) there is a six-cup $R_B$ of $Y$ that starts at $s$ and meets $S^+$ only in $s$.

(i) We have $A\in Z_Y\subseteq S^+$ and $A\neq s$, because $A$ is right-low in $Y$ and $s$ is a start. So the cup avoids $A$. Its points come after the piece in $Y$, so also in $X$, and they are not $B$. $C$ is not in $Y$. The points of $V$ before $H_A$ are in $S^+$. So the points of $R_B$ other than $s$ are at or after $H_A$ in $V$, and $s$ is after them in $V$.

(ii) By nonextension $[B,s,f]_Y=-$. As $[B,s,A]_Y=+$, the four signs of $B<s<f<A$ give $[s,f,A]_Y=+$, that is, $s<_Xf$. If $g<_Xf$, then $[f,g,A]_Y=-$. We have $p<_Xf$ and so $[p,f,A]_Y=+$, and the four signs of $p<f<g<A$ give $[p,f,g]_Y=+$. Then $p,f,g,d,e,v$ is a six-cup of $Y$ that does not meet $S^+$, a contradiction. So $f<_Xg$, and in the same way $[p,f,g]_Y=-$. The three names $s,f,g$ have the same order in $X$ and $Y$, so $[s,f,g]_X=-$. As $s$ is low in $Y$, the pairs in the piece turn negatively into $s$ in $Y$ and positively in $X$.

(iii) From $[B,s,f]_Y=-$ we get $f<_Ts$ by \eqref{readrv}. We have $[B,p,s]_Y=-$, since $s$ is low, and $[p,s,f]_Y=-$ by nonextension. So all four signs of $B<p<s<f$ are negative, and $[B,p,f]_Y=-$. With $[p,f,g]_Y=-$ the four signs of $B<p<f<g$ give $[B,f,g]_Y=-$, so $g<_Tf$. The point $H_C$ is the second or third point of $X$, so it is in the piece at $B$ and not $B$. As $s$ is low in $Y$, $[B,H_C,s]_Y=-$ and $[B,H_C,s]_X=+$, so $s<_TH_C$. In $V$ we have $g<f<s$, because $s<f<g$ in $Y$. So $[C,g,f]_T=[C,f,s]_T=-$ by \eqref{readt}. Finally $[s,f,g]_Y=+$ means $\chi(s,f,g)=-$, so $\chi(g,f,s)=+$. This is $[g,f,s]_T$.

(iv) has been shown.
\end{proof}
By rotation we get six-cups $R_C$ and $R_A$ with the corresponding properties. The three cups may have common points.

\subsection*{All openings have at least six points}
\begin{proposition}\label{sixlong}
$m_A,m_B,m_C\ge6$.
\end{proposition}
\begin{proof}
By rotation suppose $m_C\le5$. By Lemma~\ref{pieces}, rotated, $D_C$ contains exactly four low points of $T$, and $H_C\notin D_C$. By \eqref{hopt}, rotated, there is a transversal $S$ of $T$ with $18=\tau(T)$ points that contains $A$ and whose first omitted point is $H_C$. So $D_C\subseteq S$. As $S$ has the least possible size, there is a six-cup $K$ of $T$ that meets $S$ only in $A$. It ends at $A$, and it avoids $D_C$.

Let $U$ be the first point of $T$ outside $D_C$, and $J$ the first point of $\rev X$ outside $D_C$. We use Section~\ref{short} for the order $T$ at the corner $C$. The six-cup $K$ ends at $A$, which is after $J$ in $T$, because $J$ is interior. So $T$ is not on the left at $C$, and it is on the right. By Lemma~\ref{rightside} $U$ is the last point of a five-cap of $T$, so it is not a start.

\emph{$U=H_C$.} Otherwise $U$ comes before $H_C$ in $T$. The four low points of $T$ before $H_C$ are in $D_C$, so $U$ is positive in $T$. By Lemma~\ref{twoprivate} for $S$ and $H_C$ the point $U$ is the start of a six-cup, a contradiction.

By Lemma~\ref{privates}(iii) $C<_Tg<_Tf<_Ts<_TH_C=U$. So $s\in D_C$. We have $[g,f,s]_T=+$ and $[C,f,s]_T=-$. So $I_T(f,s)\ge2$ and $D_T(f,s)\ge2$, and hence $A_T(s)\ge2$.

\emph{The first positive point.} Let $r$ be the first positive point of $T$. Then $r\le_Ts$ and $r\in D_C$. The points before $r$ are low in $T$, so they are a cap of $T$ and a cup of $\rev X$. As $r$ is positive in $T$, a three-cap of $\rev X$ ends at $r$. So low points of $\rev X$ after $r$ have height at least $3$, and those before $r$ have height at most $1$. By Theorem~\ref{cycle} $|Z_X|=8$, so there is a low point of $\rev X$ of height $2$. It is $r$. As $r$ is low in $\rev X$, all pairs before $r$ turn positively into $r$ in $T$, and $A_T(r)\le1$. So $r\ne s$.

So $D_C$ contains four low points of $T$ and the two positive points $r$ and $s$, and $m_C\ge6$, a contradiction.
\end{proof}

\subsection*{A corner with $H$ in the second place}
For $D\in\{A,B,C\}$ let $\delta_D=1$ if $H_D$ is the second point of the piece in which it lies, and $\delta_D=2$ if it is the third. Here $H_B$ lies in the piece at $A$, $H_C$ in the piece at $B$, and $H_A$ in the piece at $C$.

\begin{lemma}\label{seconds}
Let $\delta_B=1$. Then $V$ begins with $A,H_B,P,Q,r$, where $A,H_B,P,Q$ are the four low points of $V$ in the piece and all pairs before $r$ turn positively into $r$ in $V$. In $X$ we have $r<H_B<P<Q$ and
\[
O_X(r,H_B)=O_X(r,P)=5,\qquad O_X(P,Q)=4 ,
\]
and there is a six-cup $r,P,Q,c,d,e$ of $X$ that does not contain $C$. The rotated statements hold for the piece at $B$ if $\delta_C=1$, and for the piece at $C$ if $\delta_A=1$.
\end{lemma}
\begin{proof}
Write $H=H_B$. As $h_V(H)=1$ and $H$ is the second point of $V$, the low points of $V$ in the piece are $A,H,P,Q$ for some $P,Q$. By Lemma~\ref{pieces} the first five points of $V$ are not all low. Let $r$ be the first positive point. It is the third, fourth or fifth point.

\emph{All pairs before $r$ turn positively into $r$ in $V$.} By Proposition~\ref{sixlong} the first six points of $V$ are in $D_A$. The points before $r$ are low, so they are a cap of $V$ and a cup of $\rev T$. As $r$ is positive in $V$, a three-cap of $\rev T$ ends at $r$. So low points of $\rev T$ after $r$ have height at least $3$, and those before $r$ have height at most $1$. As $|Z_T|=8$, there is a low point of $\rev T$ with height $2$. So it is $r$. As $r$ is low in $\rev T$, the claim follows.

\emph{In $X$ we have $q<r<H$, and $[p,q,j]_X=+$ for $q<_Xj<_XH$.} The point $r$ is one of the first five points of $V$. By \eqref{hopt} and since $H_B\notin D_B$, $D_B$ has at most $18$ points, and they are the last points of $V$. So $r\notin D_B$. Hence $q<_Xr$, since $q\in D_B$. From $[A,H,r]_V=+$ and \eqref{readv} we get $r<_XH$. If $[p,q,j]_X=-$ with $q<j<H$, then $B,b,p,q,j,H$ is a six-cap, because $q$ and $H$ are low.

\emph{No six-cup of $V$ that ends at $p$ starts at $r$ or after $r$ in $V$.} Let $j$ be the start of one, $r\le_Vj$. If $j\in D_B$, the six-cup lies inside $D_B$, against \eqref{nosix}. So $j<_Vq$ and $q<_Xj$. If $j<_XH$, then $[p,q,j]_X=+$. Otherwise $q<_Xr<_XH<_Xj$, because $H<_Vr$ and so $j\ne H$. From $r<_Vq$ and $r<_Vj$ we get $[q,r,C]_X=+$ and $[r,j,C]_X=-$. The four signs of $q<r<j<C$ give $[q,r,j]_X=+$. With $[p,q,r]_X=+$ the four signs of $p<q<r<j$ give $[p,q,j]_X=+$ in this case too. But $j<_Vq<_Vp$, and the chord property in $V$ gives $\chi(j,q,p)=+$, that is, $[p,q,j]_X=-$, a contradiction.

\emph{Private cups at $r$.} Take the transversal of $X$ in \eqref{hopt}. Its first omitted point is $H$. The point $r$ comes before $H$ and after $B,b,p,q$, so it is positive in $X$. By Lemma~\ref{twoprivate} there are private cups of $r$ with different second points. They start at $r$, their other points are at or after $H$, and they do not contain $C$. Let $r,t,a,c,d,e$ be one of them. By nonextension $[B,r,t]_X=-$, and $[B,r,C]_X=+$ gives $[r,t,C]_X=+$. So $t<_Vr$. If $a<_Vt$, then $a,t$ is a pair before $r$ and $\chi(a,t,r)=+$. But $\chi(r,t,a)=+$, a contradiction. So $t<_Va$ and $[t,a,C]_X=-$. The four signs of $t<a<c<C$ give $[a,c,C]_X=-$, and in the same way we get $a<_Vc<_Vd<_Ve$. All these points come at or after $H\notin D_B$ in $X$. So they are not in $D_B$, and they come before $q$ and $p$ in $V$. We have $[p,d,C]_X=+$ and $[d,e,C]_X=-$, and the four signs of $p<d<e<C$ give $[p,d,e]_X=+$. So $\chi(d,e,p)=+$, and $t,a,c,d,e,p$ is a six-cup of $V$.

Suppose $r<_Va$. We have $[A,t,r]_V=+$, and $[A,t,a]_V=-$ by nonextension. The four signs of $A<t<r<a$ give $[t,r,a]_V=-$. So $r$ can replace $t$, and there is a six-cup of $V$ from $r$ to $p$, a contradiction. Hence $A<t<a<r$ in $V$.

So $t$ and $a$ are interior names before $r$ in $V$. There are at most three such names, since $r$ is at most the fifth point, and they are low, so they are among $H,P,Q$. As two different points $t$ occur, and $t$ is not the last of these names, there are three of them. So $V$ begins with $A,H,P,Q,r$. There is a private cup with $t=P$, and then $a=Q$. There is another one with $t=H$. As $A,H,P$ and $A,P,Q$ are caps of $V$, $H<_XP<_XQ$. The two cups give $O_X(r,P)=O_X(r,H)=5$ and $O_X(P,Q)\ge4$. As $[r,P,Q]_X=+$, $I_X(P,Q)\ge2$, and so $O_X(P,Q)=4$ by \eqref{sums}.
\end{proof}

\subsection*{Six points at each corner and the four cases}
At the corner $B$ we choose six points of the piece: the four low points of $X$ in the piece and the first two positive points of $X$ in the piece. They exist by Lemma~\ref{pieces} and Proposition~\ref{sixlong}. We take them in the order of $X$ and call this list $E_B$. The lists $E_C$, for $T$, and $E_A$, for $V$, are defined by rotation.

\begin{lemma}\label{sixchosen}
\begin{enumerate}
\item[(i)] The three lists have no common points. If $i<j$ are in $E_B$, then $I_X(i,j)\le2$. A point $j\in E_B$ is low in $X$ if and only if $[i,i',j]_X=-$ for all $i<i'<j$ in $E_B$, and exactly four points of $E_B$ are low.
\item[(ii)] The point $H_C$ is the second point of $E_B$ if $\delta_C=1$ and the third one if $\delta_C=2$. All pairs before $H_C$ in $X$ turn positively into $H_C$.
\item[(iii)] If $\delta_C=1$, then $E_B$ consists of the first six points of $X$, the third and the fourth point are low, and all pairs of the first four points turn positively into the fifth.
\end{enumerate}
The rotated statements also hold.
\end{lemma}
\begin{proof}
(i) The pieces are disjoint because $n\ge45$. A four-cup of $X$ that ends in the piece lies in the piece, since the piece is a beginning of $X$. By Lemma~\ref{pieces} there is none. A low point turns negatively from all pairs. If $j$ is one of the two positive points, all points of the piece before $j$ are low or are the other positive point, so they all belong to $E_B$. So a pair that turns positively into $j$ consists of points of $E_B$.

(ii) By Lemma~\ref{typesigns}, rotated, $h_X(H_C)=1$, and all pairs before $H_C$ turn positively. If $\delta_C=1$, $H_C$ is the second point of $X$ and low. The first two points of $X$ are in $E_B$. If $\delta_C=2$, $H_C$ is the third point of $X$, and it is the first positive one.

(iii) By Lemma~\ref{seconds}, rotated, the first four points of $X$ are low and the fifth one is positive, and all pairs before it turn positively into it. The sixth point of $X$ is in the piece. It is positive, because there are only four low points in the piece. So the first six points are those of $E_B$.
\end{proof}

A rotation permutes $\delta_A,\delta_B,\delta_C$ cyclically. So up to rotation the word $\delta_A\delta_B\delta_C$ is
\[
111,\quad112,\quad122\quad\text{or}\quad222 ,
\]
because the eight words of length $3$ form cyclic classes with $1,3,3$ and $1$ members.

\begin{proposition}[formulas 47 to 50]\label{fourcases}
None of the four cases is possible.
\end{proposition}
The proof is in Section~\ref{formulas}.

\begin{proof}[Proof of Theorems~\textup{\ref{main}} and~\textup{\ref{general}}]
If there is an admissible system, there is a normal one, and by Theorem~\ref{cycle} and a reflection there is a normal one in which $\rV,\rev X,\rev T$ are marked. By Theorem~\ref{noright} all corners have type L, and one of the four cases holds. This contradicts Proposition~\ref{fourcases}. So there is no admissible system. By the reduction in Section~\ref{three} this proves Theorem~\ref{general}. Theorem~\ref{main} is the case $b=44$, by \cite[Proposition~5]{J}.
\end{proof}

\section{The formulas}\label{formulas}

In this section we prove Propositions~\ref{oneside} to~\ref{obstruction}, \ref{removable}, \ref{sixpayments}, \ref{fivemoved} and~\ref{fourcases}. In each case we suppose that the statement is false, choose names for some points, and describe the situation by a propositional formula. We go through the programs that write the formulas and give the reason why every clause is true. The formulas are unsatisfiable, and this proves the propositions. The program names are those of this paper. Tables~\ref{ledgerone} and~\ref{ledgertwo} at the end of the section list the $98$ formulas. Table~\ref{overview} says which situation each group excludes.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lp{.63\textwidth}l@{}}
\toprule
formulas & excluded situation & used for\\
\midrule
1--3 & six-cups strictly on both sides of an inner upper point with total cost $7$ & Prop.~\ref{twosides}\\
4 & eleven disjoint last pairs of six-cups before $H$, where $H,u,v$ is a cap & Prop.~\ref{oneside}\\
5, 6 & $3$ paths before and $2$ paths after a six-cup that allows moves in both directions & Prop.~\ref{middle}\\
7 & $6$ paths before a six-cup from $h$ and a negative turn $h,u,j$ & Prop.~\ref{obstruction}\\
8--12 & $l$ paths before $H$ and $7-l$ paths at or after $H$, for $l=1,\dots,5$ & Prop.~\ref{closedside}\\
13 & $7$ paths under a chord, neither end of the chord removable & Prop.~\ref{removable}\\
14 & one payment on the left, five on the right, then cost $6$ & Prop.~\ref{sixpayments}\\
15--40 & six payments with one of $26$ pairs of lists of labels, then cost $6$ & Prop.~\ref{sixpayments}\\
41--46 & the same for the pair $11,21,31$ and $11,21,31$, in six cases & Prop.~\ref{sixpayments}\\
47--50 & type L at all corners, one formula for each word $111$, $112$, $122$, $222$ & Prop.~\ref{fourcases}\\
51--98 & five payments in the moved order with one of $48$ pairs of lists, then cost $6$ & Prop.~\ref{fivemoved}\\
\bottomrule
\end{tabular}
\medskip
\caption{The situations that are excluded by the formulas.}\label{overview}
\end{table}

\subsection{Meaning of the variables}\label{meaning}
Every name stands for a point of the signed order $Q$. Different names may stand for the same point unless we say otherwise. Ranks, labels, starts and ends are those of $Q$, so chains may use points that have no name. Variables describe the order and the equality of names, the sign of three names, which is true by convention if two of them coincide, and, for names $i,j$ and a number $r$, the statement ``$i<j$ and $I(i,j)\ge r$'' and the same for $D,O,W$. Further variables say that there is a chain with four or five points of a given sign with prescribed first and last two points, or with prescribed ends, or a six-cup with prescribed ends. In the formulas $14$ to $46$ and $51$ to $98$ the variables for chains speak only about chains whose points all have names. Truth values that are known in advance are inserted as constants. A program may leave out clauses that would be true. This only makes the formula weaker. So we have to give reasons only for the clauses that are present.

The following clauses occur in the formulas. In the formulas $5$ to $12$ the clauses for the ranks of equal names, the last two inequalities of (G3) for each sign and the last sentence of (G5) are left out. This only makes these formulas weaker. The clauses are the groups (G1) to (G7) of \cite[Section~20]{J}, where they are given in more detail, and they hold in every signed order.
\begin{enumerate}
\item[(G1)] $<$ is a strict order, for two names exactly one of $i<j$, $i=j$, $j<i$ holds, and equal names have the same signs and ranks.
\item[(G2)] The ranks are monotone in $r$ and satisfy \eqref{sums}, $I,O\le5$ and $D,W\le4$.
\item[(G3)] The inequalities \eqref{grow}, for both signs.
\item[(G4)] The four-sign rule.
\item[(G5)] A four-chain, five-cup or six-cup arises from a shorter chain by one more turn at the end with the right sign. The last edge of a chain with $k$ points has rank at least $k-1$.
\item[(G6)] Two chains of opposite sign with four and five points do not have the same ends, by (S2).
\item[(G7)] Under a six-cup from $i$ to $k$ we have $[i,j,k]=+$ for $i<j<k$.
\end{enumerate}
All of them remain true if the variables for chains are restricted to chains of named points, because all these clauses only extend chains of named points by a named point, or exclude something that is excluded for all chains.

If a name is known to be a start $s$, nonextension and $h(s)\le3$ give $W(i,s)\ge2$ and $D(i,s)\le3$ for all $i<s$. If it is known to be an end $e$, we have $D(e,j)\ge2$ and $W(e,j)\le3$ for $j>e$. We call these the \emph{end rules}.

\smallskip\noindent\textbf{Cells.} In the formulas $1$--$3$, $13$--$46$ and $51$--$98$ there are variables $\pi(i;r,m)$ and $\pi'(i;r,m)$. The first one means that there is a point $w<i$ of $Q$ with $I(w,i)\ge r$ and $D(w,i)\ge m$, and the second one that there is a point $w>i$ with $O(i,w)\ge r$ and $W(i,w)\ge m$. The labels are determined by them: for a start $s$ the first digit is at least $k$ if and only if $\pi(s;1,k)$, and the second one is at least $k$ if and only if $\pi(s;2,k)$. The clauses are those of the item ``Cells'' in \cite[Section~20]{J}:
\begin{enumerate}
\item[(D1)] $\pi$ is monotone in $r$ and in $m$, equal names have the same cells, and $I(i,j)\ge r$, $D(i,j)\ge m$ imply $\pi(j;r,m)$.
\item[(D2)] If $\pi(i;r,m)$ and $i<j$, then $I(i,j)\ge r+1$ or $D(i,j)\ge m+1$. If $I(i,j)\ge r+1$, then $\pi(i;r,1)$, and if $D(i,j)\ge m+1$, then $\pi(i;1,m)$.
\item[(D3)] $\pi(i;r,m)$ and $\pi'(i;6-r,5-m)$ do not both hold.
\item[(D4)] For a start $\pi(i;r,4)$ is false and $\pi'(i;5,1)$ is true, and dually for an end.
\item[(D5)] If $\pi(i;4,3)$, no named start comes after $i$, and dually. This follows from Lemma~\ref{edgerule}(i).
\end{enumerate}
In the formulas $14$--$46$ and $51$--$98$ there is the clause that $\pi(i;2,1)$ is true for the named starts, that is, for the payments on the left and the first points of the paths, which means that their labels are positive, and dually on the right. It is true there. It is not written for the low points $B,b,w$ and $a,u,P$ in the formulas $51$ to $98$. In the formulas $1$--$3$ and $13$ it is left out.

\subsection{Selecting paths}\label{selecting}
We use the network of \cite[Section~4]{I}. Let $F$ be a family of six-cups of $Q$. The network has a source, a sink and six layers, one for each position on a six-cup. For each point $v$ and each position $i$ at which $v$ occurs in a member there is a chain of arcs in the layer $i$, one arc for each gap between consecutive slopes at $v$ that are used at this position. At a start we add an incoming slope $-\infty$ and at an end an outgoing slope $+\infty$. These arcs have capacity $1$. A member goes through the layer $i$ from the slope of its edge into $v$ to the larger slope of its edge out of $v$. All other arcs have a large capacity. Every member of $F$ gives a path from the source to the sink. A cut of finite size that separates them consists of gaps, and their points are a transversal of $F$. Conversely the first gaps at the points of all starts are a cut. Therefore, if $\tau(F)\ge t$, there are $t$ paths, and each path is again a six-cup of $Q$, because the slopes increase. We have the following properties \cite[Section~4]{I}. The point at each position of a path is the point at this position on a member of $F$, and the first two and the last two points of a path are those of a member. Different paths have different first points and different last points. And
\begin{enumerate}
\item[(N)] if two paths have the same point $v$ at the same position $2,\dots,5$ and $i,v,j$ and $i',v,j'$ are the points at this position and the neighbouring ones, then $i\ne i'$, $j\neq j'$, and $[i,v,j']=-$ or $[i',v,j]=-$.
\end{enumerate}

\begin{lemma}\label{quota}
Let $F$ be a family of six-cups with $\tau(F)\ge t\ge2$.
\begin{enumerate}
\item[(i)] Let $x$ be a start and $y$ an end of members of $F$. The $t$ paths can be chosen such that one of them starts at $x$ and one of them (possibly another one) ends at $y$. One can also prescribe only one of these conditions.
\item[(ii)] Let $t=6$. The six paths can be chosen such that at least five labels occur at their starts and ends, where a label is counted separately in its two roles.
\end{enumerate}
\end{lemma}
\begin{proof}
We add an arc from the sink to the source whose flow has to be exactly $t$, and look for an integral circulation. By Hoffman's theorem it exists if and only if for each set $S$ of nodes the sum of the lower bounds on the arcs into $S$ is at most the sum of the capacities of the arcs out of $S$. If an arc of large capacity leaves $S$, this holds. So we suppose that apart from the arc from the sink to the source only arcs of capacity $1$ leave $S$.

(i) We put a lower bound $1$ on the arc from the source to $x$ and on the arc from $y$ to the sink. If $S$ contains neither the source nor the sink, the lower bounds of the arcs into $S$ add up to at most $1$, and they are $1$ only if the first node at $x$ is in $S$. Then a member that starts at $x$ leaves $S$, through an arc of capacity $1$. If $S$ contains both, we argue in the same way with $y$ and the complement of $S$. If $S$ contains the source and not the sink, the sum of the lower bounds is $t$, and the arcs that leave $S$ are a cut, so there are at least $\tau(F)\ge t$. If $S$ contains the sink and not the source, the sum is at most $2\le t$, and the arc from the sink to the source leaves $S$ with capacity $t$.

(ii) Let $\mathcal A$ be the set of the start labels and $\mathcal B$ the set of the end labels that occur in $F$. For $P\subseteq\mathcal A$ let $r(P)$ be the least number of gaps that separate the starts with a label in $P$ from the sink. The points of these gaps meet all members of $F$ with a start label in $P$. For $P'\subseteq\mathcal B$ define $r'(P')$ in the same way for the ends. The members of $F$ whose start label is not in $P$ and whose end label is not in $P'$ use at most $|\mathcal A|+|\mathcal B|-|P|-|P'|$ labels. By Theorem~\ref{family}, or because there are none,
\begin{equation}\label{quotacut}
6\le\tau(F)\le r(P)+r'(P')+|\mathcal A|+|\mathcal B|-|P|-|P'|+1 .
\end{equation}
Insert a node for each start label between the source and the starts with this label, and a node for each end label between the ends and the sink. First give the arcs from the source to the nodes for start labels the capacity $1$, and leave all arcs after the ends large. The largest flow has the value $f=|\mathcal A|-\max_P(|P|-r(P))$, because a cut is described by the set $P$ of those label nodes that lie on the side of the source. In the same way, with capacity $1$ on the arcs from the nodes for end labels to the sink, there is a flow of value $f'=|\mathcal B|-\max_{P'}(|P'|-r'(P'))$. By \eqref{quotacut} $f+f'\ge5$. So there are sets $\mathcal A_0\subseteq\mathcal A$ and $\mathcal B_0\subseteq\mathcal B$ with $|\mathcal A_0|+|\mathcal B_0|=5$ such that there are $|\mathcal A_0|$ paths from the starts to the sink that use different gaps, one from each label in $\mathcal A_0$, and $|\mathcal B_0|$ paths from the source to the ends that use different gaps, one to each label in $\mathcal B_0$.

Now give all arcs at the label nodes a large capacity again, and put a lower bound $1$ on the arcs that belong to the five labels in $\mathcal A_0$ and $\mathcal B_0$. Let $S$ be a set of nodes such that apart from the arc from the sink to the source only arcs of capacity $1$ leave $S$. If $S$ contains neither the source nor the sink, the sum of the lower bounds of the arcs into $S$ is the number of labels in $\mathcal A_0$ whose nodes are in $S$. The paths from these nodes to the sink leave $S$ through different gaps. If $S$ contains both, only arcs from nodes for labels in $\mathcal B_0$ that are not in $S$ count, and the paths from the source to these nodes leave $S$ through different gaps. If $S$ contains the source only, the sum is $6$, and we have a cut with at least $6$ arcs. If $S$ contains the sink only, the sum is at most $5$, and the capacity of the arc to the source is $6$. So there is an integral circulation, and it gives six paths on which all five labels occur.
\end{proof}

We write $s,b,c,d,p,e$ for the points of a path. In paths that lie to the right of a given point we read the points from right to left. Then $s$ is the last point and $e$ the first one, and the facts are the reflections.

\begin{lemma}[{\cite[Lemma~77]{J}}]\label{edgerule}
\textup{(i)} Let $i,j$ be the last two points of a five-cup, and let a six-cup start after $j$. Then $W(i,j)\ge3$ and $D(i,j)\le2$. If $i,j$ are the first two points of a five-cup and a six-cup ends before $i$, then $D(i,j)\ge3$.

\noindent\textup{(ii)} Let $s,b$ be the first two points of a six-cup and $h(s)=3$. Then $D(s,b)=4$, $[s,b,j]=+$ for all $j>b$, and $b$ is not a start. Two paths with starts of height $3$ have different second points. One can exchange starts between the paths, without losing \textup{(N)} and without changing the sets of starts and ends, so that afterwards the starts of height $3$ are in the same order as their second points. If $s<s'$ are two such starts and $b<b'$ the second points, then $[b,b',c']=-$.
\end{lemma}
\begin{proof}
All but the last claim is in \cite{J}. Suppose $[b,b',c']=+$. Then $b,b',c',d',p',e'$ is a six-cup that starts at $b$.
\end{proof}
The clauses $I(i,j)\ge4\Rightarrow W(i,j)\ge3$ if a named start comes after $j$, and the dual clauses, are called the \emph{edge rule}.

\begin{lemma}\label{strictsort}
Let $H<u<v$ with $[H,u,v]=-$, and let $M$ be a set of points before $H$ with $[i,H,u]=-$ for $i\in M$. Consider paths whose points are in $M$.
\begin{enumerate}
\item[(i)] For every path $[p,e,H]=-$ and $W(p,e)\ge4$. All pairs $x,p$ with $x<p$ turn positively into $e$. The point $p$ is not an end.
\item[(ii)] If $i\in M$ comes after an end $e$ of a path, then $[e,i,H]=+$. Different paths have different points $p$, and if $p<p'$ belong to two paths, then $[p,p',H]=+$.
\item[(iii)] By exchanging last points one can reach that the points $e$ are in the same order as the points $p$. Property \textup{(N)} still holds at the positions $2,3,4$, and the sets of starts and ends do not change. Afterwards, if $p<p'$ and $p'<e$, then $[p',e,H]=-$.
\end{enumerate}
\end{lemma}
\begin{proof}
If $i<j$ are in $M$ and $[i,j,H]=-$, then $i,j,H,u,v$ is a five-cap. Hence $W(i,j)\ge4$, and all $[x,i,j]$ with $x<i$ are positive, since there is no six-cap.

(i) By nonextension $[p,e,H]=-$. The point $p$ is the first point of a five-cap, so it is not an end.

(ii) By nonextension $[p,e,i]=-$. If $[e,i,H]=-$, then $p,e,i,H,u,v$ is a six-cap. If two paths have the same $p$, both cross turns there are positive by (i), against (N). If $p<p'$ and $[p,p',H]=-$, then $[d,p,p']=+$ and a six-cup ends at $p'$, against (i).

(iii) Let $p<p'$ and $e'<e$. Then $p<p'<e'<e$. By (i), (ii) and \eqref{slopes} $\mu(e',H)<\mu(e,H)<\mu(p,H)<\mu(p',H)$. So $[p,e',H]=[p',e,H]=-$, all earlier points turn positively into the pairs $p,e'$ and $p',e$, and we can exchange $e$ and $e'$. This lowers the number of inversions. The turns at the positions $2,3,4$ do not change. In the end $\mu(e,H)<\mu(p,H)<\mu(p',H)$ for $p<p'$, and this gives the last claim.
\end{proof}

\subsection{Formulas 1 to 3: Proposition~\ref{twosides}}
Suppose $\tau(F)+\tau(G)\ge7$. Up to reflection we can choose $6$ paths for $F$ and $1$ for $G$, or $5$ and $2$, or $4$ and $3$. The program \texttt{sides} with the arguments \texttt{61}, \texttt{52}, \texttt{43} is the program \texttt{two\_sides} of \cite{J} for these numbers of paths. It writes the clauses without a bound for the number of labels, without the clause on positive labels and with the group on four paths. The names are $H$ and the points of the seven paths. The clauses are listed in \cite[Section~20, ``The clauses for two sides'']{J}, and the reasons are given there for any numbers $k,l\ge1$ of paths and any labels, from \cite[Lemmas~77, 79 and~80]{J}. The assumptions there are those of Proposition~\ref{twosides}. The three formulas are unsatisfiable, so $\tau(F)+\tau(G)\le6$.

\subsection{Formula 4: Proposition~\ref{oneside}}
Suppose that the first statement is false. Let $P$ be the set of all points $p$ and $E$ the set of all points $e$ such that $p,e$ are the last two points of a six-cup in $M$. By Lemma~\ref{strictsort}(i) $P\cap E=\emptyset$. So these pairs are the edges of a bipartite graph, and no set of at most $10$ points of $P\cup E$ meets all of them. By K\H{o}nig's theorem there are $11$ disjoint pairs $(p_i,e_i)$. As in Lemma~\ref{strictsort} we exchange last points such that $p_1<\dots<p_{11}$ and $e_1<\dots<e_{11}$. Each pair is still the last pair of a six-cup in $M$, and
\begin{equation}\label{matched}
[p_i,e_j,H]=-\qquad\text{if $j\le i$ and $p_i<e_j$.}
\end{equation}
The $29$ names are the first four points of a six-cup in $M$ that ends with $p_1$ and an end, the points $p_i,e_i$, and $H<u<v$. They stand for different points. The only comparisons that are not fixed are those of $p_i$ and $e_j$ with $j<i$. The program \texttt{one\_side}, with the argument \texttt{11}, writes (G1)--(G7) and the following clauses. Let $i,j$ be names before $H$.
\begin{enumerate}
\item $[i,H,u]=-$, $[H,u,v]=-$, and the first four names and $p_1$ are a cup.
\item $I(i,p)\le4$ and $O(i,p)\ge2$ for $p\in P$: there is a six-cup $\dots,p,e$, and $[i,p,e]=+$ by Lemma~\ref{strictsort}(i).
\item $W(e,j)\le3$ and $D(e,j)\ge2$ for $e\in E$ and all names $j>e$. These are end rules. Moreover $I(e,j)\le4$ if $j<H$. Otherwise a six-cup ends with $e,j$, and $[e,j,H]=+$ by Lemma~\ref{strictsort}(ii) gives a seven-cup.
\item $W(p,p')\le3$ for $p<p'$ in $P$. If $W(p,p')=4$, all pairs $x,p$ turn positively into $p'$, and a six-cup ends at $p'$, against Lemma~\ref{strictsort}(i).
\item $D(p,j)\ge2$ or $I(p,j)\ge5$ for $p\in P$ and all names $j>p$: if no pair turns negatively into this edge, it extends a five-cup that ends at $p$.
\item If $[i,j,H]=-$, then $W(i,j)\ge4$, and if moreover $i\in P\cup E$, then $I(i,j)\ge5$. Indeed $i,j,H,u,v$ is a five-cap, all earlier points turn positively into $i,j$, and a five-cup ends at $i$.
\item If $[i,j,H]=+$, then $I(i,j)\le4$, since there is no seven-cup. If moreover $i\in P\cup E$, then $D(i,j)\ge2$. For $i\in P$ this follows from (5), for $i\in E$ it is (3).
\item The signs \eqref{matched}, and $[e,j,H]=+$ for $e\in E$, $[p,p',H]=+$ for $p<p'$ in $P$. This is Lemma~\ref{strictsort}(ii).
\end{enumerate}
The formula is unsatisfiable. The program does not assume that $H$ is a start, and we have not used it. The mirror statement follows by reflection.

\subsection{Formulas 5 and 6: Proposition~\ref{middle}}
Suppose $\tau(F)\ge6$ and $\tau(G)\ge5$. We remove from $F$ the members that start at the carriers of the start labels $00$, $10$ and $20$, and choose $3$ paths for the family that is left. We remove from $G$ the members that end at the carriers of the end labels $10$ and $20$ and $30$, and choose $2$ paths. As $00$ does not occur, the ends of these two paths are right-positive. At most one of the three paths on the left starts at a low point, and then its label is $30$. The names are $h,f_1,\dots,f_5$, the points of the five paths, and two more names on each side, together $6+30+4=40$. Program \texttt{cycle} is for the case that all three starts are positive, and program \texttt{cycle30} for the case that one of them has the label $30$. In the second case this path is the third one. The paths are not sorted.

Let $w_1<w_2<s$ be points with $[w_1,w_2,s]=+$, where $s$ is the first one of the positive starts of the paths on the left. These are the two names on the left. On the right we do the same with the last one of the ends.
\begin{enumerate}
\item $h,f_1,\dots,f_5$ is a cup, and there is a six-cup from $h$ to $f_5$. The paths on the left are before $h$, those on the right after $f_5$. $[i,h,f_j]=-$ for all points $i$ of paths on the left, and $[h,f_j,z]=+$ for all names $z>f_j$. These are the assumptions (i) and (ii).
\item The points of a path are a cup. Two paths on the same side satisfy (N), and their starts and ends are different.
\item For each positive start $s$ of a path on the left: $[w_1,w_2,s]=+$, or another positive start of a path is before $s$. Dually on the right.
\item If $s$ is a positive start of a path on the left and $s<i$, then $D(s,i)\ge2$ or $I(s,i)\ge3$: if all pairs turn positively into the edge $s,i$, it extends a three-cup that ends at $s$. The same for the ends of paths on the right.
\item If $e$ is the last point of a path on the left and $i<e$, then $W(i,e)\ge2$ or $O(i,e)\ge3$. This is the dual of (4), and we have to show that $e$ is right-positive. Let $f_4,f_5$ be the last two points of the cup in the middle and $z,z'$ the first two points of a path on the right. By nonextension $[f_4,f_5,z]=[f_5,z,z']=-$. If $[e,f_4,f_5]=-$, then $e,f_4,f_5,z,z'$ is a five-cap that begins at an end. So $[e,f_4,f_5]=+$. The dual clause on the right is true because $[h,f_1,z]=+$ for the first point $z$ of a path on the right.
\item Only in \texttt{cycle30}: let $s,b$ be the first two points of the path with start label $30$. Then $D(s,b)\ge4$, and $I(i,s)=1$ for all $i<s$.
\end{enumerate}
Both formulas are unsatisfiable, a contradiction.

\subsection{Formula 7: Proposition~\ref{obstruction}}
Suppose $\tau(F)\ge6$. From the four signs of $i<h<u<j$ we get $[i,h,j]=-$ for live points $i$ of $F$. So Lemma~\ref{strictsort} applies with $h,u,j$ in the place of $H,u,v$ and the live points as $M$. We choose six paths for $F$ and sort the last pairs. The $44$ names are the six points of the cup from $h$ to $v$, $u$, $j$ and the points of the paths. Program \texttt{obstruct} writes the following clauses.
\begin{enumerate}
\item $u\le v$ and $[h,u,j]=-$. The six points from $h$ to $v$ are a six-cup. $[i,h,y]=-$ for all points $i$ of paths and for $y=u$, $y=j$ and the points $y\ne h$ of the cup.
\item For each path: its points are a six-cup, $O(s,b)\ge5$, $I(p,e)\ge5$, $W(p,e)\ge4$, $[p,e,h]=-$, $[x,p,e]=+$ for all names $x<p$, and $[x,s,b]=-$ for all $x<s$, by nonextension.
\item For two paths, where $p<p'$: $e<e'$, $s\neq s'$, $[p,p',h]=[e,e',h]=+$, and $[p',e,h]=-$ if $p'<e$. Property (N) holds at the positions $2,3,4$. At position $5$ the clauses hold because $p\ne p'$.
\item The edge rule: if $i<j'<h$ and $I(i,j')\ge4$, then $W(i,j')\ge3$, because $h$ is a start.
\end{enumerate}
The formula is unsatisfiable. The mirror statement follows by reflection.

\subsection{Formulas 8 to 12: Proposition~\ref{closedside}}
Suppose $\tau(F)+\tau(G)\ge7$. Let $G_1$ be the family of members of $G$ strictly after $H$, and $l=\tau(F)$, $r=\tau(G_1)$. Then $l,r\ge1$. By Proposition~\ref{twosides} $l+r\le6$. As $\{H\}$ meets all other members of $G$, $\tau(G)\le r+1$. So $l+r=6$ and $\tau(G)=r+1$, and $H$ is a start of a member of $G$. We choose $l$ paths for $F$ and $r+1$ paths for $G$, one of which starts at $H$ (Lemma~\ref{quota}(i)). Different paths have different starts, so exactly one path starts at $H$ and the others are strictly after $H$. The first two points $y,y'$ of a path strictly after $H$ satisfy $[H,y,y']=-$ and $[i,H,y]=-$ for live points $i$ of $F$. So Lemma~\ref{strictsort} applies on the left, and its reflection applies to the $r$ strict paths on the right, with the last two points of a path on the left. We sort the pairs $p,e$ on both sides.

The names are the points of all paths, where $H$ is the first point of its path, $42$ in total. For $l=2$, $r=4$ there are three more names. They stand for three points of $Q$ that are different from each other and from all points of the paths, in increasing order. They exist because $Q$ has at least $45$ points. The program \texttt{closed}, and \texttt{closed\_extra} for $l=2$, writes these clauses:
\begin{enumerate}
\item All paths are six-cups. $[i,H,j]=-$ for points $i$ of paths on the left and points $j\ne H$ of paths on the right.
\item On the left the clauses (2) and (3) of formula $7$, with $H$ in the place of $h$ and (N) at the positions $2,3,4$, and on the right the reflected clauses for the $r$ strict paths.
\item Property (N) for a strict path on the right and the path that starts at $H$, at the positions $2,3,4$ in the reflected numbering, and their last points are different.
\end{enumerate}
In (3) the sorting has to be considered. It exchanges only the first points of strict paths on the right. In the reflected numbering these are the points at position $6$, and the points at the positions $1$ to $5$ stay together. So (N) is not affected at the positions $2,3,4$. The five formulas for $l=1,2,3,4,5$ are unsatisfiable. The mirror statement follows by reflection.

\subsection{Pairs of paths}\label{pairs}
In the formulas $13$ to $46$ and $51$ to $98$ the paths are numbered in the order of their starts. Before that we exchange starts and last points as in Lemma~\ref{edgerule}(ii) and its reflection. We write $s,\dots,e$ and $s',\dots,e'$ for two paths with $s<s'$. The programs write the following clauses for them. We call this group (P).
\begin{enumerate}
\item Each path is a six-cup, $O(s,b)\ge5$ and $I(p,e)\ge5$. $e\ne e'$.
\item If $s$ and $s'$ have the same positive label, then $I(s,s')\ge3$, and if $e$ and $e'$ have the same positive label, then $O\ge3$ for the pair of these two points. This is Lemma~\ref{equal}. The label $30$ in formula $13$ is discussed there.
\item If $s'<e<e'$, then $I(s,s')+O(e,e')\le4$. If $s'<e'<e$, then $I(s,s')+O(e',e)\le5$.
\item If $h(s)=3$, then $b\neq s'$. If $h(s)=h(s')=3$, then $b<b'$, and for any two paths, if $h(s)=3$ and $b<b'$, then $[b,b',c']=-$. Dually for the last pairs.
\item Property (N).
\end{enumerate}
In (4) the condition $h(s)=3$ is written as $D(s,b)\ge4$.
\begin{lemma}\label{crossing}
The clauses \textup{(3)} and \textup{(4)} are true.
\end{lemma}
\begin{proof}
Let $s<s'<e<e'$. By the chord property $[s,s',e]=[s',e,e']=+$. So $I(s',e)\ge I(s,s')+1$ and $O(s',e)\ge O(e,e')+1$, and \eqref{sums} gives the claim. Let $s<s'<e'<e$. Then $[s,s',e]=[s,e',e]=+$. By the four-sign rule $[s,s',e']$ and $[s',e',e]$ are not both negative. In the first case $I(s,e')\ge I(s,s')$ and $I(e',e)\ge I(s,s')+1$. In the second case $O(s',e)\ge O(e',e)$, and so $O(s,s')\ge O(e',e)+1$ because $[s,s',e]=+$. Both give the claim.

If $D(s,b)\ge4$, then $h(s)=3$, because $[x,s,b]=-$ for all $x<s$. So (4) is Lemma~\ref{edgerule}(ii). In the last claim of (4) the start $s'$ need not have height $3$, and the proof is the same.
\end{proof}

\subsection{Formula 13: Proposition~\ref{removable}}
Let $x$ and $y$ be the first and the last live point of $G$. Suppose that $\tau(G)\ge7$, that $[x,j,y]=+$ for $x<j<y$, and that neither $x$ nor $y$ is removable. So there are a start $u\neq x$ of a member of $G$ with $L(u)\le L(x)$ and a last point $v\ne y$ with $R(v)\le R(y)$. We have $u>x$ and $v<y$.

\begin{lemma}\label{fivekinds}
\begin{enumerate}
\item[(i)] If $x<i,j<y$, $I(x,i)\ge3$ and $O(j,y)\ge3$, then $j<i$ and $x,j,i,y$ is a cup.
\item[(ii)] $x$ and $u$ are positive, $y$ and $v$ are right-positive, $I(x,u)\ge3$, $O(v,y)\ge3$ and $v<u$. The second digits of $L(x),L(u),R(y),R(v)$ are at least $2$.
\item[(iii)] Only the labels $22,30,31,32,33$ occur at the starts and at the ends of members of $G$. $L(x),R(y)\in\{22,32,33\}$. If a start has the label $30$ or $31$, then $L(x)=22$, and if an end has one of them, then $R(y)=22$.
\item[(iv)] If a start $s$ of a member has the label $30$ or $31$ and $e$ is the last point of a member, then $e<s$ does not hold. If $e$ has the end label $30$ or $31$ and $s$ is a start of a member, then $e<s$ does not hold.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) is Lemma~\ref{mixed}(ii).

(ii) If $u$ is low, $h(u)>h(x)$, a contradiction. If $x$ is low, $A(x)=0$ and so $A(u)=0$, and $u$ is low. So both are positive, and Lemma~\ref{equal} gives $I(x,u)\ge3$. By reflection the same holds for $y$ and $v$. By (i) $v<u$ and $[x,v,u]=[v,u,y]=+$. So $I(v,u)\ge2$ and $O(v,u)\ge2$. As $v$ is an end and $u$ a start, $D(v,u)\ge2$ and $W(v,u)\ge2$ by the end rules. So the second digits of $L(u)$ and $R(v)$ are at least $2$, and so are those of $L(x)$ and $R(y)$.

(iii) Let $s\neq x$ be a start of a member. If $L(s)\le L(x)$, we can take $s$ for $u$, and by (ii) the second digit of $L(s)$ is at least $2$. As $11$ and $21$ are $\le L(x)$, these labels do not occur. A low start $s$ has $h(s)>h(x)\ge2$, so its label is $30$ and $h(x)=2$. If $L(s)=31$ and $h(x)=3$, then $L(s)\le L(x)$, a contradiction. So $L(x)=22$ in this case too.

(iv) Let $L(s)\in\{30,31\}$ and $e<s$. By (iii) $s\ne x$ and $L(x)=22$. We have $I(x,s)\le2$. This holds for $L(s)=30$ because $s$ is low, and for $L(s)=31$ because otherwise (i) and the proof of (ii), with $s$ and $v$, give $A(s)\ge2$. Suppose first $e\le v$. If $I(x,e)\ge3$, then $v<e$ by (i). So $I(x,e)\le2$. Choose $i<x$ with $I(i,x)\ge2$ and $D(i,x)\ge2$. If $[i,x,e]=+$, then $I(x,e)\ge3$, so $[i,x,e]=-$ and $D(x,e)\ge3$. As $e$ is an end, $D(e,s)\ge2$, and $A(s)\le1$ gives $I(e,s)=1$. So $[x,e,s]=-$, and $D(e,s)\ge4$, but $h(s)=3$. If $v<e$, we have $v<s$, and the same argument with $v$ in the place of $e$ gives a contradiction. The second claim is the reflection of the first one.
\end{proof}

We choose seven paths for $G$ such that one of them starts at $x$ and one ends at $y$. After the exchanges of Section~\ref{pairs}, which do not change the sets of starts and ends, the first path starts at $x$. By reflection we may suppose that $L(x)\le R(y)$ as two-digit numbers. The $45$ names are the points of the paths, $u$, $v$, and one more name for $y$. Program \texttt{removable} writes the following clauses, besides (G1)--(G7), the end rules, the edge rule, the cells and (P).
\begin{enumerate}
\item $x<v<u<y$. All last points of paths are $\le y$, and one of them is $y$. $[x,j,y]=+$ for all names $j$ with $x<j<y$.
\item The label of every start and of every last point of a path is one of $22,30,31,32,33$. The labels of $x$ and $y$ are among $22,32,33$. A start of a path with the label $30$ or $31$ implies $L(x)=22$, and dually. This is Lemma~\ref{fivekinds}(iii). Moreover $L(x)\le R(y)$ as numbers.
\item $u$ is a start and $v$ an end, so the end rules, the cells, the edge rule and clause (6) are written for them too. $L(u)$ and $R(v)$ are among $22,32,33$, both digits of $L(u)$ are at most those of $L(x)$, and the same for $R(v)$ and $R(y)$. $I(x,u)\ge3$ and $O(v,y)\ge3$.
\item If $e<s$ for a start $s$ and a last point $e$ of paths, neither of their labels is $30$ or $31$. This is Lemma~\ref{fivekinds}(iv). At most one path starts at a point with the label $30$ and at most one ends at such a point, since this label has only one carrier in each role.
\item If $I(x,i)\ge3$ and $O(j,y)\ge3$ for names $i,j$ between $x$ and $y$, then $j<i$ and $[x,j,i]=[j,i,y]=+$. The program writes this for the starts $i$ and the last points $j$ of paths and, with $i<j$ excluded, for all names.
\item If $x<i<j$, $j$ is a named start and $I(x,i)\le2$, then $[x,i,j]=+$. Dually, if $i<j<y$, $i$ is a named end and $O(j,y)\le2$, then $[i,j,y]=+$.
\item Let $s,b,c,d,p,e$ be a path. If $s\neq x$, $O(s,y)\le2$ and $O(p,y)\le2$, then $D(d,p)\le2$. If $I(x,e)\le2$ and $I(x,b)\le2$, then $W(b,c)\le2$.
\item Let $p<p'$ be the points $p$ of two paths, $W(p',e')\ge4$ and $O(p',y)\le2$. Then $[p,p',y]=+$. Dually, if $b'<b$, $D(s',b')\ge4$ and $I(x,b')\le2$, then $[x,b',b]=+$.
\end{enumerate}
\begin{lemma}
The clauses \textup{(6)}, \textup{(7)} and \textup{(8)} are true.
\end{lemma}
\begin{proof}
(6) As $A(x)\ge2$, there is $i'<x$ with $I(i',x)\ge2$ and $D(i',x)\ge2$. As $I(x,i)\le2$, $[i',x,i]=-$ and $D(x,i)\ge3$. If $[x,i,j]=-$, then $D(i,j)\ge4$, but $j$ is a start.

For (7) and (8) we use that $B(y)\ge2$. So there are $z<z'$ after $y$ such that $y,z,z'$ is a cap and $O(y,z)\ge2$. Let $j<y$ with $O(j,y)\le2$. Then $[j,y,z]=-$, and $j,y,z,z'$ is a four-cap.

(7) Suppose $O(s,y),O(p,y)\le2$. If $[d,p,z]=+$, then $s,b,c,d,p,z$ is a six-cup, and $[s,y,z]=+$ by the chord property. This contradicts what we have just shown for $j=s$. So $[d,p,z]=-$, and $d,p,z,z'$ is a cap because $[p,z,z']=-$. So $W(d,p)\ge3$ and $D(d,p)\le2$. The second claim is the reflection.

(8) Suppose $[p,p',y]=-$. Then $p,p',y,z,z'$ is a five-cap, since $p',y,z,z'$ is a cap. As there is no six-cap, all pairs $i,p$ turn positively into $p'$. So a six-cup $s,b,c,d,p,p'$ ends at $p'$. But $W(p',e')\ge4$ means that a five-cap starts at $p'$, a contradiction. The second claim is the reflection.
\end{proof}
In (7) the program leaves out the first clause for $s=x$ only. This is a clause less, and the formula becomes weaker. The formula is unsatisfiable, and Proposition~\ref{removable} is proved. We have not used that $G$ comes from a normal system, and there is no assumption on the number of points.

\subsection{Lists of labels}\label{listsec}
We need the order of the positive labels. It is
\begin{equation}\label{poset}
11<21<22<32<33,\qquad 21<31<32 ,
\end{equation}
where $22$ and $31$ are not comparable. So $33$ is the largest label.

Let a protected run be given, and let $\lambda_1,\dots,\lambda_k$ be the labels of the payments on the left, in the order in which they are made. We call a positive start label \emph{lost} if it is not one of the $\lambda_i$, but is $\le$ one of them. The same definitions are used on the right.

\begin{lemma}\label{lost}
Let $J$ be the last family of the run. The labels $\lambda_i$ are different, and $\lambda_j\le\lambda_i$ does not hold for $i<j$. No start label that occurs in $J$ is lost or is one of the $\lambda_i$. If $J$ is not empty, no $\lambda_i$ is $33$. The same holds on the right.
\end{lemma}
\begin{proof}
When a point with the label $\lambda_i$ is paid, it is removable. So no label $\lambda\le\lambda_i$ occurs at a start in the family after this payment, and none is paid on the left later. This proves the first three claims. If $33$ were paid, no start label would be left for $J$.
\end{proof}
So a list of labels without a lost label is a list of all elements of a downset of \eqref{poset}, in an order that is compatible with \eqref{poset}. A list with exactly one lost label is a downset without one element that is not maximal in it. The downsets are $\{11\}$, $\{11,21\}$, $\{11,21,22\}$, $\{11,21,31\}$, $\{11,21,22,31\}$, $\{11,21,22,31,32\}$ and the set of all six labels. If $33$ is in the list, five other labels are paid or lost. This gives Table~\ref{shortlists}.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}rlcrlcrl@{}}
\toprule
1 & $11,21$ & & 6 & $11,21,22$ & & 12 & $11,21,22,31$\\
2 & $11,22$ {\footnotesize($21$)} & & 7 & $11,21,31$ & & 13 & $11,21,22,32$ {\footnotesize($31$)}\\
3 & $11,31$ {\footnotesize($21$)} & & 8 & $11,22,31$ {\footnotesize($21$)} & & 14 & $11,21,31,22$\\
4 & $21,22$ {\footnotesize($11$)} & & 9 & $11,31,22$ {\footnotesize($21$)} & & 15 & $11,21,31,32$ {\footnotesize($22$)}\\
5 & $21,31$ {\footnotesize($11$)} & & 10 & $21,22,31$ {\footnotesize($11$)} & & 16 & $11,22,31,32$ {\footnotesize($21$)}\\
 & & & 11 & $21,31,22$ {\footnotesize($11$)} & & 17 & $11,31,22,32$ {\footnotesize($21$)}\\
 & & & & & & 18 & $21,22,31,32$ {\footnotesize($11$)}\\
 & & & & & & 19 & $21,31,22,32$ {\footnotesize($11$)}\\
\bottomrule
\end{tabular}
\medskip
\caption{The lists of $2$, $3$ and $4$ labels with at most one lost label. The lost label is in parentheses.}\label{shortlists}
\end{table}

\subsection{Formulas 14 to 46: Proposition~\ref{sixpayments}}\label{budgetformulas}
Suppose that there is a protected run $J_0,\dots,J_6$ with the properties (i) to (iii). By Lemma~\ref{quota}(ii) we choose six paths for $J_6$ such that at least five labels occur at their starts and ends. We exchange first and last points as in Section~\ref{pairs}, which does not change the sets of starts and ends.

\begin{lemma}\label{sixcases}
At most one of the twelve positive labels, counted by role, is neither the label of a payment nor a label of a path. The first payment on each side, if there is one, has a label with second digit $1$. Up to reflection one of the following holds.
\begin{enumerate}
\item[(a)] There are one payment on the left and five on the right.
\item[(b)] There are two payments on the left and four on the right, or three on each side. The labels of the payments are two of the lists in Table~\textup{\ref{shortlists}}, and at most one label is lost on both sides together.
\end{enumerate}
In \textup{(b)} there are $16+11=27$ cases, up to reflection.
\end{lemma}
\begin{proof}
By Lemma~\ref{lost} the six labels of the payments and the five labels at the paths are different, if the role is counted. This is the first claim. By Lemma~\ref{lost} a lost label does not occur at the paths. So at most one label is lost on both sides together. If the first payment on a side has second digit at least $2$, its label is $\ge22$, and $11$ and $21$ are lost, a contradiction. As $J_6$ is not empty, a label is left on each side, and so there are at most five payments on a side. This gives the splits $1+5$, $2+4$ and $3+3$. The lists with two labels are $1$ to $5$, and only list $1$ has no lost label. The lists with three labels are $6$ to $11$, and $6$ and $7$ have no lost label. The lists with four labels are $12$ to $19$, and $12$ and $14$ have no lost label. For $2+4$ there are $1\cdot8+4\cdot2=16$ pairs. For $3+3$ there are $3$ pairs of the lists $6$ and $7$, up to reflection, and $2\cdot4=8$ pairs of one of them with one of the lists $8$ to $11$.
\end{proof}
The formulas are distributed as in Table~\ref{keys}. For the pair of the list $7$ with itself there are six formulas, which are explained below.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
formulas & list on the left & lists on the right\\
\midrule
14 & one payment & five payments, no labels are prescribed\\
15--22 & 1 & 12, 13, 14, 15, 16, 17, 18, 19\\
23, 24 & 2 & 12, 14\\
25, 26 & 3 & 12, 14\\
27, 28 & 4 & 12, 14\\
29, 30 & 5 & 12, 14\\
31--36 & 6 & 6, 7, 8, 9, 10, 11\\
37--40 & 7 & 8, 9, 10, 11\\
41--46 & 7 & 7\\
\bottomrule
\end{tabular}
\medskip
\caption{The lists of the payments in the formulas 14 to 46, with the numbers of Table~\ref{shortlists}.}\label{keys}
\end{table}

\emph{The names.} There are $46$ names: the six payments, the points of the six paths, and two more names on each side. Let $s$ be the first payment on the left. It has $A(s)=1$ by Lemma~\ref{sixcases}. Let $w_1<w_2<s$ be points in $P$ as in (iii). If $L(s)=11$, let $w_1,w_2$ be the first two points of $Q$. All pairs before $s$ turn positively into $s$ then, and there are at least two points before $s$ because $s$ is positive. We choose names on the right in the same way. All points of the paths are live points of $J_6$ and so in $P$. The variables for chains speak about chains of named points. All names stand for points of $P$. So
\begin{equation}\label{closedp}
\text{every six-cup of named points with positive labels at its start and end is in $J_0$.}
\end{equation}
In particular the paths are in $J_0$, also after the exchange of first and last points. They start and end at live points of $J_6$ and avoid all payments, so they are in $J_6$. Labels and ranks are those of $Q$.

\emph{The clauses.} All these formulas contain (G1)--(G7), the end rules and cells for the named starts and ends, which are the payments and the first and last points of the paths, the edge rule, (P), and the following clauses. We describe them for the left side. The dual clauses are written for the right side.
\begin{enumerate}
\item The payments on the left increase in the order in which they are made, and all paths start after the last one. $w_1<w_2$ come before the first payment $s$, and $[w_1,w_2,s]=+$.
\item In the formulas $15$ to $46$ the labels of the payments are those of the lists. In all formulas: if a payment on the left has the positive label $\lambda$, no later payment on the left and no start of a path has a label $\le\lambda$. For any two of the twelve positive labels, one of them occurs at a payment or at a path, in its role.
\item Let $z$ be a payment on the left and $p,e$ the last two points of a path. Then $[z,p,e]=+$.
\item Let $z$ be a payment on the left with label $\lambda$, and let $r$ be the last payment on the right. If $i$ and $e$ are names with $z<i<e<r$, $L(i)=\lambda$ and $R(e)$ positive, then there is no six-cup of named points from $i$ to $e$.
\item Let $z$ and $\lambda$ be as in (4), and let $b,c$ be the second and third point of a path. If $z<i<b$ and $L(i)=\lambda$, then $[i,b,c]=-$.
\item Only in the formulas $15$, $17$, $32$ and $41$ to $46$: let $z$ be a payment on the left and $j>z$ any name. Then $h(j)\ge2$. If $I(z,j)\ge2$, then $A(j)\ge2$. If $h(z)\ge k$, then $A(j)\ge2$ or $D(z,j)\ge k+1$, for $k=1,2,3$.
\item Only in the formulas $41$ to $46$: $h(w_1)=0$, $h(w_2)=1$ and $A(w_2)=0$.
\end{enumerate}
The first statement in (2) is Lemma~\ref{lost}, and the last one is Lemma~\ref{sixcases}. In (7) the first payment on each side has the label $11$, so $w_1$ and $w_2$ are the first two points of $Q$.
\begin{lemma}\label{paymentclauses}
The clauses \textup{(3)} to \textup{(6)} are true.
\end{lemma}
\begin{proof}
Let $J$ be the family from which $z$ is paid. Then $z$ is the first live point of $J$. Let $y$ be its last live point. By the definition of a run $[z,j,y]=+$ for $z<j<y$. The paths are in $J_6\subseteq J$.

(3) If $e=y$, this is the chord property for $J$. Otherwise $e<y$, and $[z,e,y]=+$ and, by nonextension, $[p,e,y]=-$. In the four signs of $z<p<e<y$ the third is positive and the fourth negative. So the first one, $[z,p,e]$, is positive.

(4) Suppose that there is such a six-cup $K$. Its start $i$ has the label $\lambda$, which is positive, and $R(e)$ is positive. By \eqref{closedp} $K\in J_0$. The payments on the left that were made before $z$ are smaller than $z<i$. The payments on the right that were made before $z$ are $\ge r>e$. So $K$ avoids all payments made before $z$, and $K\in J$. So $\lambda$ occurs in $J$ at a start other than $z$, but $z$ is removable in $J$.

(5) Suppose $[i,b,c]=+$. Then $i$ and the last five points of the path are a six-cup of named points. Its last point is that of the path, which is in $J_6$, so it is before $r$ and its end label is positive. Its start has the label $\lambda$, and we get a contradiction as in (4).

(6) Here we use that $z$ is protected. If $A(j)\ge2$, then $h(j)\ge2$, and nothing else is claimed. Let $A(j)\le1$. By \eqref{protect} $I(z,j)=1$. So all pairs $i,z$ turn negatively into $j$, and $D(z,j)\ge h(z)+1$. As $z$ is positive, $h(z)\ge1$, and so $h(j)\ge2$.
\end{proof}
In (4) and (5) it does not matter in which order the payments on the two sides follow one another. In (6) the name $j$ can also be a payment on the right, a point of a path or one of the additional names.

\emph{Formulas 41 to 46.} The labels of the payments are $11,21,31$ on both sides. So only the labels $22,32,33$ can occur at the starts and at the ends of the paths, and at most one of these six is missing. If one is missing, we may assume by reflection that it is a start label. This is possible because the two lists are equal. The formulas $41$, $42$ and $43$ say that the start label $22$, $32$ and $33$, respectively, does not occur at the paths and that the other five labels do. If all six labels occur, let $s$ be the first start and $e$ the last end of the paths. By reflection we may assume $L(s)\le R(e)$ as two-digit numbers. The formulas $44$, $45$ and $46$ say that all six labels occur, that the first path starts with the label $22$, $32$ and $33$, respectively, and that a path whose last point is not smaller than the last points of all other paths has an end label that is, as a number, not smaller than this label. The last points of the paths are different, so the last statement is about the last one of them, which is $e$.

All $33$ formulas are unsatisfiable, and Proposition~\ref{sixpayments} is proved.

\subsection{Formulas 47 to 50: Proposition~\ref{fourcases}}
Here the names stand for the names of a normal system in which one of the four cases of Section~\ref{left} holds. There are $18$ names for the points of the lists $E_A,E_B,E_C$ and $18$ names for the points of $R_A,R_B,R_C$. The points in the lists are all different by Lemma~\ref{sixchosen}(i). The others may coincide with each other or with points of the lists, but not with $A,B,C$. In formula $47$ there are nine more names and in formula $48$ three more, see (9). So there are $45$, $39$, $36$ and $36$ names. The formulas $47,48,49,50$ belong to the words $111,112,122,222$.

There are variables for $\chi$ and for the equality of names, and for each view variables for its order, signs, ranks and chains. The variables for chains are about all chains of the view. The clauses say:
\begin{enumerate}
\item In each view (G1)--(G7) hold. If $i$ comes before $j$ in the view from $D$, then $\chi(D,i,j)=-$. If $i<j<k$ in a view, $[i,j,k]=\chi(i,j,k)$.
\item $X$ begins with $B$ and ends with $C$. The points of $E_B$ are in this order in $X$, those of $E_C$ in the reverse order, and all other points of the three lists are between the last point of $E_B$ and the last point of $E_C$. This holds because the pieces are disjoint and the points of $E_A$ other than $A$ are not in the openings at $B$ and $C$. The same for $T$ and $V$.
\item $H_C$ is the second or the third point of $E_B$, as given by $\delta_C$ (Lemma~\ref{sixchosen}(ii)), and all pairs before it turn positively into it in $X$. $H_B$ is low in $X$. Rotated for the other views.
\item Exactly four points of $E_B$ are low in $X$, where lowness is expressed by the signs of the triples in $E_B$, and $I_X(i,j)\le2$ for $i<j$ in $E_B$. This is Lemma~\ref{sixchosen}(i). Rotated for $C$ and $A$.
\item $R_B$, read backwards, is a cup in $V$. Its points come after $E_A$ and before $E_B$, and not before $H_A$. Its last point in $V$ is $s$. It is right-low in $V$, and $W_V(s,j)\le3$ for all $j$, by the end rules.
\item In $X$ the points of $R_B$ come after $E_B$, $s<f<g$, $[s,f,g]=-$, and $[B,j,s]=+$ for the points $j\neq B$ of $E_B$. In the formulas $47$ and $48$ all pairs in $E_B$ turn positively into $s$.
\item In $T$ we have $C<g<f<s<H_C$, $[C,g,f]=[C,f,s]=-$ and $[g,f,s]=+$. The clauses (5) to (7) are Lemma~\ref{privates}. The rotated clauses for $R_C$ and $R_A$ are also written.
\item Only in the formulas $47$ and $48$: let $\delta_C=1$. The third and the fourth point of $E_B$ are low in $X$, and all pairs of the first four points turn positively into the fifth. A name that is not one of the $18$ is equal to a point of $E_B$ or comes after $E_B$ in $X$, and the same holds in $\rV$. This is Lemma~\ref{sixchosen}(iii): the points of $E_B$ are the first six points of $X$ and of $\rV$. The rotated clauses are written for $\delta_A=1$ and $\delta_B=1$.
\item Only in the formulas $47$ and $48$: let $\delta_B=1$, and let $A,H_B,P,Q,r$ be the first five points of $E_A$. In $X$ we have $r<H_B<P<Q$, $O(r,H_B)=5$, $[r,P,Q]=+$, $O(r,P)=5$, $O(P,Q)\ge4$, and $[i,r,H_B]=[i,r,P]=-$ for $i<r$. The rotated clauses are written for $\delta_C=1$ and $\delta_A=1$. In formula $47$ in all three views, and in formula $48$ in the view $X$, there are three more names $c,d,e$. They come after $E_B$ and before $C$, $r<P<Q<c<d<e$ is a cup of $X$, and the $k$-th edge of this cup has $O\ge6-k$. This is Lemma~\ref{seconds}. The signs $[i,r,\cdot]=-$ are nonextension for the two six-cups that begin with $r,H_B$ and with $r,P$.
\end{enumerate}
In (5) the point $s$ is the end of a six-cup of $V$, so no five-cap of $V$ begins with it. In (2) and (5) we use that the points of $R_B$ come after the piece at $B$ in $Y$, and that $H_A$ comes after $D_A$ in $V$ by Lemma~\ref{pieces}. The program \texttt{corners\_tail} writes the formulas $47$ and $48$, and \texttt{corners} the formulas $49$ and $50$. In formula $49$ the additional facts for $\delta_A=1$ are not used. The four formulas are unsatisfiable. This proves Proposition~\ref{fourcases}.

\subsection{Formulas 51 to 98: Proposition~\ref{fivemoved}}
We work in the order $M$ of Section~\ref{right}, with the family $J_0$ defined there, and suppose that there is a protected run $J_0,\dots,J_5$ in $M$ with $\tau(J_5)\ge6$. The end label $11$ does not occur in $J_0$. So there are $6+5=11$ labels. On the right the labels are $21,22,31,32,33$, and a label is called lost there only if it is one of these five. Lemma~\ref{lost} and its proof hold.

\begin{lemma}\label{fivecases}
Choose six paths for $J_5$ in $M$ as in Lemma~\textup{\ref{quota}(ii)}. At most one of the eleven labels is neither the label of a payment nor a label of a path. There are $48$ possibilities for the two lists of labels of the payments. They are listed in Table~\textup{\ref{keystwo}}.
\end{lemma}
\begin{proof}
There are five payments and at least five labels at the paths, and by Lemma~\ref{lost} these ten labels are different. This is the first claim, and at most one label is lost. By Lemma~\ref{lost} no payment has the label $33$. Let $k$ be the number of payments on the left. We have seen that $1\le k\le5$. The number of lists of length $k$ on the left, without lost label and with one lost label, is
\[
\begin{array}{c|ccccc}
k&1&2&3&4&5\\\hline
\text{none lost}&1&1&2&2&2\\
\text{one lost}&1&4&4&6&0
\end{array}
\qquad
\begin{array}{c|ccccc}
l&0&1&2&3&4\\\hline
\text{none lost}&1&1&2&2&2\\
\text{one lost}&0&2&2&4&0
\end{array}
\]
and the second table gives the numbers for $l$ payments on the right. For the left side this is Table~\ref{shortlists}, for $k=1$ the lists $11$ and $21$, and for $k=5$ the lists $11,21,22,31,32$ and $11,21,31,22,32$. For the right side one removes $11$ from the lists without a lost label or with another lost label. For $l=1$ the lists are $21$ and, with a lost label, $22$ and $31$. For $l=2$ they are $21,22$ and $21,31$, and $22,31$ and $31,22$. For $l=3$ they are $21,22,31$ and $21,31,22$, and $21,22,32$, $21,31,32$, $22,31,32$ and $31,22,32$. For $l=4$ they are $21,22,31,32$ and $21,31,22,32$. With $l=5-k$ and at most one lost label in total the numbers of pairs for $k=1,\dots,5$ are
\[
2\cdot2,\quad 1\cdot6+4\cdot2,\quad 2\cdot4+4\cdot2,\quad 2\cdot3+6\cdot1,\quad 2\cdot1 ,
\]
that is, $4+14+16+12+2=48$.
\end{proof}

\begin{table}[ht]
\centering\footnotesize
\begin{tabular}{@{}rllcrll@{}}
\toprule
 & left & right & & & left & right\\
\midrule
51 & $11$ & $21,22,31,32$ &  & 75 & $11,21,31$ & $22,31$\\
52 & $11$ & $21,31,22,32$ &  & 76 & $11,21,31$ & $31,22$\\
53 & $21$ & $21,22,31,32$ &  & 77 & $11,22,31$ & $21,22$\\
54 & $21$ & $21,31,22,32$ &  & 78 & $11,22,31$ & $21,31$\\
55 & $11,21$ & $21,22,31$ &  & 79 & $11,31,22$ & $21,22$\\
56 & $11,21$ & $21,22,32$ &  & 80 & $11,31,22$ & $21,31$\\
57 & $11,21$ & $21,31,22$ &  & 81 & $21,22,31$ & $21,22$\\
58 & $11,21$ & $21,31,32$ &  & 82 & $21,22,31$ & $21,31$\\
59 & $11,21$ & $22,31,32$ &  & 83 & $21,31,22$ & $21,22$\\
60 & $11,21$ & $31,22,32$ &  & 84 & $21,31,22$ & $21,31$\\
61 & $11,22$ & $21,22,31$ &  & 85 & $11,21,22,31$ & $21$\\
62 & $11,22$ & $21,31,22$ &  & 86 & $11,21,22,31$ & $22$\\
63 & $11,31$ & $21,22,31$ &  & 87 & $11,21,22,31$ & $31$\\
64 & $11,31$ & $21,31,22$ &  & 88 & $11,21,22,32$ & $21$\\
65 & $21,22$ & $21,22,31$ &  & 89 & $11,21,31,22$ & $21$\\
66 & $21,22$ & $21,31,22$ &  & 90 & $11,21,31,22$ & $22$\\
67 & $21,31$ & $21,22,31$ &  & 91 & $11,21,31,22$ & $31$\\
68 & $21,31$ & $21,31,22$ &  & 92 & $11,21,31,32$ & $21$\\
69 & $11,21,22$ & $21,22$ &  & 93 & $11,22,31,32$ & $21$\\
70 & $11,21,22$ & $21,31$ &  & 94 & $11,31,22,32$ & $21$\\
71 & $11,21,22$ & $22,31$ &  & 95 & $21,22,31,32$ & $21$\\
72 & $11,21,22$ & $31,22$ &  & 96 & $21,31,22,32$ & $21$\\
73 & $11,21,31$ & $21,22$ &  & 97 & $11,21,22,31,32$ & --\\
74 & $11,21,31$ & $21,31$ &  & 98 & $11,21,31,22,32$ & --\\
\bottomrule
\end{tabular}
\medskip
\caption{The payments in the formulas 51 to 98.}\label{keystwo}
\end{table}

\emph{The names.} There are $49$ names: the five payments, the points of the six paths, and $B,b,w,p,H$ and $a,u,P$. By Lemma~\ref{movedfacts} none of them is a crossed point, and $A$ is not one of them. So $Y$ and $M$ agree on the named points. A six-cup of $M$ whose points are named is a six-cup of $Y$ that avoids $A$, and if its labels in $M$ are positive, it is in $J_0$. This is \eqref{closedp}. Ranks and labels are those of $M$, and only the variables for chains of named points are restricted. In contrast to the formulas $14$ to $46$ we do not use the reflection, because the two sides are different.

\emph{The clauses.} The program \texttt{moved} writes the clauses (1) to (6) of the formulas $14$ to $46$ without the names $w_1,w_2$ and $w_1',w_2'$ and with the lists of Table~\ref{keystwo}. Clause (6) is written here for all payments. On the right the label $11$ is forbidden at the payments and at the paths, and the last statement in (2) is written for the $11$ labels. By Lemma~\ref{movedchord} the families $J_0,\dots,J_4$ lie below their chords in $M$, so the proof of Lemma~\ref{paymentclauses} applies. In the formulas $97$ and $98$ there is no payment on the right. There the clauses (4) and (5) are left out, and on the right there is nothing to say for (3) and (6). The additional clauses are these. The labels, ranks and heights are those of $M$.
\begin{enumerate}
\item[(8)] $B<b<w<p<H$, and $p$ comes before the first payment $s_1$ on the left. $s_1<H$ does not hold. In $\rev M$ we have $a<u<P$, and $P$ comes before the first payment on the right or, if there is none, before all last points of paths. This is Lemma~\ref{movedfacts}(i) to (iii).
\item[(9)] $[B,b,w]=-$, and $h(B)=0$, $h(b)=1$, $h(w)=2$, and the three points are low. $B$ and $b$ are starts, so $\pi'(\cdot;5,1)$ holds for them, and $W(i,b)\ge2$ for $i<b$, by nonextension. Dually, $a,u,P$ are ends of six-cups in $M$, hence starts of six-cups in $\rev M$. For $w$ no clause of the last kind is written, because $w$ is not a start. This is Lemma~\ref{movedfacts}(i).
\item[(10)] $L(p)=L(H)=11$. All pairs of the points $B,b,w$ turn positively into $p$, and all pairs of the points $B,b,w,p$ turn positively into $H$. This is Lemma~\ref{movedfacts}(ii).
\item[(11)] For every name $i>H$: $A(i)\ge2$, or $\pi(i;4,1)$ and $I(p,i)\ge3$. This is Lemma~\ref{movedlabels}(iv), because a named point after $H$ in $M$ comes after $H$ in $Y$.
\item[(12)] For every name $i$ with $H<i<P$: $g(i)\ge2$, and if $R(i)=21$, then the pair $a,u$ turns negatively and the pairs $a,P$ and $u,P$ turn positively into $i$ in $\rev M$. This is Lemma~\ref{movedfacts}(iv).
\end{enumerate}
The $48$ formulas are unsatisfiable, and Proposition~\ref{fivemoved} is proved.

\subsection{The files}
Table~\ref{ledgerone} lists the formulas with the parameters of the programs, and Table~\ref{ledgertwo} the length of the certificates and the SHA-256 of the formulas. Together they have $1{,}567{,}175{,}268$ clauses, and the certificates have $2{,}813{,}520$ steps.

{\footnotesize
\begin{longtable}{@{}rlllrr@{}}
\caption{The $98$ formulas.}\label{ledgerone}\\
\toprule
& used for & program and parameters & names & variables & clauses\\
\midrule
\endfirsthead
\toprule
& used for & program and parameters & names & variables & clauses\\
\midrule
\endhead
\bottomrule
\endfoot
1 & Prop.~\ref{twosides} & \texttt{sides 61 1} & 43 & 150{,}608 & 13{,}027{,}175\\
2 & Prop.~\ref{twosides} & \texttt{sides 52 1} & 43 & 124{,}365 & 8{,}914{,}731\\
3 & Prop.~\ref{twosides} & \texttt{sides 43 1} & 43 & 111{,}344 & 6{,}956{,}371\\
4 & Prop.~\ref{oneside} & \texttt{one\_side 11} & 29 & 26{,}557 & 734{,}184\\
5 & Prop.~\ref{middle} & \texttt{cycle 555 55 6 3} & 40 & 73{,}373 & 2{,}974{,}962\\
6 & Prop.~\ref{middle} & \texttt{cycle30 755 55 6 3} & 40 & 74{,}981 & 3{,}108{,}025\\
7 & Prop.~\ref{obstruction} & \texttt{obstruct 6 2} & 44 & 137{,}269 & 9{,}314{,}891\\
8 & Prop.~\ref{closedside} & \texttt{closed 1 5 1} & 42 & 130{,}058 & 9{,}020{,}518\\
9 & Prop.~\ref{closedside} & \texttt{closed\_extra 2 4 7} & 45 & 148{,}530 & 10{,}339{,}183\\
10 & Prop.~\ref{closedside} & \texttt{closed 3 3 1} & 42 & 97{,}608 & 4{,}952{,}389\\
11 & Prop.~\ref{closedside} & \texttt{closed 4 2 1} & 42 & 96{,}608 & 4{,}838{,}325\\
12 & Prop.~\ref{closedside} & \texttt{closed 5 1 1} & 42 & 105{,}758 & 5{,}945{,}228\\
13 & Prop.~\ref{removable} & \texttt{removable 336194 1} & 45 & 224{,}007 & 24{,}954{,}280\\
14 & Prop.~\ref{sixpayments} & \texttt{single 15 414} & 46 & 170{,}345 & 14{,}594{,}074\\
15 & Prop.~\ref{sixpayments} & \texttt{pay\_protected 112 1438} & 46 & 170{,}363 & 14{,}592{,}635\\
16 & Prop.~\ref{sixpayments} & \texttt{pay 113 1438} & 46 & 170{,}363 & 14{,}591{,}380\\
17 & Prop.~\ref{sixpayments} & \texttt{pay\_protected 114 1438} & 46 & 170{,}363 & 14{,}592{,}635\\
18 & Prop.~\ref{sixpayments} & \texttt{pay 115 1438} & 46 & 170{,}363 & 14{,}591{,}380\\
19 & Prop.~\ref{sixpayments} & \texttt{pay 116 1438} & 46 & 170{,}363 & 14{,}591{,}380\\
20 & Prop.~\ref{sixpayments} & \texttt{pay 117 1438} & 46 & 170{,}363 & 14{,}591{,}380\\
21 & Prop.~\ref{sixpayments} & \texttt{pay 118 1438} & 46 & 170{,}363 & 14{,}591{,}380\\
22 & Prop.~\ref{sixpayments} & \texttt{pay 119 1438} & 46 & 170{,}363 & 14{,}591{,}380\\
23 & Prop.~\ref{sixpayments} & \texttt{pay 212 1438} & 46 & 170{,}363 & 14{,}591{,}380\\
24 & Prop.~\ref{sixpayments} & \texttt{pay 214 1438} & 46 & 170{,}363 & 14{,}591{,}380\\
25 & Prop.~\ref{sixpayments} & \texttt{pay 312 1438} & 46 & 170{,}363 & 14{,}591{,}380\\
26 & Prop.~\ref{sixpayments} & \texttt{pay 314 1438} & 46 & 170{,}363 & 14{,}591{,}380\\
27 & Prop.~\ref{sixpayments} & \texttt{pay 412 1438} & 46 & 170{,}363 & 14{,}591{,}380\\
28 & Prop.~\ref{sixpayments} & \texttt{pay 414 1438} & 46 & 170{,}363 & 14{,}591{,}380\\
29 & Prop.~\ref{sixpayments} & \texttt{pay 512 1438} & 46 & 170{,}363 & 14{,}591{,}380\\
30 & Prop.~\ref{sixpayments} & \texttt{pay 514 1438} & 46 & 170{,}363 & 14{,}591{,}380\\
31 & Prop.~\ref{sixpayments} & \texttt{pay 606 1438} & 46 & 170{,}369 & 14{,}588{,}680\\
32 & Prop.~\ref{sixpayments} & \texttt{pay\_protected 607 1438} & 46 & 170{,}369 & 14{,}589{,}940\\
33 & Prop.~\ref{sixpayments} & \texttt{pay 608 1438} & 46 & 170{,}369 & 14{,}588{,}680\\
34 & Prop.~\ref{sixpayments} & \texttt{pay 609 1438} & 46 & 170{,}369 & 14{,}588{,}680\\
35 & Prop.~\ref{sixpayments} & \texttt{pay 610 1438} & 46 & 170{,}369 & 14{,}588{,}680\\
36 & Prop.~\ref{sixpayments} & \texttt{pay 611 1438} & 46 & 170{,}369 & 14{,}588{,}680\\
37 & Prop.~\ref{sixpayments} & \texttt{pay 708 1438} & 46 & 170{,}369 & 14{,}588{,}680\\
38 & Prop.~\ref{sixpayments} & \texttt{pay 709 1438} & 46 & 170{,}369 & 14{,}588{,}680\\
39 & Prop.~\ref{sixpayments} & \texttt{pay 710 1438} & 46 & 170{,}369 & 14{,}588{,}680\\
40 & Prop.~\ref{sixpayments} & \texttt{pay 711 1438} & 46 & 170{,}369 & 14{,}588{,}680\\
41 & Prop.~\ref{sixpayments} & \texttt{pay\_missing 707 22} & 46 & 170{,}369 & 14{,}589{,}959\\
42 & Prop.~\ref{sixpayments} & \texttt{pay\_missing 707 32} & 46 & 170{,}369 & 14{,}589{,}959\\
43 & Prop.~\ref{sixpayments} & \texttt{pay\_missing33 707 33} & 46 & 170{,}369 & 14{,}589{,}959\\
44 & Prop.~\ref{sixpayments} & \texttt{pay\_first 707 22} & 46 & 170{,}375 & 14{,}590{,}003\\
45 & Prop.~\ref{sixpayments} & \texttt{pay\_first 707 32} & 46 & 170{,}375 & 14{,}590{,}015\\
46 & Prop.~\ref{sixpayments} & \texttt{pay\_first 707 33} & 46 & 170{,}375 & 14{,}590{,}021\\
47 & Prop.~\ref{fourcases} & \texttt{corners\_tail 111 33} & 45 & 559{,}330 & 55{,}082{,}380\\
48 & Prop.~\ref{fourcases} & \texttt{corners\_tail 112 13} & 39 & 334{,}577 & 26{,}489{,}253\\
49 & Prop.~\ref{fourcases} & \texttt{corners 122 0} & 36 & 252{,}814 & 17{,}868{,}042\\
50 & Prop.~\ref{fourcases} & \texttt{corners 222 0} & 36 & 252{,}814 & 17{,}868{,}049\\
51 & Prop.~\ref{fivemoved} & \texttt{moved 1 1422} & 49 & 199{,}743 & 17{,}990{,}972\\
52 & Prop.~\ref{fivemoved} & \texttt{moved 4 1422} & 49 & 199{,}743 & 17{,}990{,}972\\
53 & Prop.~\ref{fivemoved} & \texttt{moved 9 1422} & 49 & 199{,}743 & 17{,}990{,}972\\
54 & Prop.~\ref{fivemoved} & \texttt{moved 10 1422} & 49 & 199{,}743 & 17{,}990{,}972\\
55 & Prop.~\ref{fivemoved} & \texttt{moved 11 1422} & 49 & 199{,}749 & 17{,}988{,}257\\
56 & Prop.~\ref{fivemoved} & \texttt{moved 12 1422} & 49 & 199{,}749 & 17{,}988{,}257\\
57 & Prop.~\ref{fivemoved} & \texttt{moved 13 1422} & 49 & 199{,}749 & 17{,}988{,}257\\
58 & Prop.~\ref{fivemoved} & \texttt{moved 14 1422} & 49 & 199{,}749 & 17{,}988{,}257\\
59 & Prop.~\ref{fivemoved} & \texttt{moved 15 1422} & 49 & 199{,}749 & 17{,}988{,}257\\
60 & Prop.~\ref{fivemoved} & \texttt{moved 16 1422} & 49 & 199{,}749 & 17{,}988{,}257\\
61 & Prop.~\ref{fivemoved} & \texttt{moved 17 1422} & 49 & 199{,}749 & 17{,}988{,}257\\
62 & Prop.~\ref{fivemoved} & \texttt{moved 18 1422} & 49 & 199{,}749 & 17{,}988{,}257\\
63 & Prop.~\ref{fivemoved} & \texttt{moved 19 1422} & 49 & 199{,}749 & 17{,}988{,}257\\
64 & Prop.~\ref{fivemoved} & \texttt{moved 20 1422} & 49 & 199{,}749 & 17{,}988{,}257\\
65 & Prop.~\ref{fivemoved} & \texttt{moved 21 1422} & 49 & 199{,}749 & 17{,}988{,}257\\
66 & Prop.~\ref{fivemoved} & \texttt{moved 22 1422} & 49 & 199{,}749 & 17{,}988{,}257\\
67 & Prop.~\ref{fivemoved} & \texttt{moved 23 1422} & 49 & 199{,}749 & 17{,}988{,}257\\
68 & Prop.~\ref{fivemoved} & \texttt{moved 24 1422} & 49 & 199{,}749 & 17{,}988{,}257\\
69 & Prop.~\ref{fivemoved} & \texttt{moved 25 1422} & 49 & 199{,}743 & 17{,}985{,}532\\
70 & Prop.~\ref{fivemoved} & \texttt{moved 26 1422} & 49 & 199{,}743 & 17{,}985{,}532\\
71 & Prop.~\ref{fivemoved} & \texttt{moved 27 1422} & 49 & 199{,}743 & 17{,}985{,}532\\
72 & Prop.~\ref{fivemoved} & \texttt{moved 28 1422} & 49 & 199{,}743 & 17{,}985{,}532\\
73 & Prop.~\ref{fivemoved} & \texttt{moved 29 1422} & 49 & 199{,}743 & 17{,}985{,}532\\
74 & Prop.~\ref{fivemoved} & \texttt{moved 30 1422} & 49 & 199{,}743 & 17{,}985{,}532\\
75 & Prop.~\ref{fivemoved} & \texttt{moved 31 1422} & 49 & 199{,}743 & 17{,}985{,}532\\
76 & Prop.~\ref{fivemoved} & \texttt{moved 32 1422} & 49 & 199{,}743 & 17{,}985{,}532\\
77 & Prop.~\ref{fivemoved} & \texttt{moved 33 1422} & 49 & 199{,}743 & 17{,}985{,}532\\
78 & Prop.~\ref{fivemoved} & \texttt{moved 34 1422} & 49 & 199{,}743 & 17{,}985{,}532\\
79 & Prop.~\ref{fivemoved} & \texttt{moved 35 1422} & 49 & 199{,}743 & 17{,}985{,}532\\
80 & Prop.~\ref{fivemoved} & \texttt{moved 36 1422} & 49 & 199{,}743 & 17{,}985{,}532\\
81 & Prop.~\ref{fivemoved} & \texttt{moved 37 1422} & 49 & 199{,}743 & 17{,}985{,}532\\
82 & Prop.~\ref{fivemoved} & \texttt{moved 38 1422} & 49 & 199{,}743 & 17{,}985{,}532\\
83 & Prop.~\ref{fivemoved} & \texttt{moved 39 1422} & 49 & 199{,}743 & 17{,}985{,}532\\
84 & Prop.~\ref{fivemoved} & \texttt{moved 40 1422} & 49 & 199{,}743 & 17{,}985{,}532\\
85 & Prop.~\ref{fivemoved} & \texttt{moved 41 1422} & 49 & 199{,}725 & 17{,}982{,}797\\
86 & Prop.~\ref{fivemoved} & \texttt{moved 42 1422} & 49 & 199{,}725 & 17{,}982{,}797\\
87 & Prop.~\ref{fivemoved} & \texttt{moved 43 1422} & 49 & 199{,}725 & 17{,}982{,}797\\
88 & Prop.~\ref{fivemoved} & \texttt{moved 44 1422} & 49 & 199{,}725 & 17{,}982{,}797\\
89 & Prop.~\ref{fivemoved} & \texttt{moved 45 1422} & 49 & 199{,}725 & 17{,}982{,}797\\
90 & Prop.~\ref{fivemoved} & \texttt{moved 46 1422} & 49 & 199{,}725 & 17{,}982{,}797\\
91 & Prop.~\ref{fivemoved} & \texttt{moved 47 1422} & 49 & 199{,}725 & 17{,}982{,}797\\
92 & Prop.~\ref{fivemoved} & \texttt{moved 48 1422} & 49 & 199{,}725 & 17{,}982{,}797\\
93 & Prop.~\ref{fivemoved} & \texttt{moved 49 1422} & 49 & 199{,}725 & 17{,}982{,}797\\
94 & Prop.~\ref{fivemoved} & \texttt{moved 50 1422} & 49 & 199{,}725 & 17{,}982{,}797\\
95 & Prop.~\ref{fivemoved} & \texttt{moved 51 1422} & 49 & 199{,}725 & 17{,}982{,}797\\
96 & Prop.~\ref{fivemoved} & \texttt{moved 52 1422} & 49 & 199{,}725 & 17{,}982{,}797\\
97 & Prop.~\ref{fivemoved} & \texttt{moved 53 1422} & 49 & 197{,}899 & 17{,}969{,}540\\
98 & Prop.~\ref{fivemoved} & \texttt{moved 56 1422} & 49 & 197{,}899 & 17{,}969{,}540\\
\end{longtable}

\begin{longtable}{@{}rrl@{}}
\caption{Certificates and hash values. The steps are those of the part of a certificate that is needed.}\label{ledgertwo}\\
\toprule
& steps & SHA-256 of the formula\\
\midrule
\endfirsthead
\toprule
& steps & SHA-256 of the formula\\
\midrule
\endhead
\bottomrule
\endfoot
1 & 11{,}338 & \hash{92424b35726ec1e4017826abf665c2a323e25c7fa615855879fe01ace60f841e}\\
2 & 15{,}873 & \hash{159fd428b0978cefa4c80d1783ce487d53d0518d6272979672dcf36cd51c0391}\\
3 & 6{,}299 & \hash{7b113acaa90b4c454a5907049123b48cda340a9da7a556afe74e73b1b80d45bd}\\
4 & 9{,}555 & \hash{61edaec38e6f5c7b0d6abf4ac07df5083ebe3cebd8592f5f90989d5edfa3f586}\\
5 & 35{,}371 & \hash{aae7d03fe6671ee3e5c38e20a3a38cfce12858bdf176171be68ed4018ba19cf3}\\
6 & 34{,}675 & \hash{c75c01defb04020be1bea47e99d3c34a273c474aa0d37b5147f3b6b025a8484d}\\
7 & 56{,}427 & \hash{62cf64a5211e09227999a937dc52330b010ccd1ed91031c4316144502b82ed16}\\
8 & 15{,}002 & \hash{a0a80cc4b794027f83738c8cf148e11e432e72a03b9fcafdeaea8dfd39e55c18}\\
9 & 68{,}781 & \hash{7b337e0bcd8b048911264f9b3b0a82d0010b0721c88166660b78b1b5e15226b3}\\
10 & 8{,}932 & \hash{60721d82a020d76daeb92442c4353ab572a1cab19e2ddb4ba997d20a8fb94174}\\
11 & 5{,}925 & \hash{91d21ce84e5633cb4a1bcfc6f96425f73dcd99765fae78b0db93418eb6575680}\\
12 & 7{,}289 & \hash{d40e3678f0e69cf5f96743f6cb20834d1bcb2b4991d36070f56d8b8838f9d713}\\
13 & 17{,}840 & \hash{3f90affd9b88447a2d353d1f7c0368381382a58ae6092531b46690aa3bbae5f3}\\
14 & 16{,}761 & \hash{121ed4f04acecad0a65a636d2c928cb8cdc84e8e43acb61d43748b2f58b10b36}\\
15 & 62{,}540 & \hash{e490dad3548c3a708c07a272acacb4b8167b04c911c657ac3cbbdcb515bdfe50}\\
16 & 8{,}411 & \hash{0cb27d91d69ec5cb75fa2e18dc0d9224140783d50cecc704fc86f4a14daa56e1}\\
17 & 80{,}778 & \hash{eb8e0006f2937aab16a1eea5472d3d44c260df6ad1de581b669bd867d9c3fedf}\\
18 & 8{,}977 & \hash{843f182da86a45fbf9fd8d7a6b6b4d80aa9c76f98286f6f4e0431fc2f548cf5d}\\
19 & 12{,}248 & \hash{510b1ed6f031ea492769a7fbe6f7faf01bab39306dca25c8d075289b24f39848}\\
20 & 8{,}795 & \hash{b0673f8735a8be665b0cfdcecddd35f564c9853c3d94f4996f204e11d90b553c}\\
21 & 10{,}380 & \hash{b51d125e7779c54dd4eabb66e4c851e40685ebeb06e227af1daf5e484db549c5}\\
22 & 10{,}641 & \hash{d99766f511261170885ac73b3ff384c46b74cb2e24cd415e1c1602846f99486a}\\
23 & 15{,}149 & \hash{b9323e1826fa7a6e72c9c555f1f562008b813c27f09362042409476dade870e3}\\
24 & 18{,}401 & \hash{a8041289accc24e1e09c3ecadf0da898301b2f99aa367b54ba9e41fd74404ae0}\\
25 & 57{,}526 & \hash{003fae08c4f8e9e2794f43ae36202ed7ae5b3d56f8e68ff2c933976c46546968}\\
26 & 64{,}104 & \hash{17bab7869c27a23cb38f3e0ad283298495b61ac4012fd0f9b40350ae619dc007}\\
27 & 22{,}248 & \hash{c63e7b59d0fcf7fdd884d40e73df5d4dcdc5e2fad1a543a22f24ed90a0c05c5a}\\
28 & 18{,}179 & \hash{4d53b906ec815c2d4f8340a1d24595a55853643f92c882a430a3cd101971b2a7}\\
29 & 54{,}995 & \hash{62825db5fd516cac2e32be6c4c01ddf12d0207cfe7d06da1f1d79a55a78df727}\\
30 & 61{,}397 & \hash{378dd7c4883565aa15ab221c0a1606c49018036b604e021b124ce550a42d2c32}\\
31 & 37{,}240 & \hash{1fa0b1aa26b7cc44575f2e9d71ac359b36b919bf8ed80caf361cf922f22d00e6}\\
32 & 80{,}217 & \hash{6276a53f159d0ed2335ad0db25da81a9107416433cb23873e1f88b16fb28cb54}\\
33 & 23{,}465 & \hash{252443b46566737f1642a8aa0cf5fb9223b299e416e4352f60de04a4412824ef}\\
34 & 18{,}564 & \hash{d7630cdecc71dc70db1c8eb65133ea998dbf7ebddd993b2d86d81a73adf84059}\\
35 & 20{,}496 & \hash{e07bf1e595b27ff382cf5e40b7c09756b8f7d946394b3a1dd3194733f07eaace}\\
36 & 21{,}250 & \hash{f3684cb5cec1f3975fd80c9a483a5f6b2943a6682eaa88e6ff98cb430a778d3d}\\
37 & 64{,}800 & \hash{ef64e4297a93075d83b2e0b6fb964939c8b64711edf8c9eb18e0d5459f514ce6}\\
38 & 58{,}567 & \hash{8cebf54b12f596fee6e48435674c8f325bdb7e77b442ed268e04746739692fde}\\
39 & 58{,}809 & \hash{3bf6af8060773d91ddcf5bded75ca3c510ab6e8493b968a4593ecbd46347a812}\\
40 & 60{,}482 & \hash{49aa1e959fb642b8b094fbb0a47836201d5884048deca6ea64620bf5d9d61886}\\
41 & 43{,}060 & \hash{a613e7d8712059d3ba55eec6f5cbd2ebc8572572e1a904656dcc0021be3813b8}\\
42 & 61{,}861 & \hash{0fc8ebc2723375ef982886967ae27f273ccd23a984e4c4a5e18c25b8ae1f0ee6}\\
43 & 43{,}093 & \hash{f12c185fed28f72c3b5f9fdabf70226689c4e63fab35b97bec44a3eb13eeed02}\\
44 & 139{,}398 & \hash{31fa97c3f605f5b47e613ff5232e578a560878ace15574251cbe5a35e1e28f00}\\
45 & 53{,}597 & \hash{e7e828d3fd0b626499c3525fff1655abd4c998de4ae5bc3403bb8886ece1e415}\\
46 & 25{,}754 & \hash{71b26d287de889d72aea3062dc1c2b3094a83ff5c770fc9729623b17b15d665f}\\
47 & 1{,}816 & \hash{38fba1e113aeb537cca23656ec6ccc3473cde5e7a481a2f11dc3d7d303a21c3d}\\
48 & 146 & \hash{6c25b328327f8abc7f03cf7d842a157a35a905b3a6e355ab57bc54164f7c794f}\\
49 & 3{,}840 & \hash{e5f1a5c80d42f631d7f5b440d2e5a7293983057c8ae172b134f1bfbca1223d06}\\
50 & 3{,}029 & \hash{2df4204e3c7a09bd244d17f2c3af3b63fd2888fe7263a8cc93e8283e4b37be6b}\\
51 & 6{,}988 & \hash{f288f13f51677d7bb5038305cb8af9b158d87d12e1a398c1f5db52c7c5188615}\\
52 & 8{,}792 & \hash{28254da5537854a7bae3aecf783c73cba8ab329e600b4aa636a9950774bb1680}\\
53 & 7{,}707 & \hash{daee2291bc9e66a76c66b9bbc30096a59ff0a416c4416378394b56074ad768fc}\\
54 & 6{,}480 & \hash{b76f6ad8975eda44672bcd70efd76cb1d2222c1190c2b01a8d2c8cf46acb5788}\\
55 & 51{,}800 & \hash{d272c34d9c2c121b7960975966de96cc252831fc65032592656117a6e2dc25cd}\\
56 & 6{,}379 & \hash{07718161736097eda5e77385222f2ed176db2264c750a79b3df0c9404dfdaee3}\\
57 & 52{,}410 & \hash{2fa19b85ad860428a3645f11e1f91f496d0ef60c3403c503f04cc75816638148}\\
58 & 6{,}887 & \hash{b48fa2260405ebb95ce0810e9a274981c482fc3416ddc300196c28bd9daad0ca}\\
59 & 6{,}679 & \hash{86992892835569f9772ed1bcb325369c4d6b4de99b9d311df9684990792e43e1}\\
60 & 8{,}103 & \hash{f85ea760325b228ec3e530f73f528186780a04742740a473e2ed3800ac56ee9c}\\
61 & 10{,}529 & \hash{4594ede868deb00f61afe7b51d6fbc2af0b138684394f0f871fcc58b065eac3a}\\
62 & 13{,}221 & \hash{2177fab0c75860a4139e35ebae68ee5601acaf14c143c6b0146f0ce0b040ab39}\\
63 & 35{,}000 & \hash{708d7001630deda646a00cbb9f6301c5f099b0117930a4005049030ba7e84b5a}\\
64 & 42{,}262 & \hash{62de66121904790f00eb8dbffa5501221f17652beedb3054e1469a5e225aed2c}\\
65 & 13{,}413 & \hash{ecd1158b7b4812cbb6c1b08f70648030340c552bf98d2a516e082a3d767af57e}\\
66 & 14{,}409 & \hash{5b07f56e25c954cf6eea2c7f9ea59ce464f0d4468980ce2713c82b58784220be}\\
67 & 38{,}993 & \hash{3dc186e6108578a52c398d1feff2d9003a5297dd3f4b5d3fac88e070c6c2749b}\\
68 & 34{,}703 & \hash{9f891cf0473d39e1ee311bda724ad8f046f1323f355675a0e0464a3f9563b51f}\\
69 & 22{,}119 & \hash{eb1bfba26e8fa25e9e97e3a88391f373a3ee996a9e62f628bdd1f45835babc1b}\\
70 & 64{,}337 & \hash{0892fbcafd4de3dd0f5673a448ba48b6fb28022daceba31bcdd9ff15338453ad}\\
71 & 11{,}063 & \hash{2d2babd32581990454857c939ea1b973dbeb3ecae82967167d2bd905bff7e3c9}\\
72 & 9{,}434 & \hash{9dfa6bc1b0c8618c6e00412156cbd031b3f3c942b8c5ad605ab33214838f8e8a}\\
73 & 41{,}622 & \hash{ca64bfd75b396246445b7d94a0dabcba2c96ec73c9830e3ec1ae44317700cdd7}\\
74 & 81{,}101 & \hash{0f519518b931ed9167514e0df17adeba11886ee77b35ae21b9752aa8bcaa02e8}\\
75 & 27{,}643 & \hash{a30c65a4153db0f897f8827eb7f47f9d12d16854389b59ca45bcdc03db508e25}\\
76 & 28{,}910 & \hash{97d622c100dc2086374370060cb2aff0455a745a9244ef0e46dd3c0366ddb79a}\\
77 & 11{,}778 & \hash{f0fa14e1be5ea3621f832efbe143c55295d4542a5b497897de446406f8da46f0}\\
78 & 45{,}021 & \hash{129d00c601b190c3c95ebc2bca1cf865d4c7413636d623b55191898eb5c45b74}\\
79 & 12{,}248 & \hash{1ed0f50eb9702ff8145ecbbeaee6067ac145126e213c392f027854659e7f0240}\\
80 & 44{,}936 & \hash{1a6826396a936f753e9b930cf803bf2a56ec92cec1ec64ac80200d89d0c49481}\\
81 & 11{,}404 & \hash{0b1a75b459cd83dde0852283546f2bb3fff8ffeef309e983ba7ee4dae8712d4f}\\
82 & 39{,}503 & \hash{0e7d83a96889da87e9a9c914dbf9edf6d286f899ff8cd0cd802024cb68fa051b}\\
83 & 13{,}033 & \hash{759ee1f7ba8428f43770a00edddd4f32b3aa8c45c476e3cd8e350c8fd5661925}\\
84 & 43{,}860 & \hash{139ccf094dc161ebaf3765d6dc7d7e24e590674248559ed3a4431f737551cef4}\\
85 & 53{,}231 & \hash{f109babde91d9870999d4cfdfd541816ef76b492efc6ded29b38df9d2f63fbf8}\\
86 & 14{,}485 & \hash{ce91c891254e33ee6a257337adaec74000cc64e36ba1d19143c41977a9ef9724}\\
87 & 31{,}084 & \hash{4572733d114f635f3145183f6781ca4e828fec4bfa936c36d07355ed516682c9}\\
88 & 10{,}284 & \hash{e4fd283732220f48ce292e51cb0f2cf62d5cc0551a117060f2ac0778b16b66de}\\
89 & 58{,}921 & \hash{19ae34e65966f98894fab332a32da196d1a10e6a2e6f531af29ebb70d2edf8f3}\\
90 & 11{,}714 & \hash{864bc80708b7b9b5389858f0a6f1fb46fbe71c5ef48529b0190e8bb24cd42a09}\\
91 & 44{,}465 & \hash{aea786007936a273b884f8156408bb5d713b939613bd9fdbfcfc7ec9eb3490ed}\\
92 & 9{,}974 & \hash{39d66ef2c28a726e48eb918ee24c24ad7d8f62087de202426538a68803cbd3e1}\\
93 & 11{,}319 & \hash{39cd36552f93c3128b476b7596a494dffa98082af6eba05904b78f3d7016d779}\\
94 & 8{,}365 & \hash{d5f4e9d0f79f33f320eba400ea295fabfd4731dfe3e7e8fd4e905b305abab8dc}\\
95 & 11{,}681 & \hash{2781ce7184c0496f04dfaf902b443bffdbc8c716d703bf81226af141d3610c8f}\\
96 & 11{,}133 & \hash{8925652f1a11f748a2103104024eb1a16c3e981972bf4ddf17138ea482f23725}\\
97 & 9{,}740 & \hash{4ed26d5ef5717785488696fc9af25030c19a5822eb65e0c7f20dda5a2ac397f2}\\
98 & 10{,}036 & \hash{6be39d027d4eeb76eddd68575407a961d1bc3f0310eef57193b39144837d9eeb}\\
\end{longtable}}

CaDiCaL~3.1.1 \cite{Cad} found the formulas unsatisfiable. Its certificates were cut down to the part that is needed, and two replay programs accepted these. For this text all $98$ formulas were written again with the same generating programs, and their hash values agree with Table~\ref{ledgertwo}. All $98$ formulas were also solved and replayed a second time by an AI system of the same author and a third time by AI systems of another author, with the same generating programs. Such a run shows that the files are unsatisfiable. It does not show that the programs write what this section says.

\subsection{Independent encodings}\label{encodings}
Some formulas were encoded a second time from a description in words, without use of the programs above.
\begin{itemize}
\item \emph{Formulas 1 to 13}, by an AI system of James Robert Brisbourne. All are unsatisfiable, and the certificates were replayed. With ten pairs in place of eleven, formula $4$ becomes satisfiable, and so do the formulas $5$ and $6$ with one path less on the right, formula $7$ with four paths and formula $9$ without the three additional names. Formula $13$ is unsatisfiable in this encoding already with six paths, and satisfiable with five.
\item \emph{Formulas 1 to 4}, by AI systems of Wilhelm Klopp. For Proposition~\ref{twosides} and for the bound on the cost in Proposition~\ref{oneside} they wrote formulas of their own, without the group on four paths. They proved in Lean that a signed order that violates one of the two bounds gives a satisfying assignment of one of the corresponding formulas. So both bounds hold if the formulas are unsatisfiable. The one for Proposition~\ref{oneside} gives the bound $6$ in place of $10$, but it says nothing on fifth and sixth points of six-cups.
\item \emph{Formulas 47 to 50}, by an AI system of Leo Ubbiali. All four are unsatisfiable. They were reduced to $10{,}466$, $69$, $158$ and $336$ clauses, and the certificates were replayed. This encoding does not use the statement in clause (8) on names outside the lists. Without the six-cups $R_A,R_B,R_C$ formula $47$ is satisfiable. The facts on these six-cups and on the six points at each corner were taken from a text and not checked in this encoding.
\item \emph{Formulas 51 to 98}, by AI systems of Wilhelm Klopp, written from the description in words. All $48$ are unsatisfiable, and the certificates were replayed. All $48$ encodings exclude paid and lower labels at the ends of the paths in the same role. The additional clauses (4) and (5) use only equal labels in $46$ of them. In the formulas $70$ and $74$ they include lower labels as well.
\item \emph{Formulas 14 to 46}, by an AI system of James Robert Brisbourne, written from the description in words. All $33$ are unsatisfiable, and the certificates were replayed. The same clauses, with one path in place of six and with two or three payments, hold in $456$ runs of payments that were read off from sets of points. The clause on the twelve labels was not used in them. These examples would not detect a wrong clause on protected payments or on the chord. For these clauses there are only the proofs in this section and their readers.
\end{itemize}
The formulas $51$ to $98$ and $14$ to $46$ are the ones that are new in this text and carry the largest part of the case division. The lists in Lemmas~\ref{sixcases} and~\ref{fivecases} were enumerated by several programs that were written independently of each other, with the same result.

\section{Remarks on the proof}\label{remarks}

\subsection*{Where there is no slack}
Two bounds are used in orders that need not come from points: $18\le\tau(Q)$ from \eqref{eighteen}, that is, from the bound $b$, and $\tau(F)\le N(F)+1$ from Theorem~\ref{family}. Table~\ref{slack} lists the main places where the count has no slack. In these places the step fails if one of the bounds used there is worse by $1$.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}p{.33\textwidth}p{.39\textwidth}l@{}}
\toprule
place & count & uses\\
\midrule
all views, \eqref{eighteen} & $(b+18)-b=18$ & $b$\\
Proposition~\ref{terminates} & $6-3=3$ and $5-3=2$ paths & formulas 5, 6\\
Proposition~\ref{chordseven} & $l+r=6$, one more hit on a closed side & formulas 1--3, 8--12\\
Lemma~\ref{obstructed}(ii) & seven starts against six labels & cost $\ge7$\\
Proposition~\ref{eleven} & cost $12,11,10,9,8,7$ before the six payments & formulas 14--46\\
Lemma~\ref{sixcases} & $6+5=11$ of $12$ labels & $N+1$\\
Lemma~\ref{release} & $t+(k-1)+(6-t)=k+5\le11$ & Prop.~\ref{eleven}\\
Lemmas~\ref{leftside}, \ref{rightside} & $18-6-1=11>10$ & $b$, formula 4\\
Proposition~\ref{fourlong} & $m+(4-m)+2+11=17$ & both\\
Lemma~\ref{present} & $11-(16-m)=m-5$, $11+8-2=17$, $1+10=11$ & both\\
Lemma~\ref{fullypaid} & $11+7=18$ & both\\
Section~\ref{marks}, payments & $10-3=7$ before the fourth payment & both\\
Proposition~\ref{onerequest} & $10+8+c-c=18$ & both\\
Propositions~\ref{onerequest}, \ref{tworequests} & $11+8-2=17$ with two requests & both\\
Lemma~\ref{next} & $18+1-2=17$ & both\\
Theorem~\ref{cycle}, Proposition~\ref{omitp} & $11+7-1=17$, $11+8-1=18$ & both\\
Lemma~\ref{typesigns} & $10+6+2-1=17$ & both, formula 4\\
Proposition~\ref{lsecond} & $18-2+1=17$, $18-1=17$ & both\\
Equation~\eqref{freelow}, Lemma~\ref{nolateu} & $11+7=18$, $18-1=17$ & both\\
Lemma~\ref{elevenmoved} & cost $12,\dots,7$ before the six payments & formulas 14--46\\
Corollary~\ref{bothfourth} & $11+6=17=18-1$ & both\\
Proposition~\ref{fivemoved} & cost $11,10,9,8,7$, then $5+5=10$ of $11$ labels & both, formulas 51--98\\
\bottomrule
\end{tabular}
\medskip
\caption{Places where the count has no slack.}\label{slack}
\end{table}

\subsection*{The size of $b$}
The assumption $b\ge27$ is used only through $n=b+18\ge45$. The largest number of points is needed in Proposition~\ref{closedside}, whose formula for $l=2$ has names for the $42$ places on the paths and for three further points. Without the three additional points this formula is satisfiable. The other places need less: in Lemma~\ref{sevenlow}(ii) we need $n-7\ge22$, for the comparison of the first nineteen points at two ends of a view $n\ge39$, and for disjoint pieces $n\ge14$. So $b=27$ is the smallest value for which the proof works as it stands.

\subsection*{A formula that could be left out}
The assumptions of Proposition~\ref{twosides} are those of \cite[Proposition~9]{J}, which excludes $5+2$ paths. So formula $2$ could be replaced by one of the formulas in \cite{J}. We have kept it, so that this paper depends on \cite{J} only for proofs that use no formula and for the bound $44$. Formula $4$ is needed in Lemma~\ref{typesigns} for the statement on fifth and sixth points.

\subsection*{How the proof was checked}
AI systems have read the arguments step by step. In the form in which the proof was first written down it was read by six systems that had no part in it, five of them run by a second author. They found no false step. One section, which contains Lemma~\ref{seconds}, was missing in a later version, and the readers noticed this. Then six systems of the second author, each without knowledge of the others, read the parts of this text up to Section~\ref{left}. They found a missing branch of one case, in the proof of Proposition~\ref{tworequests}, and several sentences that were wrong as written. All this has been corrected. Two further systems of the second author then read the corrected places. Several sentences lacked a reason, and these reasons have been added. For this text all steps were derived again. Some arguments are different from the first version: the argument in Lemma~\ref{release} is used in place of three separate ones, and the proof of Proposition~\ref{sixlong} is shorter. The statement of Proposition~\ref{onerequest} says exactly which six-cups are met. Local statements such as Lemma~\ref{obstructed}(i) and the clauses (6) in Section~\ref{budgetformulas} were also tested by a program on $200$ random orders with $12$ points. No counterexample was found. Such small orders never have families of cost $7$, so this says nothing about the counts. The deduction has not been formalized, and \emph{no person has checked it.}

\subsection*{Data}
The programs, the list of the formulas with their hash values and a program that writes, solves and replays all of them are at \href{https://github.com/macklpgr/convex-heptagon-63}{github.com/macklpgr/convex-heptagon-63}. The certificates are not stored there, because they are large. The program makes them again. The numbers of steps in Table~\ref{ledgertwo} are those of the shortened certificates. The new ones need not have the same length.

\section*{Contributions and use of AI}
The mathematics and the text were produced by AI systems run by the authors. AI systems found the proof and carried out the readings, encodings and replays that are described above. No person has checked the proof, and the paper has not been peer reviewed.

\begin{itemize}
\item \emph{Mack Grenfell}: GPT-6 Codex, with Claude Fable and Gemini~4 Neon as critics, found the proof and wrote the $98$ formulas and their programs. Claude Opus~5.6 reviewed the proof, wrote this text, with other arguments in Lemma~\ref{release} and Propositions~\ref{onerequest} and~\ref{sixlong}, and wrote the programs in the public folder in their present form.
\item \emph{Wilhelm Klopp} (Claude Opus~5.6 and other systems): readings of the first version and of this text up to and including Section~\ref{left}, a comparison of the formulas with the text, a run of all $98$ formulas with replayed certificates, an independent encoding of the formulas $51$ to $98$, and formulas of their own for Proposition~\ref{twosides} and for the bound on the cost in Proposition~\ref{oneside}, with a Lean proof that their clauses hold. The labels go back to earlier work of the same author in \cite{G}.
\item \emph{James Robert Brisbourne} (Claude Opus~5.6): independent encodings of the formulas $1$ to $46$, with tests on sets of points, and tests of local statements on random systems.
\item \emph{Leo Ubbiali} (Claude Opus~5.5 and~5.6): an independent encoding of the formulas $47$ to $50$.
\item \emph{Dave Askey} (GPT-6 Codex and Claude Fable): independent encodings of statements of the same kind as Propositions~\ref{twosides} and~\ref{middle}, with stronger bounds, which are not used in this proof.
\item \emph{Josh McStay} (Claude Opus~5 and~5.6): an independent encoding of the four last cases in an earlier version of the argument, for one point more, which is not in this paper.
\item \emph{Johann Klopp} (Claude Opus~5.6): the bound of six points on one side in \cite{J}, on which Proposition~\ref{oneside} is modelled.
\item \emph{Lorenz K\"obis} and \emph{Lukas Koebis}: the joint work of 24 and 25 December 2026 from which \cite{G}, \cite{H}, \cite{I}, \cite{J} and this paper came. Their parts are described in \cite{G}.
\end{itemize}

The authors are grateful to Carlos Rey Gonz\'alez and Ali Uyar, whose public work the bound $44$ depends on.


\begin{thebibliography}{9}
\bibitem{Cad} A. Biere, T. Faller, K. Fazekas, M. Fleury, N. Froleyks and F. Pollitt, \emph{CaDiCaL 2.0}, Computer Aided Verification (CAV 2024), Lecture Notes in Computer Science 14681, Springer, 2024, 133--152.
\bibitem{ES35} P. Erd\H{o}s and G. Szekeres, \emph{A combinatorial problem in geometry}, Compositio Math. \textbf{2} (1935), 463--470.
\bibitem{ES60} P. Erd\H{o}s and G. Szekeres, \emph{On some extremum problems in elementary geometry}, Ann. Univ. Sci. Budapest. E\"otv\"os Sect. Math. \textbf{3--4} (1961), 53--62.
\bibitem[G+]{G} M. Grenfell, W. Klopp, D. Askey, J. McStay, J. Klopp, J. R. Brisbourne, L. K\"obis and L. Koebis, \emph{Twenty-two points meet every six-cup, and an upper bound for the convex heptagon problem}, preprint, 25 December 2026, \href{https://hexagonmath.org/2612.07752}{hexagon:2612.07752}.
\bibitem[H+]{H} M. Grenfell, W. Klopp, D. Askey, J. McStay, J. Klopp, J. R. Brisbourne, L. K\"obis and L. Koebis, \emph{Three projections of a set without convex heptagons, and $\ES(7)$ at most $67$}, preprint, 25 December 2026, \href{https://hexagonmath.org/2612.07769}{hexagon:2612.07769}.
\bibitem[I+]{I} M. Grenfell, W. Klopp, D. Askey, J. McStay, J. Klopp, J. R. Brisbourne, L. K\"obis and L. Koebis, \emph{Twenty-one points meet every six-cup, and $\ES(7)$ at most $66$}, preprint, 25 December 2026, \href{https://hexagonmath.org/2612.07818}{hexagon:2612.07818}.
\bibitem[J+]{J} M. Grenfell, W. Klopp, D. Askey, J. McStay, J. Klopp, J. R. Brisbourne, L. K\"obis, L. Koebis and L. Ubbiali, \emph{Every 65 points contain a convex heptagon}, preprint, 25 December 2026, \href{https://hexagonmath.org/2612.07931}{hexagon:2612.07931}.
\bibitem{RG} C. Rey Gonz\'alez, \emph{Sixty-Nine Points Force a Convex Heptagon}, preprint, 24 December 2026, \href{https://doi.org/10.5281/zenodo.25603488}{doi:10.5281/zenodo.25603488}.
\bibitem{U} A. Uyar, \emph{Seventy-Two Points Force a Convex Heptagon}, preprint, 2026, \href{https://doi.org/10.5281/zenodo.25128413}{doi:10.5281/zenodo.25128413}.
\end{thebibliography}
\end{document}